%% file: negami-proof.tex
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{article}
\usepackage[top=26mm,bottom=28mm,left=24mm,right=24mm,headheight=14pt]{geometry}
\usepackage{newpxtext}
\usepackage{amsmath,amsthm}
\usepackage{newpxmath}
\usepackage{array,booktabs,longtable,tabularx}
\usepackage{graphicx,xcolor,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{articleblue}{RGB}{22,69,112}
\definecolor{urlgreen}{RGB}{0,87,77}
\newcommand{\manuscriptauthor}{Keeley Hoek}
\author{\manuscriptauthor}
\usepackage[unicode,colorlinks,linkcolor=articleblue,urlcolor=urlgreen,citecolor=articleblue,
  pdftitle={Finite planar covers and the projective plane},
  pdfsubject={A computer-assisted proof of Negami's planar cover conjecture},
  pdfauthor={\manuscriptauthor}]{hyperref}
\makeatletter
\g@addto@macro\UrlBreaks{\do\-\do\_\do\/}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\base}{K_{1,2,2,2}}
\let\file\nolinkurl
\begin{document}
\begin{center}
{\LARGE\bfseries Finite planar covers and the projective plane\par}
\vspace{7pt}
{\large A computer-assisted proof of Negami's conjecture\par}
\vspace{8pt}
{\large\manuscriptauthor\par}
\vspace{4pt}
15 December 2026\par
\end{center}
\begin{abstract}
We give a finite system of integer inequalities to exclude every
finite planar cover of the octahedral graph with one additional
universal vertex. Contracting the stars of the universal label
gives a plane map of bounded degree, in which repeated contacts
are allowed. Two successive redistributions of the Euler defect
give incompatible bounds on the total charge. The first uses
local words and turns. The second uses prices for entire vertex
neighbourhoods, signed amounts on the two sides of a contact,
and coupled bounds on short face walks. All longer faces are
handled by a uniform bound per position. The finite verification
has no parameter depending on the number of sheets. The
published reduction to \(\base\) gives the planar cover
conjecture for connected graphs.
\end{abstract}
\begin{center}
\small This proof and manuscript were prepared with \href{https://schematic.tech}{Schematic}'s proof engine \href{https://github.com/schematic-tech/math}{Hydra}.
\end{center}
\setlength{\parskip}{0pt}
\begingroup
\makeatletter
\let\originalsection\l@section
\def\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\small
\tableofcontents
\endgroup
\clearpage
\input{paper/intro}
\input{paper/domain}
\input{paper/strategy}
\input{paper/ledger}
\input{paper/criterion}
\input{paper/closed}
\input{paper/levels}
\input{paper/donors}
\input{paper/exterior}
\input{paper/openings}
\input{paper/assembly}
\clearpage
\appendix
\input{paper/initial}
\input{paper/marked}
\input{paper/roster}
\input{paper/gains}
\input{paper/walls}
\input{paper/wings}
\input{paper/potentials}
\input{paper/replay}
\clearpage
\phantomsection

\end{document}

%% file: paper/intro.tex
\section{Negami's planar cover conjecture}\label{sec:intro}

A cover of a connected simple graph \(G\) is a simple graph \(P\) with a
surjection \(p:V(P)\to V(G)\) that maps the neighbourhood of
each vertex bijectively onto the neighbourhood of its image.
We consider finite graphs. We use the term \emph{planar cover}
when \(P\) has an embedding in the sphere. The common number of
preimages of a vertex is the \emph{fold}.

\begin{theorem}[Negami's conjecture]\label{thm:main}
A connected graph has a finite planar cover if and only if it
embeds in the projective plane.
\end{theorem}

If a graph embeds in the projective plane, its inverse image
under the antipodal quotient of the sphere is a two-fold planar
cover. If a connected cover is required, any connected component
of that inverse image suffices. Throughout the paper a component
of a cover of a connected graph still covers that graph, by path
lifting. The same statement of the theorem applies with loops and
parallel edges under the usual local bijection on edge ends.
Indeed one can subdivide every edge into a path of length three,
doing the same upstairs. This gives a cover of a simple graph,
and any embedding of the subdivided graph gives one of the
original graph by suppressing the subdivision vertices.

For the difficult implication we use the published reduction of
Archdeacon, Fellows, Negami and Hlin\v en\'y, as stated in
Hlin\v en\'y and Thomas~\cite[Lemma~1.2, Theorem~1.3,
Corollary~1.5, Theorem~1.6 and the paragraph following it]{HT}.
It suffices to prove the following theorem.

\begin{theorem}\label{thm:apex}
The complete four-partite graph \(\base\) has no finite
planar cover.
\end{theorem}

By the cited results a connected graph which does not embed
in the projective plane contains one of the 32 connected
excluded minors for that surface. A finite planar cover gives
one for every minor. Of these 32 obstructions, 26 are already
known to have no finite planar cover. Each of the remaining
five besides \(\base\) can be transformed to \(\base\) by
operations replacing a three-edge star by a triangle on its
neighbours. These
operations preserve existence of a finite planar cover in
the required direction. Thus a planar cover of any connected
non-projective graph would give one of \(\base\).

\subsection{Scope and background}

The regular-cover result of Negami~\cite{Negami} and the
parity theorem of Archdeacon and Richter~\cite{AR} are examples
of restrictions which do not give an upper bound on the fold.
Annor, Nikolayevsky and Payne~\cite{ANP1,ANP2} exclude folds
below fourteen for \(\base\), prove a connectivity theorem for
a minimum cover and rule out specified structures. Their
use of wheel contractions and discharging in~\cite[Section~4]{ANP2}
is particularly relevant. Klav\'ik and Klav\'ikov\'a~\cite{KK}
have exhibited semicovers satisfying conditions proposed in
\cite{ANP1}. Such a semicover allows missing neighbours on
the boundary. Here we need full matchings. A preprint of
Correia~\cite{Correia} reports a stronger lower bound of thirty.
We do not need that assertion. Contraction of the stars of the
singleton part, and the bounds of five and four on strip length
and minimum degree respectively, also occur in a research note
of Davis~\cite{Davis}. We supply the geometric arguments here.

Our proof of Theorem~\ref{thm:apex} applies to any chosen plane
drawing of a component. It uses neither an extremal choice of cover
nor a covering transformation group. In particular, two vertices
over the same label may have completely different rotations. We
work with finitely many possible neighbourhoods in a map obtained
from the drawing. Their number is independent of the number of
sheets. Assigning prices to these neighbourhoods will give two
incompatible bounds on a sum over the map.

\paragraph{Nature of the proof.}
The proof is computer-assisted. The finite comparisons are
part of the proof. The supplement contains the integer tables,
programs and commands for performing them.
Section~\ref{sec:strategy} outlines their roles after the geometric
construction. Proposition~\ref{prop:criterion-test} gives the
summation argument, and Section~\ref{sec:assembly} collects its
hypotheses. Appendix~\ref{sec:replay} indexes the computational
steps. The choices of the tables can be checked without assuming
an algorithm for finding them is sound or that an optimization
problem was solved to optimality.

%% file: paper/domain.tex
\section{The contact map}\label{sec:domain}

Suppose there is a nonempty finite planar cover of \(\base\).
Take a connected component and fix an embedding on the oriented
sphere. Each base edge lifts to a matching covering the two
fibres, by local bijectivity. This holds within the component,
so all its fibres have a common positive size \(n\). The covering
graph is simple. We use this particular drawing throughout.

Call the singleton label the \emph{apex}. Number the rim labels
from \(0\) to \(5\), with opposite pairs \(01,23,45\). Write
\(\widehat x\) for the opposite of \(x\). Each vertex of apex
label, together with its six neighbours, is an \emph{owner}.
These stars partition the vertices. The six neighbours are the
\emph{leaves} of the owner, one of each rim label. A rim edge
is \emph{internal} if its ends belong to one owner and a
\emph{crossing} otherwise. The latter term always describes
the ends of an edge in the given plane drawing.

Contract the stars, erase the loops from internal edges, and
replace each maximal strip of successive parallel edges bounding
empty digons by one edge. Include single edges as strips of
size one. The resulting edges are called \emph{contacts}. Keep
different strips between the same owners separate. A slot at
an owner is a position in the cyclic order of its contacts.

\begin{lemma}\label{lem:contact-map}
The contact map is connected and loopless, with \(n\) vertices.
Every facial walk has length at least three. Each strip has at
most five crossings and each owner has between four and
twenty-four slots.
\end{lemma}

\begin{proof}
Every triangle in the cover has an empty side. Indeed, the
three labels on it are distinct. In either open disk cut off
by the triangle the counts of these labels agree, since their
mutual matchings already match the boundary vertices to one
another. The other four labels induce a connected graph in
the base, so their counts in this disk also agree. For each
base edge joining the two sets of labels, the second count
less the first is one or zero according as the corresponding
edge at the boundary vertex goes into this disk or not.
Thus all edges leaving the triangle go to the same side.
The other side is empty by connectivity.

An internal edge closes a triangle with the apex. Its leaves
are consecutive around the apex, and at each leaf the edge is
immediately beside the spoke. Thus the crossings of a leaf
\(x\) form one interval of width two, three or four. Their
targets are exactly the four rim neighbours of \(x\) less its
internal neighbours, each used once. After contraction and
loop deletion the rotation is the concatenation of the six
intervals in apex order. Its length lies between 12 and 24.

Read an edge in a strip as \(xy\), the local and remote leaf
labels. At the other end of the strip the order reverses and
the coordinates exchange. The same pair cannot occur twice.
Neither coordinate can change on two successive transitions,
since the intervening leaf has width at least two. Hence in
any strip of length at least three the changes are single
and alternate. A change in both coordinates would preclude
even one adjacent transition.

We claim that no strip contains two whole successive intervals
of width two. Otherwise four consecutive local labels are
\(x,x,y,y\), so the corresponding remote labels are
\(a,b,b,c\). Both \(x\) and \(y\) have both their internal
edges, including the edge between them. The remote leaf \(b\)
also has width two, with internal neighbours \(a,c\). Thus \(b\)
is in the third part and \(\{a,c\}=\{\widehat x,\widehat y\}\).
The crossing \(xa\) forces \(a=\widehat y\), leaving
\(c=\widehat x\). The other internal neighbour of \(x\) must be
\(\widehat b\), and so must the other internal neighbour of
\(y\). These are different places in the same six-leaf order,
a contradiction.

Six consecutive crossings would have run lengths \(1,2,2,1\)
in one coordinate, contradicting the claim on its two middle
runs. This also excludes a cycle of digons, which would occupy
the entire rotations at its two ends. Before merging there is
no monogon, and a digon uses distinct edges since the minimum
degree is at least 12. Deleting a parallel edge across a digon
removes that digon and replaces the deleted occurrence in the
adjoining walk by the other edge without changing its length.
This proves the assertions about faces and strips.

The only degree still to exclude is three. Three strips would
have total width 12 or 14, since each internal edge removes
two crossings from the initial count 24. At 12 all six leaves
have width two. At most three intervals are split by the strip
cuts, and each strip contains at most one whole interval.
Hence all three cuts split distinct intervals and each strip
contains one whole interval. The three lengths are four.
Every consecutive pair of leaves therefore has a common
remote target at its interval boundary. Some pair of opposite
labels is three places apart. Otherwise all three pairs would
be two apart, pairing the three odd places among themselves.
In the resulting order segment \(a,x,y,\widehat a\), the
common target between \(x,y\) must be \(a\) or \(\widehat a\).
Both choices are excluded by the adjacent internal edges.

At 14 write the order as \(p,a,b,c,d,q\), with \(qp\) the
only consecutive pair lacking an internal edge. The widths
are \(3,2,2,2,2,3\), and the strips have lengths \(5,5,4\).
Each five has local runs \(2,2,1\) or \(1,2,2\). Its middle
run is a whole interval, so its doubled end belongs to a
width-three leaf by the claim. The two fives must use different
such leaves. Since the middle run has width two, the only
possibilities in the displayed order are \(p,p,a,a,b\)
and \(c,d,d,q,q\). The remaining four positions lie in two
separate gaps, one at \(b,c\) and one at \(q,p\).
\end{proof}

A corner is a turn from a slot to its successor. Mark the
corners on faces of length at least four. Write \(d\) for
degree and \(m\) for the number of marks at an owner.
We count all occurrences on a walk, including any
repeated vertex or edge. Each contact
has two sides even when both belong to one face.

\subsection{Contact words and physical windows}

The \emph{word} at a slot is its ordered list of crossing
pairs in a common clockwise reading. Write \(T^*\) for the
reverse list with the two entries of each pair exchanged, and
\(\overline T\) for the reverse list without exchange.
The opposite slot reads \(T^*\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round, font=\small,
    apex/.style={circle,fill=articleblue,text=white,
      inner sep=1pt,minimum size=14pt},
    leaf/.style={circle,draw,fill=white,inner sep=1pt,minimum size=13pt},
    rim/.style={very thick,urlgreen},
    spoke/.style={thick,articleblue}]
\node[apex] (a) at (-2.7,0) {\(\ast\)};
\node[apex] (b) at (2.7,0) {\(\ast\)};
\node[leaf] (p) at (-1,.72) {\(0\)};
\node[leaf] (q) at (-1,-.72) {\(3\)};
\node[leaf] (r) at (1,.72) {\(2\)};
\node[leaf] (s) at (1,-.72) {\(4\)};
\draw[spoke] (p)--(a)--(q) (r)--(b)--(s);
\draw[rim] (p)--(r) (p)--(s) (q)--(s);
\foreach \v/\x in {a/-1,b/1}{
  \foreach \t in {-1,-.4,.4,1}{
      \draw[spoke,densely dotted] (\v)--++(.85*\x,\t);
  }
}
\draw[->,articleblue,thick] (-1.6,.59) arc
     [start angle=28,end angle=-28,radius=1.26];
\draw[->,articleblue,thick] (1.6,-.59) arc
     [start angle=208,end angle=152,radius=1.26];
\draw[-{Stealth},thick] (3.82,0)--(4.8,0);
\node[apex] (aa) at (5.45,0) {\(u\)};
\node[apex] (bb) at (8.55,0) {\(v\)};
\draw[rim] (aa)--(bb);
\node[above] at (7,.12) {\(T=(02,04,34)\)};
\node[below] at (7,-.12) {\(T^*=(43,40,20)\)};
\end{tikzpicture}
\caption{Three rim edges in one strip. Only the relevant
spokes and crossings are shown. In a clockwise reading the
order at \(u\) runs downwards on the page, and that at \(v\)
runs upwards. Each two-digit entry is an ordered pair of
leaf labels.}
\label{fig:domain-word}
\end{figure}

Construct the dictionary as follows.
\begin{enumerate}
\item Take one to five distinct ordered pairs of adjacent rim
labels. Forbid two successive changes of the same coordinate.
In either coordinate compress each run to a single label and
require distinct labels in the resulting list.
\item If this list is \(x,y,z\), require the middle run to
have length two. The two entries of the other coordinate
on that run, together with \(x,z\), must be exactly
the four rim neighbours of \(y\). Record \(xy,yz\) as
forced internal edges on this side.
\end{enumerate}
These tests can be applied while extending a word one
pair at a time. A violation persists under extension.
In particular, by the time three leaves occur, the
middle run has already ended.

Call the six-leaf cyclic order together with the subset of
consecutive pairs joined internally a \emph{scaffold}. Allow
every such subset consisting of adjacent rim labels. The
target set of a leaf is its set of allowed crossing targets
in the proof of Lemma~\ref{lem:contact-map}. Form a directed
graph for each scaffold. Its nodes are pairs \((x,A)\)
where \(A\) is a nonempty subset of the target set at \(x\).
To read a word, require its forced internal edges on the local
side to be present. At each letter require the current leaf
and an available target in \(A\), then delete that target.
On emptying \(A\), advance to the next leaf with its full
target set. Each successful word gives one step of the graph.

Write \(\operatorname{Fit}_3\) for the ordered triples on
three-step paths. For \(\operatorname{Fit}_4\) use four-step
paths with the additional requirement that the four words
together have no repeated ordered pair. Use the union over
the scaffolds in each case. The \emph{raw arcs} are
\(a\to b^*\) from consecutive words \(a,b\).

\begin{lemma}\label{lem:contact-words}
Every actual owner gives a closed walk in its scaffold graph
advancing once around the crossing positions. Each consecutive
triple and quadruple passes its respective test, also across
the cyclic cut.
\end{lemma}

\begin{proof}
The strip bound and alternation prove the dictionary rules.
In at most five crossings a coordinate visits at most three
leaves and cannot return to one after leaving it. Between
two changes the middle run exhausts its leaf, forcing the
two internal edges. If two leaves joined internally see the
same remote leaf in one word, these crossings must be
consecutive, since a repeated remote label in a word occurs
twice in one run. Such a claim on the internal edge uses its
unique interval boundary. It cannot be made by two disjoint
words. No restriction on the identity of remote owners at
different slots is needed.

The actual remaining target set gives the node at every word
start, including a start inside a leaf interval. The set at a
cut agrees on returning to it. Four consecutive slots are
distinct by the degree bound, and the leaf of a given label
uses each target just once, proving the additional test.
\end{proof}

\subsection{The record at a slot}

Use cyclic indices at each owner. Write \(T_i\) for its
word at slot \(i\). For the corner after \(i\), write \(Y_i\)
for a blank at a mark. Otherwise the face is a triangle.
Take \(Y_i\) to be the word along the third contact from the
neighbour at \(i\) to the neighbour at \(i+1\). The alternating
list of \(T_i,Y_i\) is the \emph{declaration}. All word
operations fix the blank. Define the six-field record
\[
 e_i=(T_{i-1},T_i,T_{i+1},Y_i,T_i^*,Y_{i-1}^*)
\]
with the first field blanked if \(Y_{i-1}\) is blank and
the third if \(Y_i\) is blank. Write \(X\) for exchange of
the two triples, \(I\) for reversal of each triple with a bar
on each word, and \(R=XI\). Index fields from zero.

\begin{lemma}\label{lem:contact-records}
In a common frame the record opposite \(e_i\) is \(Xe_i\).
The steps \(u=Xe_i\) to \(v=e_{i+1}\) concatenate around each
face. At a triangular turn the words
\[
          u[3],\quad u[4],\quad u[5],\quad v[2]
\]
pass \(\operatorname{Fit}_4\) when complete, and the remaining
triple passes \(\operatorname{Fit}_3\) if exactly one outer
field is blank. With both outer fields blank no triple
test is made. At a mark the middle words \(u[4],v[1]\) are consecutive
and either available extension by \(u[3]\) or \(v[2]\) passes
\(\operatorname{Fit}_3\).
\end{lemma}

\begin{proof}
A triangular facial walk has three different owners since
there are no loops. The three turns there are
\[
 (T_i,T_{i+1}),\qquad (Y_i,T_i^*),\qquad
 (T_{i+1}^*,Y_i^*).
\]
Thus \(T_i,T_{i+1}^*,Y_i\) close by three raw arcs.
When both adjacent faces are triangular the opposite owner
displays the consecutive triple \(Y_i,T_i^*,Y_{i-1}^*\).
On a marked side the corresponding fields at both ends
are blank. This proves exchange and hence concatenation.
The stated windows are the indicated portions of
\(T_{i-1},T_i,T_{i+1},T_{i+2}\).
\end{proof}

In particular the geometry tests for declarations may try a
blank or any third word closing the two known raw states, and
require every full opposite triple to pass \(\operatorname{Fit}_3\).
In testing a contact one may check the lemma at all three
corners of each adjacent triangle. All observations at the
same position use the same actual records. For example if
the two ends have records and flanks \((e,l,r)\) and
\((Xe,a,b)\), the two face triples in order current, next,
previous are \((Xe,r,Xa)\) and \((e,b,Xl)\).

\paragraph{Changes of frame.}
A chart is a permutation preserving the three opposite pairs,
with optional reflection. Its sign \(\sigma(g)\) is \(+1\)
for a direct chart \(g\) and \(-1\) for a reflected one.
Reflection reverses the slot order
and bars each word. The third word after the image of
slot \(i\) is \(\overline{Y_{i-1}^*}\), since the third
contact has changed direction. Thus reflection acts on
records by \(I\), and on a face step by
\((u,v)\mapsto(Rv,Ru)\).

Fix one representative and starting slot per owner, carrying
all fields together. If \(C_v\) takes the chosen frame at \(v\)
to the common one, the relative chart from \(w\) to \(v\)
is \(C_v^{-1}C_w\). In particular chart products telescope
around a face. The side after a contact at one end is before
it at the other for a direct relative chart, and after it
for a reflected one. At a triangle after \(i\) let the opposite
slots at \(i,i+1\) be \(j,k\), with charts \(g,h\) into the
central frame. The third contact uses the predecessor of \(j\)
for direct \(g\) and its successor otherwise, and the successor
of \(k\) for direct \(h\) and its predecessor otherwise.
Its chart into the first neighbour's frame is \(g^{-1}h\).
These rules are per occurrence, also when an owner appears
again on a different face or elsewhere on the same walk.

\subsection{Regenerating the finite domain}\label{sec:domain-check}

Order the dictionary lexicographically by the entire first
coordinate list and then the entire second coordinate list,
starting at zero. The blank is 1296. Order the 48 direct
charts lexicographically by their images of \(0,\ldots,5\),
then take the same list with reflection. For a tuple of
successive words keep the lexicographic minimum over the
96 actions, reversing the tuple as well as barring the words
in the reflected case. Representatives of scaffolds suffice
since each action transports the full crossing and target
rules, reversing the walk in the reflected case.
Indeed at a cut inside a leaf interval the remaining set
under reversal is the complement of the forward set in
that leaf's target set. At a cut between intervals the
first leaf in reverse is the preceding leaf with all targets
available.

\begin{center}
\begin{tabular}{lrr}
\toprule
Object & Count & Representatives\\
\midrule
Scaffolds & \(4\,096\) & \(68\)\\
Raw arcs & \(49\,560\) & \(1\,052\)\\
Three-word windows & \(1\,200\,816\) & \(12\,662\)\\
Four-word windows & \(22\,711\,152\) & \(237\,173\)\\
\bottomrule
\end{tabular}
\end{center}
For raw arcs alone the last column uses just the direct
charts. The dictionary counts at lengths one through five
are \(24,552,432,192,96\), respectively.

Under \file{supplement/}, the directory
\file{generators/language} contains two Rust
programs. Given only the name of an output directory,
\file{build.rs} generates the dictionary
and the three tables by the rules above. Its companion
\file{compare.rs} checks byte equality with
the two stored tables and the two sorted lists of window
representatives used by the contact tests. The check in
\file{checks/domain} also compares
the entire graph used in the owner enumeration. It decodes
each state as a node and two possible successive words,
and verifies each transition that appends a third and drops
the first. On each representative there is a crossing
position such that exactly the states whose first word
contains that position are the designated starts. Each
one-turn walk has exactly one such start, even if that word
straddles the cut.

\paragraph{Checking the third owner.}
There is a direct check of the low contact list of
Section~\ref{sec:closed}. The verifier in
\file{checks/windows} tests both
sides of every raw contact. In a common frame
let tildes denote the second owner's declaration, with
\(\tilde j\) opposite \(i\). At a triangle after \(i\)
the exchanges on the two other contacts give the window
\[
 Y_{i+1},\quad T_{i+1}^*,\quad Y_i^*,\quad
 \widetilde Y_{\tilde j-2}^{\,*}
\]
at the third owner, since \(\widetilde T_{\tilde j-1}=Y_i\).
The two low
turns are tested directly in their own declarations.
Expanding the three- and four-word tables by all charts
and using the blank rules of Lemma~\ref{lem:contact-records}
gives exactly the eligibility flags in \file{wide.sides}
for all \(28\,997\,078\) contacts. The same check finds
all \(52\,277\) required keys in \file{gamma.txt} for
mixed triangles with a positive contact label.

%% file: paper/strategy.tex
\section{Strategy and notation}\label{sec:strategy}

The contact map retains the constraint that each rim vertex
uses each permitted target exactly once. It also gives a way
to test this constraint at both ends of an edge and around
several consecutive corners of a face. We explain how to turn
these tests into a contradiction.

\subsection{Why separate the short faces?}

In a triangulation of the sphere the sum of the degree defects
\(6-d\) is twelve. Marks allow a similar argument in the presence
of quadrangles. Give an owner the defect \(12-2d-m\), where \(m\)
is the number of marked corners. Euler's formula makes the
total at least \(24\). Long faces increase it still further.
Thus the objective is to find local constraints forcing the sum
of the defects to be nonpositive.

A bound on the defect at one owner would lose too much.
For example, the face after a slot may force a specific ordered
triple at the opposite owner. Its effect is invisible if one
counts only the lengths of strips at the first owner. We make
two successive redistributions to retain information of this
kind.

\begin{enumerate}
\item Start with the negative of the defect, scaled by
a positive integer. Use prices for the turns and ends of
contacts. On summing, the resulting terms are bounded by
allowances on faces. Keeping the differences between bounds
and actual amounts gives the nonnegative quantities \(b(F)\)
of Section~\ref{sec:ledger}. The resulting owner quantities
\(a(v)\) and the \(b(F)\) have a strictly negative sum.

\item For owners with little available charge, register the
whole declaration. Add an amount to each turn to make the
resulting owner balances nonnegative. The cost of doing this
is a demand on the face containing the turn. A signed price
at a contact can move part of this demand to its other side
without changing the total. At a contact with an owner of
larger balance one can also draw on that balance. We use
these freedoms to pay the demands on all triangles and
quadrangles. On longer faces it suffices to control the cost
per position, using the extra defect already present there.
\end{enumerate}

The main issue in step two is the simultaneous use of different
local bounds. For example, a single high corner in a triangle
with two low corners sees two contacts, but can pay a given
corner allowance only once. Conversely, both sides of one
contact may require a payment. The proof uses the cyclic
list at an owner to bound the total bill for all its turns,
and the face walk to specify which receipts can be used.
Testing more local configurations than actually occur is safe
when checking an upper bound on the bill or a lower bound on
the resources. Any exclusion from the tests needs a separate
justification.

\subsection{Reading the certificate}

Here is a guide to the main quantities. Symbols for prices
in the first redistribution are local to that calculation.
In particular the record operation \(X\) in
Section~\ref{sec:domain} is distinct from the later turn
amount \(X_i\).

\begin{center}
\begin{tabularx}{\linewidth}{@{}l X@{}}
\toprule
Symbol & Meaning\\
\midrule
\(v,i,F,k\)& Owner, slot in its chosen order, face, length of the face walk.\\
\(d,m,c\)& Number of slots, number of marks and defect \(12-2d-m\) at an owner.\\
\(S',r_e,r_F\)& Score at an owner, slack on a contact and slack on a face
  in the first redistribution.\\
\(a(v),b(F)\)& Owner balance and face allowance, with each face
  receiving half the contact slack on each side.\\
\(L,H,E,N\)& Low, high, exterior and non-low (\(H\) or \(E\)) owners.
  The letters refer to a score per slot.\\
\(S,O\)& Two parts of the low list, called selected and other.
  Every comparison includes both parts or specifies which one it concerns.\\
\(i,+\) and \(i,-\)& Sides after and before slot \(i\). The turn with
  index \(i\) is the corner after that slot.\\
\(X_i,y_i\)& Default turn amount and correction on a low owner.\\
\(p_D,p\)& Signed prices on a contact between low owners.\\
\(X(F),Z(F)\)& Sums using \(X_i,p_D\) and \(y_i,p\) respectively.\\
\(\alpha_v,\Xi_v\)& Allowance at each turn and reserve for the whole exterior owner.\\
\(D(F),G(F)\)& Boundary charge and net grant at a face.\\
\(R=I,P,W\)& A maximal run of one, two or three low positions on a mixed
  short face. Subscripts \(R\) restrict amounts to that run.\\
\bottomrule
\end{tabularx}
\end{center}

We use parts per billion as units for \(a,b\) and the second
redistribution. To pass from the first tables to these units
multiply by \(12/U\), with \(U=2\,395\,008\). There is an integer
scale \(\Lambda=179\,625\,600\,000\) with
\(\Lambda/U=75\,000\) and \(\Lambda/D_1=6\,237\), where
\(D_1=28\,800\,000\) is the denominator used for several of
the additional prices. A half share may be handled at
\(2\Lambda\). In particular, testing a non-strict inequality
at equality requires no tolerance.

%% file: paper/ledger.tex
\section{Balancing the owners and faces}\label{sec:ledger}

We derive the identity that will give the contradiction. It separates a
charge at each owner, computed from that owner's list alone, from a
nonnegative allowance on each face. The sum of the two accounts is
strictly negative. A correction to the owner charges can therefore rule
out a cover if it makes them all nonnegative and costs no more in total
than the face allowances. Long faces give some additional room.

\subsection{The contribution from the sphere}

Use the contact map of a connected cover, with \(n\) owners, \(e\)
contacts and \(f_k\) faces of length \(k\). A turn is a corner between
successive slots at an owner. Mark precisely the turns on faces of
length at least four. At an owner \(v\) of degree \(d\) with \(m\)
marks put
\[
                     c(v)=12-2d-m .
\]
This is zero both at a degree-six owner surrounded by triangles and at
a degree-four owner surrounded by quadrangles. More generally, the
coefficient of the mark makes both lengths disappear in the sum.
Indeed, \(2e=\sum_v d(v)=\sum_{k\ge3} k f_k\) and
\(n-e+\sum_{k\ge3}f_k=2\) give
\begin{equation}\label{eq:ledger-euler}
 \sum_v c(v)=12n-4e-\sum_{k\ge4} k f_k
            =24+3\sum_{k\ge5}(k-4)f_k .
\end{equation}
We use \(-D_0 c(v)\) as the initial owner charge. The local prices
below distribute part of this negative sum into an allowance on each
face, while preserving an exact account of all changes.

\subsection{Local data and their units}

Use the following integers for the initial tables, including the
angular table called D4 in the supplement.
\[
\begin{array}{lll}
 D_0=199584000000000,& T=45737200000,&Q=87041200000,\\
 L_0=2782000000,&t=38D_0/1000,&b_0=85D_0/1000,\\
 C_5=389897680506708,&
 \multicolumn{2}{l}{C_k=9D_0k/16\quad(k\ge6).}
\end{array}
\]
We work first in the integer units of these tables. The conversion
to parts per billion will multiply by \(12/U\), where
\(U=12D_0/10^9=2395008\).

Here we specify the interface to the finite checks.
Appendix~\ref{sec:initial} defines the initial price functions and the
D4 rule assigning an owner either a tag (active) or no tag (cold).
This rule precedes all later divisions into classes. Fix one reading
of each owner throughout, using its actual slot order in that reading.
Appendix~\ref{sec:roster} verifies the coverage of the lists used with
these scores. In particular an owner's activity and tag are fixed
across all its turns. All sums count occurrences, even when a face
visits an owner or a contact more than once.

Use the slot records \(e_i\) and operations \(X,I,R\) of
Lemma~\ref{lem:contact-records}. At opposite ends of a contact
express the records in a common frame, in which they are related
by \(X\). Use the four records
\[
       (\ell,u,v,r)=(e_{i-1},Xe_i,e_{i+1},e_{i+2})
\]
at the turn following \(i\), with indices cyclic at the owner.
The step at this turn is \((u,v)\). With the arguments of the step
functions understood, its charge is
\begin{equation}\label{eq:ledger-step}
 \alpha=
 \begin{cases}
 A-\delta+H(\text{tag},\ell,u,v,r)&\text{active, triangular},\\
 A-\delta-Y'&\text{cold, triangular},\\
 B+N&\text{active, marked},\\
 B-t-h_0&\text{cold, marked}.
 \end{cases}
\end{equation}
Here \(\delta\) uses the full key \((\ell,u,v,r)\).
The letters \(A,B,H,N,Y',h_0\) in this formula denote prices.

At a contact, take the first side to follow its slot at the first
end. In a common orientation the same side precedes the opposite
slot. Read each end key as the central record followed by its
predecessor and successor. The two end keys and the two side keys are
\begin{align*}
 K&=(Xu,\ell,v),& K'&=(u,Xw,b),\\
 J&=(u,v,w,\ell,b),& J^\circ&=(Xu,b,X\ell,Xw,v).
\end{align*}
Indeed, the two successive steps along the first side are
\((w,u),(u,v)\), and those along the other are
\((X\ell,Xu),(Xu,b)\). One uses \(J^\circ\) to write the
formula for the second end with that end first.

Define the end deduction \(\nu(K)\) to be zero unless both sides
are marked. In the latter case it is
\[
 \nu(K)=
 \begin{cases}
 V(u,v,\ell)+V(RXu,RX\ell,Iv)+L_0/2 &\text{active end},\\
 2d_0(Xu)&\text{cold end}.
 \end{cases}
\]
The first \(V\) comes from the following turn and the second from
the preceding turn read in reverse. These are precisely the two
deductions at this slot, since \(V\) and \(d_0\) on marked turns
are supported at slots between two marks. The net end amount is
\begin{equation}\label{eq:ledger-ends}
           \kappa(K)=P(K)+q(Xu)+E(Xu)-\nu(K).
\end{equation}
The two prices \(q,E\) are skew under \(X\), so each cancels between
the two ends.

Let \(h\) count the slots between two marks at an active owner,
and put \(h=0\) at a cold owner. The owner scores before and after
deducting the local shares of the allowances are
\begin{equation}\label{eq:ledger-owner}
 \begin{aligned}
 S(v)&=-D_0 c(v)+\sum_{\text{ends at }v}\kappa
               +\sum_{\text{turns at }v}\alpha+L_0h/2,\\
 S'(v)&=S(v)-T(d-m)/3-Qm/4-L_0h/2 .
 \end{aligned}
\end{equation}
Thus the active end pays \(L_0/2\) in \(S'\) whenever both its
turns are marked, regardless of the status of the opposite end.
The number \(12S'\) is integral. It is the score stored in the
owner registers.

\subsection{From two ends to two sides}

At a contact write \(W(J),W(J^\circ)\) for the two initial side
prices of Appendix~\ref{sec:initial}. Set
\[
       \beta=W(J)+W(J^\circ)-P(K)-P(K').
\]
Let \(z(J)\) be the supplementary price at a marked side when
both ends are active, and zero otherwise. Let \(\pi(J)\) be the
signed D4 price at a contact with two triangular sides and two
active ends, zero otherwise. It satisfies
\(\pi(J^\circ)=-\pi(J)\). Use the following amount on a side
\(s\) with key \(J\).
\begin{equation}\label{eq:ledger-sides}
 w_s=
 \begin{cases}
 W(J)+z(J)&\text{marked},\\
 W(J)-\beta/2-\pi(J)&\text{both sides triangular},\\
 W(J)-\beta-z(J^\circ)&\text{triangular, other side marked}.
 \end{cases}
\end{equation}
Thus a contact with one triangular side assigns its whole
\(\beta\) to that side. With two triangular sides it uses exact
halves.

For a contact \(e\) with two marked sides put
\begin{equation}\label{eq:ledger-contact}
     r_e=\beta+z(J)+z(J^\circ)+\nu(K)+\nu(K'),
\end{equation}
and put \(r_e=0\) otherwise. For its two sides \(s,s'\) we have
\begin{equation}\label{eq:ledger-incidence}
                w_s+w_{s'}=\kappa(K)+\kappa(K')+r_e .
\end{equation}
For two triangular sides the two signed prices cancel. For just
one triangular side the marked price \(z\) cancels. Both cases
leave \(P(K)+P(K')\), since neither end has a deduction. For two
marked sides the claim follows by inserting the definition of
\(r_e\).

For a face \(F\) of length \(k\), subtract the sum of its turn
and side amounts from its allowance.
\begin{equation}\label{eq:ledger-face}
 r_F=
 \begin{cases}
 T&k=3,\\
 Q&k=4,\\
 C_k+(t+b_0)k&k\ge5
 \end{cases}
 \quad -\sum_{\text{turns on }F}\alpha-\sum_{s\text{ on }F}w_s .
\end{equation}

\begin{lemma}\label{lem:ledger-local}
For the supplied prices every actual contact has \(r_e\ge0\),
and every actual face has \(r_F\ge0\).
\end{lemma}
\begin{proof}
The contact and triangle checks are
Lemmas~\ref{lem:initial-contacts} and~\ref{lem:initial-triangles}.
Appendix~\ref{sec:marked} proves the bounds for all marked faces,
including the uniform estimate for lengths at least six.
These checks use the local data in
\eqref{eq:ledger-step}--\eqref{eq:ledger-face} and the physical
requirements of Section~\ref{sec:domain}.
\end{proof}

Each face receives half of the slack \(r_e\) for each side of
\(e\) it contains. In parts per billion put
\begin{equation}\label{eq:ledger-units}
 a(v)=\frac{12S'(v)}{U}+209000c(v),
 \qquad
 b(F)=\frac{12r_F+6\sum_{s\text{ on }F}r_{e(s)}}{U},
\end{equation}
where \(e(s)\) is the contact of side \(s\). Even if both sides
belong to one face this assigns exactly \(12r_e/U\) in total.

The short-face side arrays in the supplement distribute
\(\alpha\) equally between the two sides meeting at a turn.
For \(k=3,4\), if \(\alpha_1,\alpha_2\) are the charges at
the ends of side \(s\) on its face, the side field is
\begin{equation}\label{eq:ledger-raw}
  12w_s+6(\alpha_1+\alpha_2)-
  \begin{cases}
   4T&k=3,\\
   3Q&k=4.
  \end{cases}
\end{equation}
Its sum around \(F\) is \(-12r_F\). The contact field
\(12r_e\) is separate. Subtract half that field per side to
obtain \(-U b(F)\) after summing. Neither field alone is
a face test.

\subsection{Conservation}

\begin{proposition}\label{prop:ledger-balance}
Write \(c_0=10^9-209000=999791000\). The owner and face amounts
satisfy
\begin{equation}\label{eq:ledger-main}
 \begin{aligned}
 \sum_v a(v)+\sum_F b(F)
     &=-24c_0-\sum_{k\ge5}W_k f_k,\\
 W_k&=3c_0(k-4)-12C_k/U-k(123000000-3Q/U).
 \end{aligned}
\end{equation}
In particular \(W_k>86273270\,k\) for all \(k\ge5\).
\end{proposition}
\begin{proof}
By \eqref{eq:ledger-incidence}, summing the end amounts and
adding the contact slacks gives exactly the sum of the side
amounts. Adding the face slacks then replaces the combined
turn and side amounts by the allowances in
\eqref{eq:ledger-face}. The deductions in \eqref{eq:ledger-owner}
remove \(T\) per triangle, \(Q\) per quadrangle and \(Qk/4\)
on every longer walk. Consequently
\[
 \sum_v S'(v)+\sum_F r_F+\sum_e r_e
     =-D_0\sum_v c(v)
       +\sum_{k\ge5}\bigl(C_k+k(t+b_0-Q/4)\bigr) f_k .
\]
Multiply by \(12/U\), add \(209000\sum_v c(v)\) on both sides
and use \eqref{eq:ledger-euler}. As \(t+b_0=123D_0/1000\),
this gives \eqref{eq:ledger-main}.

The integer scale \(\Lambda=179625600000\) has
\(\Lambda/U=75000\). Direct substitution gives
\[
\begin{array}{lr}
 \Lambda W_5&77484439642762800000\\
 \Lambda W_6&338845762317600000000\\
 \Lambda(W_{k+1}-W_k)\quad(k\ge6)&415650410218800000000 .
\end{array}
\]
For \(k=5\) the excess over \(86273270\,k\Lambda\) is
\(204202800000\). The base at six and the constant increment
are also strictly above the respective bounds.
\end{proof}

%% file: paper/criterion.tex
\section{A sufficient set of local inequalities}\label{sec:criterion}

This section isolates the mathematical certificate. It explains
why a verification on bounded data suffices even for covers of
unbounded fold and with arbitrarily long faces.

\subsection{Classes and amounts}

Classify the owners of the contact map using the score of
\eqref{eq:ledger-owner}. Use the same chosen reading throughout.
\[
\begin{array}{cll}
\toprule
 \text{Class} & \text{Condition on } 12 S'/(d U) &\text{Designation}\\
\midrule
 L & \text{below }9\,650\,000 &\text{low}\\
 H & \text{from }9\,650\,000\text{ up to but excluding }39\,000\,000
       &\text{high}\\
 E & \text{at least }39\,000\,000 &\text{exterior}\\
\bottomrule
\end{array}
\]
Write \(N=H\cup E\). The exterior is the full remaining class.
We apply these symbols both to declarations and to actual
vertices with those declarations. Appendix~\ref{sec:roster}
proves that the tables of \(104\,290\) low and \(542\,030\) high
declarations suffice. Repetitions of a declaration are allowed.
We call a face short at lengths three and four, and long otherwise.

At every turn after a slot \(i\) of a low owner assign a default
amount \(X_i\) and a correction \(y_i\). At a contact between
two low owners use two signed prices \(p_D\) and \(p\).
For either price \(P\), let \(P(i,j,g)\) be the price when the
first end is slot \(i\), the opposite end is \(j\) and the chart
\(g\) takes the opposite frame to the first. Use
\begin{equation}\label{eq:criterion-reversal}
 P(j,i,g^{-1})=-\sigma(g)P(i,j,g).
\end{equation}
On the side of the contact following \(i\) take the price with
a plus sign and on the preceding side with a minus sign. This
makes sense without choosing a preferred end. Indeed, the side
sign at the other end is the first sign multiplied by
\(-\sigma(g)\). Count the signed amount once per side. In
particular the two prices separately sum to zero over all sides
of all such contacts.

For any face \(F\) let \(X(F)\) be the sum of \(X_i\) on its
low turns and the signed \(p_D\) on its low--low sides. Define
\(Z(F)\) likewise with \(y_i,p\). These sums always use the
default \(X_i\). Some calculations will use a different price
\(X_i^*\) in a particular triangular configuration. They must
include the effect of that change on the comparison with the
default.

On each contact between \(L\) and \(N\), called an exposed
contact, put one signed boundary charge on each side. The two
charges on this contact must have nonnegative sum. Use \(D(F)\)
for their sum on \(F\), taking only the sides on that face.
When a charge is increased by a compensating payment, use
the increased charge here and include the payment in the
bill of its source.

Finally allow a net grant \(G(F)\) to each face. This is a signed
allocation with a single global budget. It includes
amounts from non-low owners and transfers among faces, with
any debit for a transfer counted at its source. No separate
sign condition on \(G(F)\) is needed. A positive receipt must
be funded even if its source and destination are incidences
of the same face. The total available from non-low owners
is their balance \(a(v)\) from \eqref{eq:ledger-units}.

\begin{proposition}\label{prop:criterion-test}
The following inequalities with the preceding sign and incidence
rules are impossible on the contact map of a finite planar cover.
\begin{align}
 a(v)+\sum_{i\text{ at }v}(X_i+y_i)&\ge 0 && (v\in L),
     \label{eq:criterion-low}\\
 \sum_F G(F)&\le \sum_{v\in N} a(v),
     \label{eq:criterion-bill}\\
 X(F)+Z(F)+D(F)&\le b(F)+G(F)&& (F\text{ short}),
     \label{eq:criterion-short}\\
 Z(F)+D(F)&\le 67\,000\,000\,k+G(F)&& (|F|=k\ge5),
     \label{eq:criterion-long}\\
 X(F)&\le 19\,057\,632\,k&& (|F|=k\ge5).
     \label{eq:criterion-long-X}
\end{align}
\end{proposition}

\begin{proof}
Summing over the low vertices counts every low turn once.
Add the two cancelling sums of signed prices, then add the
nonnegative total of the exposed charges. With
\(A=86\,057\,632\) we obtain
\begin{align*}
0 &\le \sum_{v\in L}a(v)+\sum_F\bigl(X(F)+Z(F)+D(F)\bigr)\\
  &\le \sum_{v\in L}a(v)+\sum_{F\text{ short}} b(F)
       +\sum_F G(F)+ A\sum_{k\ge5} k f_k\\
  &\le \sum_v a(v)+\sum_F b(F)+ A\sum_{k\ge5} k f_k\\
  &=-24c_0-\sum_{k\ge5}(W_k-Ak)f_k <0 .
\end{align*}
The third line uses \eqref{eq:criterion-bill} and the
nonnegativity of \(b\) on long faces. The last line follows
from Proposition~\ref{prop:ledger-balance}. In particular, the
strict term from the sphere is present even when all faces
are short and every individual comparison is tight.
\end{proof}

\subsection{How the comparisons are divided}

On a mixed short face, take the maximal runs \(R\) of successive
low corners in the cyclic order. Use \(I,P,W\) for runs of
length one, two and three. Each has two exposed sides. Write
\(X_R,Z_R\) for just its turns and its internal low--low
sides, and \(D_R\) for the charges on its two exposed sides.
Thus all three face amounts split into sums over runs. The
possible patterns, up to cyclic order and reversal, are as
follows. The letters describe positions, without any assertion
that vertices at distinct positions are distinct.
\[
\begin{array}{ccl}
\toprule
 |F| & \text{Mixed patterns} & \text{Corresponding runs}\\
\midrule
 3 & LNN,\ LLN & I,\ P\\
 4 & LNNN,\ LLNN,\ LLLN,\ LNLN & I,\ P,\ W,\ I+I\\
\bottomrule
\end{array}
\]
In the last pattern one must account for both runs using
the allowance of a single face. On long faces we bound the
corrections by local amounts at slots, without restricting the
number of consecutive low corners.

Section~\ref{sec:closed} treats \eqref{eq:criterion-low} and
short faces entirely in \(L\). Section~\ref{sec:levels} constructs
the exposed charges. Sections~\ref{sec:donors} and
\ref{sec:exterior} bound the expenditure at non-low owners.
Section~\ref{sec:openings} uses these bounds, the allowances
on short faces and the transfer rules to give
\eqref{eq:criterion-bill}--\eqref{eq:criterion-long}.
The last bound \eqref{eq:criterion-long-X} follows from
Lemma~\ref{lem:marked-long}. The appendices give the underlying
enumerations and the justifications for the extra payments.

%% file: paper/closed.tex
\section{Low owners and closed low faces}\label{sec:closed}

Consider first the part of the comparison in which no payments
from other classes are available. A price at a turn can increase
the balance of a low owner at the expense of the face using the
turn. A signed price at a contact can redistribute this expense
between the two incident sides. We check the resulting inequalities
by enumerating walks of lengths three and four, keeping the changes
of frame along the walk.

\begin{proposition}\label{prop:closed-comparisons}
The low prices of the certificate satisfy
\begin{align}
 a(v)+\sum_{i\text{ at }v}(X_i+y_i)&\ge 0
       &&\text{at every low owner }v,\label{eq:closed-owner}\\
 X(F)+Z(F)&\le b(F)
       &&\text{on every short all-low face }F.\label{eq:closed-face}
\end{align}
Both signed contact prices \(p_D,p\) give the same charge on
a side from either endpoint, and give opposite charges on
the two sides.
\end{proposition}

\subsection{Contact register and signs}\label{subsec:closed-contacts}

Use the \(104\,290\) low declarations of Appendix~\ref{sec:roster}.
Number their \(654\,907\) slots from zero in list order, then
in the native cyclic order within each declaration. Turn \(i\)
is the turn after slot \(i\), with the successor and predecessor
taken within its declaration. A slot number can occur many times
in the map. Each occurrence keeps the frame chosen at its owner.

For the boundary tables let \(S\) consist of the \(14\,004\)
low rows listed in \file{selected.txt}, numbered from zero
in the declaration list, and \(O\) of the remaining \(90\,286\).
A slot inherits membership from its row, giving \(87\,243\)
slots in \(S\). This partition affects table lookups only.
Both classes enter all the comparisons of this section.

A directed contact \((i,j,g)\) has opposite slots \(i,j\)
and a chart \(g\) from the second frame to the first. By
Lemma~\ref{lem:contact-records} its records satisfy
\(g e_j=X e_i\). Call any solution a \emph{raw contact}.
Retain the lesser of \((i,j,g)\) and \((j,i,g^{-1})\),
in lexicographic order, retaining one copy in case of equality.
Sort these representatives and give them consecutive indices
\(k\) starting at one, before any further tests.
In a tie choose one physical end as first for that contact,
and use it consistently on both sides. Each of the side
charges is independent of this choice by the reversal rule.

Here is an exhaustive way to generate the solutions. Group all
\(e_j\) by their least chart image, keeping every chart that
attains it. For \(Xe_i\) choose any one chart \(f\) attaining
its least image. In the corresponding group each chart \(h\)
at \(j\) gives \(g=f^{-1}h\). Every solution occurs since
\(fg\) attains that image. Within each of the two senses,
the positions of the blanks are fixed, so it suffices to try
the relabellings minimizing the first nonblank word. Ties are
essential in this procedure.

For each triangular side of a raw contact test all three
windows of Lemma~\ref{lem:contact-records}. The two ends
determine the face triple on that side using their flanking
records. In cyclic order, at every successive pair \(u,v\)
of the triple use the test on \(u[3],u[4],u[5],v[2]\), with
the indicated rule for a missing flank and no further test
when both flanks are blank. Call a contact passing these tests
\emph{eligible}. A mark imposes no such test on its own side.
In particular every actual low-low contact is eligible.
Of \(28\,997\,078\) raw representatives, \(19\,354\,374\)
are eligible.

For a side \(s\) put \(\chi_s=+1\) after \(i\) and
\(\chi_s=-1\) before \(i\). Its native sign at \(j\) is
\(-\sigma(g)\chi_s\). For each of \(P=p_D\) and \(P=p\)
read the supplied price on the representative and extend it by
\begin{equation}\label{eq:closed-reversal}
         P(j,i,g^{-1})=-\sigma(g)P(i,j,g).
\end{equation}
Then the price \(\chi_s P(i,j,g)\) belongs to the side, independently
of which end describes it. It is charged once. At a fixed
reversal, \(i=j\) and \(g=g^{-1}\). If \(g\) is direct the
two prices are checked to vanish. If \(g\) is reflected the
after side at one end is the after side at the other and
the price may be nonzero. There are \(13\,076\) fixed direct
and \(1\,552\) fixed reflected eligible representatives. This
gives \(38\,694\,120\) directed readings.

Two index conventions used later distinguish a direction from
a face side. For a directed reading use \(2k\) at the first
end and \(2k+1\) at the second, using \(2k\) at both if the
reversal is fixed. For a \emph{side} use \(2k+b\), where
\(b=0\) after the representative's first slot and \(b=1\)
before it. Some triangular payment tables use \(2k\) for
both sides of a fixed \emph{direct} reversal. The two readings
then exchange the two endpoint roles. This convention does
not identify the physical incidences.

\subsection{Integer comparisons}\label{subsec:closed-amounts}

The first field of \file{slots.txt} at \(i\) gives \(X_i\).
A row of \file{pairs.txt} gives \(i,j,g,p_D\) and a label.
Missing pair entries give zeros. The label is shared by the
two endpoints and is zero on a contact with a non-low end.
For later use at a mixed triangle, take the labels of the two
slots at a low turn \(i\) in native order. If either is
positive, the entry of \file{gamma.txt} keyed by \(i\) and
these two labels gives \(X_i^*\). Otherwise \(X_i^*=X_i\).
At a mixed triangle at most one of these slots can have
a positive label. Section~\ref{sec:domain-check} verifies
the availability of all \(52\,277\) required keys.
This lookup is used for certain payments in
Section~\ref{sec:donors} and Appendix~\ref{sec:gains}. The price
\(p_D\) here is separate from the signed price \(\pi\)
already included in \eqref{eq:ledger-sides}.

The rational prices in \file{closed.txt} have denominator
\(\Lambda=179\,625\,600\,000\). An entry \(\mathtt y,i,n\)
sets \(y_i=n/\Lambda\), and \(\mathtt p,k,n\) sets \(p=n/\Lambda\)
at representative \(k\), with zero for omitted entries. There
are \(654\,907\) nonzero turn prices and \(4\,277\,590\)
nonzero contact prices. All named contacts are checked for
eligibility.

For \eqref{eq:closed-owner} use the default \(X_i\) at every
turn, including a turn whose label can affect a later mixed
payment. By \eqref{eq:ledger-units} the tested integer is
\[
   75\,000\,(12 S'(v))+\Lambda\Bigl(209\,000\,c(v)
                      +\sum_{i\text{ at }v}(X_i+y_i)\Bigr).
\]
Here \(\Lambda/U=75\,000\), and \(12S'\) is the first field
of the declaration. The minimum over all rows is zero and
the maximum is \(179\,625\,000\,000\). Exactly \(14\,004\)
rows attain the minimum. The calculation tests all rows.

For \eqref{eq:closed-face}, let \(A_s\) be the integer
side field \eqref{eq:ledger-raw}, with separate contact field
\(12r_e\). Let \(l,r\) be the two incident turns on this
side in their own native orders. For instance, on the after
side of the first slot \(i\), the near turn is \(i\) and
the far turn is the predecessor of \(j\) for direct \(g\),
or \(j\) for reflected \(g\). Use the integer
\begin{equation}\label{eq:closed-side}
 D_s=\frac{\Lambda}{U}(2A_s-12r_e)
   +\Lambda\bigl(X_l+y_l+X_r+y_r+2\chi_s(p_D+p)\bigr).
\end{equation}
For fixed direct reversals the verifier also checks equality
of the two \(D_s\). At a short all-low face each turn occurs
at two side ends and \(\sum A_s=-12r_F\). Consequently
\begin{equation}\label{eq:closed-sum}
     \sum_{s\text{ on }F} D_s
       =2\Lambda\bigl(X(F)+Z(F)-b(F)\bigr).
\end{equation}
In particular the coefficient of \(r_e\) takes just half
the contact allowance for this visit. All occurrences are
kept if a face visits a vertex or a contact again.

\subsection{Testing the walks}\label{subsec:closed-walks}

Every tested position is a turn, so it has two distinct
slots. Its \emph{first} slot is the one it follows. Root the
walk at turn \(i\) and take eligible readings at \(i\) and
its successor, with opposite slots \(j,l\) and charts \(g,h\)
into the root frame. The two side costs are for the after
side of the first spoke and the before side of the second.
In the following table \(u,v\) are the turns at the two
neighbours. The last column gives the unused slot of the
same turn. Offsets are cyclic.
\[
\begin{array}{cccc}
\toprule
 \text{Opposite slot}&\text{Chart}&\text{Turn}&\text{Unused slot}\\
\midrule
 j&g\text{ direct}&u=j-1&j-1\\
 j&g\text{ reflected}&u=j&j+1\\
 l&h\text{ direct}&v=l&l+1\\
 l&h\text{ reflected}&v=l-1&l-1\\
\bottomrule
\end{array}
\]
Indeed a direct chart switches the native side of the
spoke and a reflection preserves it.

\paragraph{Triangles.}
At an unmarked root the two unused slots must be joined
by an eligible contact with chart \(g^{-1}h\) from the
second neighbour to the first. Its face side in the
first neighbour's frame is after the unused slot for
direct \(g\), before it for reflected \(g\). This specifies
the third cost. The calculation can require \(i\le u,v\),
since a least native turn occurs on every triangle. It keeps
ties. Within a root it merges triples having the same multiset
of signed side indices, retaining repetitions within the
triple. Such triples have equal sums in \eqref{eq:closed-sum}.

\paragraph{Quadrangles.}
At a marked root record the sum of the two side costs.
This two-edge path is a half of a possible quadrangle.
The opposite half meets the same two turn occurrences
at their unused slots. The two possible readings of
the diagonal are
\[
          d=(u,v,g^{-1}h),\qquad d'=(v,u,h^{-1}g).
\]
This diagonal specifies a change of frame, with no assumption
of an edge between its endpoints. Use \(\min(d,d')\) as key.
The opposite root gives the same key, since transporting
through either root gives the same relative chart.

For the chosen order store one bit indicating whether the
root uses the first slot at the first endpoint of the
diagonal. By the table this bit is
\[
    [g\text{ reflected}]\quad\text{in order }d,\qquad
    [h\text{ direct}]\quad\text{in order }d'.
\]
For example, if \(g\) is direct the opposite slot \(j\)
is the second slot at \(u=j-1\), so the bit is zero in
order \(d\). The two halves use complementary slots, so their bits
are opposite in any common order. If \(d=d'\), then \(u=v\)
and the diagonal chart is self-inverse. For a reflected
diagonal the formulas give the same bit. For a direct
diagonal they give both bits, and the verifier places the
half in both lists. This tie rule permits a half to join
even a copy of itself.

Equal signed pairs within a list have equal costs and can
be merged. Group by the full key and keep the largest two-edge sum
for each bit. Adding these two maxima bounds every match
in the group. Some formal matches may be impossible, which
can only increase this upper bound. In particular the
argument allows parallel contacts, repeated owners and
repeated declaration labels.

\begin{center}
\begin{tabular}{lr}
\toprule
Enumeration & Count\\
\midrule
Triangle visits & \(66\,855\,559\)\\
Distinct signed triples within roots & \(66\,831\,018\)\\
Marked halves before grouping & \(1\,444\,721\,040\)\\
Diagonal groups admitting a join & \(2\,890\,008\)\\
Half entries in those groups & \(84\,276\,243\)\\
Pairs of entries represented & \(568\,022\,592\)\\
\bottomrule
\end{tabular}
\end{center}

The maximum of \eqref{eq:closed-sum} over these formal walks
is zero for each length. Together with the
owner comparisons and \eqref{eq:closed-reversal}, this
proves Proposition~\ref{prop:closed-comparisons}.

\subsection{Certificate and cross-check}\label{subsec:closed-replay}

\begingroup\raggedright
Under \file{supplement/}, the file
\file{certificate/closed/low.cols.zst} gives the prices
for the verifier \file{checks/closed/check.rs}. In the work
directory the verifier reads the decoded prices from
\file{d/closed.txt} and the low declarations from \file{d/below},
an identical copy of \file{d/low.txt}.
The default tables come from \file{certificate/defaults}.
The verifier uses the routines in \file{ledger.rs} of
\file{lib/ledger} to evaluate
\eqref{eq:ledger-raw}. The program \file{generators/owners.rs} generates
\file{selected.txt} by taking the rows with equality in
the low owner balance for these prices.
\par\endgroup

The verifier writes the full register
\file{wide.edges} with fields \(i,j,8g+b'\) for each
representative. The summands \(1,2\) of the flag \(b'\)
record marks before and after \(i\), respectively, and
\(4\) records a fixed direct reversal. The two entries
of \file{wide.sides} are the side fields in after, before
order, with \(2^{63}-1\) in the first field for ineligible
contacts. This odd sentinel is distinct from every field
in \eqref{eq:ledger-raw}, since \(w_s\) is half-integral,
the step charges are integral and \(Q\) is even.
The separate allowance is in \file{wide.grants}.
The program \file{render.rs} writes the dense numerators
\file{prices.Y} and \file{prices.P}, and the restriction
\file{selected.mask} to the \(1\,159\,587\) eligible contacts
with both ends in \(S\). This mask is used in the later
boundary tests.

\begingroup\raggedright
The second verifier, in
\file{audit/closed},
uses the same side routine and an independent traversal.
\par\endgroup
\noindent
From a root it starts in both
directions. Each step toggles the direction exactly when
the relative chart reflects, and composes the chart back
to the root. For a triangle join a two-step path to a
one-step path from the other direction. For a quadrangle
join two two-step paths. Require the same final turn
and the same chart into the root frame. The two starts
then give complementary arrival slots. Taking the maximum
over the first list at each reached state suffices for
the quadrangle test. This gives the same triangle counts
and \(1\,134\,916\,871\) rooted quadrangle pairs with
multiplicity, and again both maxima are zero. The local
check in \file{checks/symmetry} tests
the diagonal bit rule over all \(96^3\) choices of the two
charts and the change of root frame, for each ordering
of the two turn indices including equality.

%% file: paper/levels.tex
\section{Signed levels at the ends of low runs}\label{sec:levels}

A contact between a low and a non-low position separates two
turns at the low end. We can move cost from one turn to the
other by adding a number to the first and subtracting it from
the second. There is a useful refinement. The two amounts can
depend on the records visible on their respective sides,
provided their signed sum is nonnegative. For example, if two
ends of a run meet a common high position, that position must
give compatible records at \emph{both} ends. We will maximize
the sum of the charges subject to this requirement.

Here and below we fix the readings of the owners once. We
count positions of walks with multiplicity. We use the lists of
Lemma~\ref{lem:roster-lists}, with the partition of the lows into
\(S\) and \(O\) as in Section~\ref{sec:closed}. No restriction is
placed on which of these lists the successive lows belong to.
In parts per billion use
\[
         K=2\,060\,000,\qquad T_0=103,\qquad Q_0=547 .
\]
For a real number \(x\) put \(x^+=\max\{x,0\}\).

\subsection{Observations at a contact}

Write \(i^-,i^+\) for the predecessor and successor of a slot
in its own cyclic list. At the low end of a contact let \(t=0\)
mean the side before the slot and \(t=1\) the side after it.
Its contribution is \(\chi_t=2t-1\) times the chosen level.
In particular the levels themselves may have either sign.
The records \(e_i\) and the exchange \(X\) are as in
Lemma~\ref{lem:contact-records}.

A \emph{presentation} of a high at a low slot \(i\) is a
high declaration \(h\), a local slot \(k\) there and a chart
\(g\) into the low frame such that
\begin{equation}\label{eq:levels-match}
                 g e_{h,k}=X e_i .
\end{equation}
In the low frame the two observations are
\[
       r_0=g e_{h,k+\sigma(g)},\qquad
       r_1=g e_{h,k-\sigma(g)} .
\]
Thus \(r_0\) is the next high record in the common reading.
It is on the side \emph{before} \(i\) since passage across
the contact interchanges sides in that reading.

We retain a presentation only if the triangular sides pass the
following tests. For the side before \(i\), if unmarked, use
the cyclic triple
\[
                   (e_i,r_0,Xe_{i^-}).
\]
For the side after \(i\), if unmarked, use
\[
                   (Xe_i,e_{i^+},Xr_1).
\]
For each successive pair \(u,v\) in the indicated triple take
\(u[3],u[4],u[5],v[2]\). Test \(\operatorname{Fit}_4\) when
complete, \(\operatorname{Fit}_3\) on the remaining triple
if one outer word is blank, and impose no test when both
are blank. These are exactly the three corners one obtains
by following the triangle. Their necessity follows from
Lemma~\ref{lem:contact-records}. In particular a test on one
side may be used when choosing the level for the other side.

A slot is called \emph{enabled} if it belongs to \(S\) or
has a before wildcard in \file{passive.txt}, as specified
below. The latter additions are all at \(O\) slots between two
unmarked turns. To enumerate presentations, put \((i,g)\) in
the list indexed by \(g^{-1}Xe_i\) for each enabled \(i\)
and all 96 charts \(g\). Read this list at every slot of
every high. This gives the following counts, retaining all
chart ties.
\[
\begin{array}{lr}
\text{Enabled slots in } S,\ O&87\,243,\quad 7\,364\\
\text{Matches in \eqref{eq:levels-match}}&45\,286\,674\\
\text{Rejected by triangle tests}&15\,327\,958\\
\text{Retained at } S,\ O&27\,879\,239,\quad 2\,079\,477
\end{array}
\]
At a disabled slot the high level is zero. When such a slot
is needed in a joint test, we may still require its chart
and triangular sides to agree.

\subsection{Choosing the two levels}

Here are the complete rules for the level data. The numbers
are in parts per billion, stored as integer numerators with
denominator \(D_1=28\,800\,000\). The table \file{values.txt}
has a denominator line and then a letter, an index and a
numerator on each line. The three arrays are \(V,J,v\), with
unlisted values zero. Slots used to index tables are absolute
low slot numbers, starting at zero. Write \(n_L=654\,907\)
for the number of such slots.

On a contact with \(E\) use the same level on both sides,
\(V_{n_L+i}\) at an \(S\) slot and \(v_{2i+1}\) at an \(O\)
slot. The latter is zero whenever either turn at \(i\) is
marked. This is checked on reading the prices in
Section~\ref{sec:openings}. Disabling the high level at a
slot leaves its exterior level in force.

For a contact with \(H\) we first specify \emph{ordinary}
levels \(A,B\), before and after. A record of six blanks in
a level table is a wildcard matching every record. At an
enabled \(O\) slot use \file{passive.txt}, with rows giving
a \(v\) index, slot, side \(t\) and record. Set both \(A\)
and \(B\) equal to the greatest matching value for \(i,0,r_0\),
including the wildcard.

For an \(S\) slot use the following rule.
\begin{enumerate}
\item Seek an entry \((j,i,h,k,g)\) of \file{levels.txt}
for the actual presentation. Failing that, seek the same
tuple pattern in \file{literal.txt}. If the latter gives
two indices use the last for the level. If neither search
succeeds, seek a unique entry of \file{levels.txt} for
this \(i\) and ordered pair \((r_0,r_1)\), computing the
observations from its listed high presentation. If an
index \(j\) is obtained set \(A=B=J_j\).
\item Otherwise use the following lists for \(t=0,1\).
Take each \(V\) value in \file{parts.txt} matching slot
\(i\), sign \(\chi_t\) and record \(r_t\), including the
wildcard. Add to the list each \(J\) value specified for
\(i,t,r_t\) in \file{synthetic.txt} and each specified
for \(i,\chi_t,Xr_t\) by a line beginning with
\(\mathrm I\) in \file{updates.txt}. Set \(A\) equal to
the maximum of the before list and \(B\) to the minimum
of the after list.
\end{enumerate}
The lists in the second rule are nonempty since each has
a \(V\) wildcard. These are choices of numbers for the given
presentation. The extra lists used to choose a number impose
no further restrictions on the high owner.

For a quadrangle with two adjacent lows and two highs we
use \emph{paired} levels instead. Form a separate list on
each side using the rows \((\mathrm Q,j,l)\) of
\file{updates.txt}. When \(V_l\) matches \(i,\chi_t,r_t\)
in \file{parts.txt}, include \(J_j\). Take the greatest
before value and the least after value, each clipped to
\([A,B]\). On a side with no replacement keep its ordinary
level. Write \(A',B'\) for these choices. At \(O\) slots
the paired levels agree with the ordinary ones.

\begin{lemma}\label{lem:levels-contact}
For every actual contact the signed sum of the two charges
can be made nonnegative by the payments in \file{radial.qq}.
A positive payment is required only between two marked turns
when the two neighbouring high spokes both face highs.
\end{lemma}
\begin{proof}
The test of the ordinary levels gives \(A\le B\) on every
retained presentation. There are \(2\,583\,779\) uses of
the first rule for \(S\) and \(25\,295\,460\) of the second.
The verifier rejects an inverted interval. When at
least one side is ordinary the signed sum is one of
\[
                     B-A,\quad B'-A,\quad B-A',
\]
all nonnegative. The exterior contribution cancels exactly.

For two paired sides define \(z=(A'-B')^+\).
The program lists every positive case
by \(h,k,i,g\) and the numerator of \(z\). It finds
\(2\,662\) such cases and checks that both turns are marked.
When a payment is needed, each face actually has a pair of
adjacent lows and two highs. On each side the next spoke
at the high therefore goes to a high. Add \(z\) to the charge
on the after side and to the payment to that face. This
leaves its price inequality unchanged and gives the required
sum. Each occurrence uses just its actual presentation and
at most one such payment, covered by \eqref{eq:donors-qq}.
\end{proof}

\subsection{What the radial bounds remove}

For a low run \(R\) write \(D_R^0\) for the sum of the signed
levels at its two ends before the compensation of
Lemma~\ref{lem:levels-contact}. Thus \(D_R-D_R^0\) is paid
in full. We give the comparisons of Section~\ref{sec:openings}
upper bounds \(C_R\) satisfying
\begin{equation}\label{eq:levels-upper}
                       D_R^0-P_R\le C_R .
\end{equation}
Here \(P_R\) denotes exactly the terms already absorbed
in this bound. For example, a test \(Z_R+C_R\le L_R\)
implies
\[
        Z_R+D_R\le L_R+P_R+(D_R-D_R^0).
\]
Some \(P_R\) include the subtraction of a default low cost.
We specify those subtractions to allow the remaining face
account to include each term once.

For individual high ends retain the largest \emph{signed}
ordinary charge for each \(i,t,r_t\), and also the largest
over all observations at each \(i,t\). The file
\file{radial.bands} stores \(i,t\), six record fields and
the signed numerator. Six blanks denote the unrestricted
maximum on the side. A maximum over the empty set is
flagged as impossible. The unrestricted bound applies in
particular on a long face. Use zero at a disabled slot.
For paired sides compute the analogous maxima internally.
The maximizations give valid upper bounds even if the
individual choices cannot occur together.

The further conditional high payments refer to the first
rule for \(S\) above. Retain both names if there are two
entries in \file{literal.txt}, as occurs 18 times. For
each line of \file{active.links} the four fields give the
index of a duty, the kind of run \(\mathrm I\) or
\(\mathrm P\), a side index and a \(J\) name. The duty
is a nonnegative high payment on the indicated occurrence
by Lemma~\ref{lem:donors-links}, which also checks the
use by observation pairs of a unique entry of
\file{levels.txt}. Match the kind, side index and any
retained name. Take the greatest matching payment at
the high turn, zero if there is none. A tie consumes only
one payment.

\subsection{When the two ends meet the same owner}

Use the direction and side conventions of
Section~\ref{subsec:closed-contacts}. In a two-low run \(P\)
with internal contact \(k\), order the two ends as in its
representative. The side bit \(b\) is zero after the first
contact slot and one before it. At the second slot reverse
the native choice for a direct relative chart and preserve
it for a reflected one. A face after a contact exposes the
\emph{next} slot with sign negative, a face before it the
\emph{previous} slot with sign positive. Thus the side bit
at either contact end equals the digit \(t\) at the exposed
slot there, despite the different meanings of the two digits.

For a three-low run \(W\) let \(i\) be the middle marked
turn and \(p,q\) the directed contacts leaving the middle
at \(i,i^+\). Let \(a,b'\) take the two outside frames
into this middle frame. The first outer sign is positive
when \(a\) is direct, the second when \(b'\) is reflected.
The chart taking the second outer frame to the first is
\(a^{-1}b'\).

\begin{lemma}\label{lem:levels-common}
On a triangle with a two-low run, take \(P_R\) in
\eqref{eq:levels-upper} to be the largest applicable
conditional payment at the common high turn, or zero
for an exterior. On a quadrangle with a three-low run
take \(P_R=0\). Then one can take the common high maxima
in \file{radial.pwb} for a triangle with at least one
enabled exposure and for a quadrangle with all three lows
in \(S\). In the other high cases the individual upper
bounds suffice. For an exterior take the two signed
exterior levels.
\end{lemma}

\begin{proof}
For either pattern let \(u,v\) be the two exposed slots
in the order just specified, \(t,s\) their sides, and
\(f\) the relative chart from the second to the first.
At a common high position the two observations must be
\[
             r_t(u)=fXe_v,\qquad r_s(v)=f^{-1}Xe_u .
\]
Indeed, these are consecutive spokes at the high position,
each seen as a neighbour of the other. Starting from a
presentation \((h,k_0,g)\) at \(u\), the other high slot is
\(k_0-\chi_t\sigma(g)\) in row \(h\) and its chart into
the frame at \(v\) is \(f^{-1}g\). Test this presentation
at \(v\) too. One may start at either enabled end, interchanging
the ends and inverting \(f\) when needed. If only one end is
enabled, check the record and triangular sides at the other
one and use its zero charge.

For a triangle use kind \(P\) and side index \(2k+b\) in
\file{active.links}, with \(2k\) for both sides of a fixed
direct reversal. A fixed reflected reversal retains \(2k+b\).
Use both ends to seek a payment and take the maximum,
since there is just one high corner.
Maximize the two signed ordinary charges less this
payment over the common presentations. One can stop
on reaching the sum of the two individual upper bounds,
as the payment is nonnegative. Both disabled ends give
zero without using any payment. Other parts of the
triangle account, in particular \eqref{eq:donors-pair},
remain to be included.

For a quadrangle with three lows in \(S\) form
\file{mkeys.all} by pairing every eligible directed choice
at \(i\) with every such choice at \(i^+\) for the marked
middle turn, using the \(1\,159\,587\) eligible contacts
within \(S\). The common presentation test applies with
no deduction. Elsewhere one may use the individual
maximum for the specified record or the unrestricted
maximum at each end. The remaining quadrangular account
is in Appendix~\ref{sec:walls}.
\end{proof}

\subsection{One low turn in a run}

On a run \(I\) at \(i\), write \(j=i^+\). The exposed
sides are \(i\) after and \(j\) before. For both \(I\)
and \(P\), record the types of the two non-low positions
by a mask, with the first exposure in the units bit,
a zero for high and a one for exterior. On a triangle
with two lows the two exposures have the same type.
Use \(\rho_F=12r_F/U\) throughout this section. This
excludes the contact slacks in \(b(F)\).

\begin{lemma}\label{lem:levels-single}
The maxima for \(I\) in \file{radial.hh} and
\file{radial.iq} satisfy \eqref{eq:levels-upper} with
the deductions below. On a triangle with one high and
one exterior the maximum may be conditioned on the
specified opposite record only when the high-facing
low slot occurs in \file{levels.txt}. On a quadrangle
the deductions can be used simultaneously for all
low singletons.
\end{lemma}

\begin{proof}
Use the ordinary levels. At a triangular turn let
\(c_i,c_j\) be the conditional payments of kind \(I\)
with side indices \(2i+1,2j\), respectively, taking zero
at an exterior. Each refers to its own high turn.
There is also a possible debit \(d\), the entry
\(B_{720}[461]\) of Section~\ref{sec:donors}. Use it
only at \(i=461\) in the following two cases.
\begin{itemize}
\item Both neighbours are high and the presentation
at \(i\) is \((287521,0,6)\).
\item The first neighbour is high and the second exterior.
\end{itemize}
Elsewhere set \(d=0\). This entry happens to vanish.

\paragraph{Two highs on a triangle.}
Set \(a=T_0+\lceil X_i^+/2\rceil\). Use
\begin{equation}\label{eq:levels-triangle}
 P_R=\rho_F+\min\{h'_1,a\}+\min\{h'_2,a\}-X_i
                       +c_i+c_j-d .
\end{equation}
This uses the two capped terms in \eqref{eq:donors-single}
and the triangle slack. It leaves the separate changes
\(I_h\) in that equation to Section~\ref{sec:openings}.

For a turn with either slot enabled take the presentation
lists at both slots, adding the required disabled-slot
lists by the same search. At \(i\) a high slot \(k\)
uses the native high turn beginning at \(k-1\) for a
direct chart, at \(k\) for a reflected chart. At \(j\)
interchange these choices. Reflect each turn when
required and carry it into the low frame. If the low
step is \((u,v)=(Xe_i,e_j)\), then the high steps
at \(j,i\), in that cyclic order, are \((v,w),(w,u)\),
where \(w=r_0(j)=Xr_1(i)\).

Group each list by the ordered step, its two outside
records and the activity tag used in \eqref{eq:ledger-step}.
Within each group keep the largest signed charge less
the relevant capped term and conditional payment, adding
the debit on the first list when due. This is an upper
bound for the actual choice. The corner costs \(\alpha\)
and the side amounts \(w_s\) of \eqref{eq:ledger-sides}
depend only on the retained data. Match the lists at
the common record \(w\), checking all three contacts
for the triangular windows, including those on the
opposite side when triangular. Compute
\[
              12r_F=6\left[2\left(T-\sum\alpha\right)
                                  +\sum_s(-2w_s)\right]
\]
as in \eqref{eq:initial-direct}. Maximize the sum of the
two retained values plus \(X_i-\rho_F\). This gives
the required bound without separating the choice of
a large charge from that of a small slack. The calculation
has the following counts.
\[
\begin{array}{lr}
 \text{Raw high choices}&54\,144\,953\\
 \text{Groups}&29\,403\,895\\
 \text{Joins tested}&167\,935\,759\\
 \text{Joins admitted}&131\,073\,764
\end{array}
\]
With neither slot enabled both charges vanish. Write
\(v_i\) for entry \(i\) of \file{valHHfull.bin}.
Use the unconditioned bound
\[
      P_R=\max\{v_i/U,T_0+(-X_i)^+\},\qquad C_R=-P_R
\]
from Lemma~\ref{lem:gains-hi}, without conditional payments.

\paragraph{Exterior on a triangle.}
Use only \(P_R=c_i+c_j-d\) here.
In a mixed pair let \(u\) be the slot facing the high
and \(t\) its exposed side. The exterior record facing
the high in the low frame is \(Xr_t(u)\), by contact
exchange. If there is any row of \file{levels.txt}
with low slot \(u\), group the presentations by the
zero-based index of this record in \file{reach.bin}.
Maximize separately in each group. This condition on
\(u\) concerns that file alone, irrespective of the
name actually used for the level. Otherwise take a
single maximum and store observation index zero without
any condition on the record. With two exteriors use
the signed levels directly. The further payments are
treated separately, including those of
Lemma~\ref{lem:gains-ei}.

\paragraph{Quadrangle.}
No conditional \(J\) payment is taken. With an exterior
neighbour take \(P_R=0\), using an individual maximum
at the high end if present. With two high neighbours
write \(p=r_1(i)\), \(q=r_0(j)\). On \(S\) use the rows
\((i,p,q,g)\) of \file{q1exact.bin} from
Lemma~\ref{lem:gains-q1}. In particular \(g\le\rho_F/2\).
Check for a possible opposite low by forming, at
\emph{every} marked low turn \(k\), the pairs
\[
                   (fXe_{k^+},fXe_k)
\]
over all charts \(f\), swapping the entries for a
reflection. Indeed the opposite position must meet
the high at \(i\) by its second spoke in the common
order and the high at \(j\) by its first spoke. This
test has \(1\,105\,968\) distinct pairs and matches
\(1\,284\,802\) of the \(29\,290\,023\) rows.

The deduction is
\begin{equation}\label{eq:levels-square}
 P_R=
 \begin{cases}
       g & \text{on a match},\\
       2g+M_{2i+1}+M_{2j}-X_i^+ & \text{otherwise},
 \end{cases}
\end{equation}
where \(M_s\) is the high payment of
Lemma~\ref{lem:donors-marks}. The difference \(P_R-g\)
is stored in \file{q145.bin}. Take the two individual
signed maxima for these records less \(P_R\), then the
maximum over all rows at \(i\).

To see why these allowances suffice, recall that the
remaining account includes \((-X_i)^+\). On a failed
match there is only one low position. Then
\[
             P_R+(-X_i)^+
               =2g+M_{2i+1}+M_{2j}-X_i .
\]
This uses at most the full slack and the two indicated
payments. No further opposite payment at either of
these high corners is included. On a match with just
one low, the two neighbours can cover its positive
default by \(M_{2i+1}+M_{2j}\). If there are two lows,
both tests where used must match. The two half slacks
then fit in \(\rho_F\), and the high payments together
cover the two positive parts by
\eqref{eq:donors-alternate}. At any singleton in \(O\)
the two charges on this quadrangle vanish and we
use \(C_R=P_R=0\). With two high neighbours its
positive default is covered by the same simultaneous
payment argument.
\end{proof}

\subsection{Two adjacent lows on a quadrangle}

The two high positions, when present, use the same
high--high contact. Keeping its record can give a better
slack bound than minimizing over all high completions
before accounting for the charges. We explain how this
restriction is made and how the high payments enter.

\begin{lemma}\label{lem:levels-pair}
On a quadrangle with two adjacent lows, let \(s,r\)
be the radial side indices of the two exposures in
contact order, with index \(2u+t\) at slot \(u\) on
side \(t\). Write \(Y_0=X_R\). Use \(q_2\) of
Lemma~\ref{lem:gains-q2}, or the conditional replacement
\(q_2'\) described below for two highs. Write \(q_2'=q_2\)
when there is no replacement. With the high allowances
of Lemma~\ref{lem:donors-marks} take
\begin{equation}\label{eq:levels-pair}
 P_R=q_2'+
  \begin{cases}
     h_s+h_r-Q_0-Y_0^+ & HH,\\
     e_r & EH,\\
     e_s & HE,\\
     0 & EE .
  \end{cases}
\end{equation}
Here the scalar allowances \(e_s,e_r\) are indexed by
radial sides. The entries for \(P\) in \file{radial.iq}
satisfy \eqref{eq:levels-upper} on all such runs with at
least one end in \(S\). If both ends are in \(O\), use
zero signed levels.
\end{lemma}

\begin{proof}
For \(HH\) the separate account retains \(2K\) and
\(Q_0+(-Y_0)^+\). Together with the high increment \(P_R-q_2'\) in
\eqref{eq:levels-pair} these total
\[
                (K+h_s)+(K+h_r)-Y_0 .
\]
This is exactly the two high allowances less the low
defaults and their signed contact fee. With one high
the account already includes the opposite payment \(K\)
and subtracts \(Y_0\), so the increment is just the
additional amount at that high end.
For each of the \(6\,908\,629\) eligible marked sides
the calculation of \file{q139.bin} records the three
increments for \(HH,EH,HE\) in that order. When \(s=r\)
use the lesser of the two \file{q139.hh} entries for
\emph{both} ends before taking the minimum with \(m_s\).
Indeed a fixed reflected reversal identifies the two
endpoint readings without changing the face side. The
donor calculation can record both contributions to
the minimum in just the first column. With any other
equal indices the same convention can only decrease
the allowances. Either column still bounds \(q(Y_0)\)
from below by Lemma~\ref{lem:donors-marks}, since this
signed default sum is the same at both ends. This
pooling lowers the final \(HH\) increment at \(38\)
contact sides.

To implement the fixed direct reversal rule of
Lemma~\ref{lem:donors-marks}, test the marked spokes of
the \(16\,437\) specified high rows in all charts.
There are \(28\,121\) low slots with a possible match.
The strengthening changes \(78\) entries for \(HH\).
All three increments are checked to be nonnegative.

For a mask with any exterior, use ordinary charges
and take the two individual maxima, retaining the exact
value at an exterior. With two exteriors there is the
following additional exclusion test. Write \(u,v\)
for the exposed slots and \(f\) for the chart taking
the second low frame to the first. Form
\[
                   a=X e_u,\qquad b'=f X e_v .
\]
Interchange them exactly when the shared low--low
contact has side bit \(b=1\), meaning the face precedes
its first slot and follows the first \emph{exposed}
slot \(u\).
Take \(a\) and \(I b'\), with \(I\) the record reflection.
These are the two exterior records facing lows, each
read so that the quadrangle follows it. Their third fields
are blank. For either record \(c\) form the set of \(z\)
such that \((c[0],c[1],z)\) passes \(\operatorname{Fit}_3\),
allowing any first word in place of a blank. A choice
\(z\) in the first set requires \(\overline{z^*}\)
in the second. Indeed the next slot is on the contact
between the two exteriors and the second reading has
been reflected. This is necessary by
Lemma~\ref{lem:contact-words}. It excludes \(533\,704\)
cases among the tested \(EE\) entries.

For \(HH\) use the paired charges before compensation.
With \(p,q\) the respective observations, the common
contact requires
\begin{equation}\label{eq:levels-chord}
                        p=X(fq).
\end{equation}
In the cyclic steps \((u',v'),(v',w),(w,t'),(t',u')\)
of Lemma~\ref{lem:gains-q2}, \(w=p\) on the side
after the first low contact slot and \(w=Xp\) on
the side before it. Holding \(w\) fixed, require the
ordered record pairs \(Xv',w\) and \(Xw,t'\) at the
two high turns in the common frame. Use the same two
low activity bits and try all available high activity
bits at those pairs. Set the conditional bound to the
minimum of
\[
                  \min\{10^9,\lfloor 12r_F/U\rfloor\}
\]
over these choices. This restricts the minimization of
Lemma~\ref{lem:gains-q2} and includes the actual reading.
The result is at least \(q_2\) and can replace it,
using the same face slack once.

\paragraph{Both lows in \(S\).}
Use the following lookup for a conditional bound.
Each actual observation has a record-specific \(V_l\)
name in \file{parts.txt} at the exposed slot and sign.
When there is a replacement of this name by \(J_j\)
in a \(\mathrm Q\) row of \file{updates.txt}, use the
replacement as the name, regardless of any clipping in
the price calculation. Encode these names by \(l+1\)
and \(20\,000\,001+j\), respectively, multiplied by
the exposed sign. Use the sorted pair of signed names,
replacing a cancellation by two zeros. The index of
the contact side is retained.

The program \file{observations.rs} joins the two lists
at matching chord records and writes the requests to \file{obs.bin}. A relevant row has fields
\((\mathrm P,k,i,j,0,l_1,l_2)\), giving a contact
index, the two marked low turns, the mask and two
signed names. Check both turn indices against the
contact and the side they describe. Decode a nonzero
name through its slot, sign and record, following a
replacement back to its \(V\) row. Use a record only
when the slot and sign match the exposure and the
record is specified. Recover \(w\) from either record
as above. For no prediction, disagreement, or no
allowed high completion, give no increase. Otherwise
record the conditional bound less \(q_2\). These are
the increases in \file{extra.bin}, omitting zeros.

This procedure remains sound if the two exposures
have identical slot and sign. The lookup may then
use the last matching record for both predictions.
If they agree, the record satisfies
\eqref{eq:levels-chord} with itself. Since the map
\(q\mapsto X(fq)\) is bijective, the other actual
record must equal it. A cancelled pair gives no
prediction. Thus no gain can depend on an ambiguous
ordering. The use of a list of requests is harmless
because an absent key gets no increase, and for
multiple occurrences of a key we use the least increase.
Of \(1\,285\,490\) requests, \(1\,218\) have disagreeing
predictions and \(1\,120\,532\) keys have a positive
increase.

Now take every pair of observations admitted by
\eqref{eq:levels-chord} and the two presentation lists.
Use the sum of their individual signed paired maxima
less \eqref{eq:levels-pair}, with \(q_2'\) equal to
\(q_2\) plus the indicated increase. The maximum of
these results gives \(C_R\).

\paragraph{Exactly one low in \(S\).}
At the \(O\) end a marked side has zero charge.
For the \(3\,587\) contact sides in \file{mq.select},
compute the conditional bound directly for each
available \(w\). Index it by the observation at \(S\)
using \eqref{eq:levels-chord} and the orientation above.
There are \(42\,505\) such rows in \file{mqprice}.
The least over the observations on each requested side
agrees with \(q_2\). Maximize the signed paired charge
at \(S\) less \eqref{eq:levels-pair} with this conditional
value. On other sides use the unrestricted paired
maximum and \(q_2\). With two lows in \(O\) take
\(q_2'=q_2\) and \(C_R=-P_R\) at each possible mask.
This covers the remaining cases.
\end{proof}

\subsection{Files and counts}\label{subsec:levels-files}

The computed bounds in \eqref{eq:levels-upper} have
denominator \(2\Lambda=359\,251\,200\,000\) in parts
per billion, divisible by \(U\) and \(D_1\). Each binary
row consists of four unsigned 32-bit fields and one
signed 128-bit numerator, all little-endian. The first
field is the ASCII code of the indicated letter.
A numerator \(-2^{120}\) means no candidate survived.
For the ordinary bounds the analogous value is \(-2^{63}\).
The input checks bound the absolute numerators of the
\(V,v,J\) prices by \(3\,069\,697\,215\,286\,560\) and
of a conditional payment by \(1\,286\,821\,216\,778\,120\)
in units of \(1/D_1\). Thus a pair of signed levels less
a conditional payment is separated from \(-2^{63}\).
Scaling a signed 64-bit field by either \(2\Lambda/U\) or
\(2\Lambda/D_1\) gives magnitude below \(2^{81}\).
The marked adjustments use 32-bit fields scaled by
\(2\Lambda\). Even the sum of a hundred such terms of
either kind cannot reach the 128-bit sentinel.
For the binary searches the program checks strict order
by \((h,k,g)\) at each slot. It also checks that neither
the synthetic nor the \(\mathrm I\) records have six blanks.

In the following table \(m\) is the mask and \(l\) the
observation index, zero when unused.
\[
\begin{array}{llrr}
 \toprule
 \text{File}&\text{Key}&\text{Requests}&\text{Finite}\\
 \midrule
 \texttt{radial.pwb}&(W,i,p,q)&10\,055\,267&2\,157\,960\\
                    &(P,k,b,0)&13\,202\,458&8\,532\,588\\
 \texttt{radial.hh} &(I,i,0,0)&97\,724&96\,240\\
 \texttt{radial.iq} &(I,i,m,l)&690\,763&690\,207\\
                    &(P,k,b,m)&6\,967\,514&6\,428\,084\\
 \bottomrule
\end{array}
\]
The file \file{radial.hh} covers high pairs on triangles
with at least one enabled exposure. For \(I\) with a
low in \(S\), all other masks and face types are
covered by \file{radial.iq}. At a triangular \(O\) turn
this last file is needed only for exterior masks with
an enabled slot or a nonzero exterior level at one of
the two slots. At \(P\) on a quadrangle the file covers
all positive \(q_2\) masks with at least one low in \(S\).
Unlisted cases use the elementary bounds stated above
or the exclusions supplied by the corresponding
completion tests. Individual ordinary bounds in
\file{radial.bands} have denominator \(D_1\) and use
\(-2^{63}\) to flag an absent maximum.

The following directories are under \file{supplement/}.
\begingroup\raggedright
\begin{itemize}
\item \file{certificate/observations} supplies \file{updates.txt}.
In \file{generators/}, \file{paths/marked.rs} generates the selected
paths. The program \file{radial.rs} enumerates high readings in
the low frames to construct \file{levels.txt}, \file{literal.txt}
and \file{parts.txt}. It includes the addresses obtained from
the marked singleton and three-low comparisons. Additional marked
singleton addresses are numbered in lexicographic order by slot,
side and record.
The program \file{observations.rs} constructs \file{reach.bin}
from chart matches and \file{obs.bin} from the level names,
contacts, paths and word windows.
The \file{marked.inc} calculation under
\file{checks/chords}
gives \file{extra.bin}. The check of the two marked
turn coordinates is \file{marked-requests.rs} under
\file{stages}.
\item \file{certificate/radial} supplies the prices in
\file{values.txt} and the passive addresses in \file{passive.txt}.
The program \file{generators/synthetic.rs} derives \file{synthetic.txt}
from eligible contacts and the triangular high bounds.
The presentation, pricing and common corner tests in \file{lib/radial}
are in \file{levels.inc}, \file{prices.inc} and \file{paired.inc}.
\item \file{checks/radial}
contains \file{assemble.rs}. Its three choices
\(\mathtt Q,\mathtt M,\mathtt R\) build the marked
increments, the conditional mixed-pair prices, and the
full radial calculation, respectively. The high bill
is first verified using the compensation rows of the
presentation calculation alone. The complete run uses
the resulting high bounds and is required to give the
identical compensation and individual maximum files.
The release driver \file{arms.sh} also stages the latter
as \file{bands.txt} and the compensation rows as
\file{qq.txt}.
\end{itemize}
\endgroup

%% file: paper/donors.tex
\section{Payments at high owners}\label{sec:donors}

The purpose of this section and Section~\ref{sec:exterior} is to
finance the run inequalities. There are two kinds of dependence
among the payments. A choice of neighbour at one slot affects both
incident turns. Also, on some small faces the amount needed from
one owner depends on what another owner can contribute. We handle
the first dependence by a cyclic maximum at each high owner. For
the second we specify the transfers on the actual contacts and
faces before taking this maximum.

We count a payment with its sign. In particular a negative
payment reduces the amount available to the run. The account of a
high owner consists of payments to faces, plus transfers made, less
transfers received. We shall prove in Lemma~\ref{lem:donors-high}
that this account is at most \(a(v)\) for every high owner \(v\).
All assertions here hold simultaneously, for each fixed reading
of the contact map. We work with occurrences throughout. Recall the constants
\(K=2\,060\,000\), \(T_0=103\) and \(Q_0=547\).

\subsection{Files, exposures and direct payments}

Use the prices in \file{supplement/certificate/donors}.
The main payment checks are in \file{supplement/checks/donors}.
In \file{duty.txt} an entry \(\mathtt b,j,z\) has value
\(B[j]=z/D_1\), where \(D_1=28\,800\,000\) is in the header.
The rows starting with \(\mathtt e\) use the same denominator in
Section~\ref{sec:exterior}. Missing entries have value zero.
Write \(B_m[t]=B[10^6m+t]\). The set \(\mathcal T\) consists of
the \(877\) low rows of \file{statall}, all in \(S\).
The program \file{generators/owners.rs} lists the owners of
the slots with an ordinary \(B\) entry in \file{duty.txt}
and writes the nonzero support of \(B_{710}\) to \file{active.direct}. We write
\(u\in\mathcal T\) for a slot \(u\) when its owner belongs to this
set, and similarly for \(S,O\). Native slots and rows start at zero.
An absolute low slot is numbered across the low list, from
\(0\) through \(654906\). A high slot is specified by row and
local index.

At a low slot \(u\) write \(\chi=+1\) on the side after it and
\(\chi=-1\) before it. Its radial side index is
\[
                 s=2u+[\chi=+1].
\]
For an internal low-low contact use its raw class \(k\) from
Section~\ref{sec:closed}, with side index
\(r=2k+[\text{before the first slot}]\).
The donor program builds a combined contact list including
low--high contacts. Deleting those entries must leave the
same raw low--low list as in Section~\ref{sec:closed}.
The program compares every remaining triple, including the
flags, with \file{wide.edges} before using these indices.
A direct relative chart interchanges before and after across a
contact. A reflection preserves them. In the triangle tables a
fixed direct reversal uses \(r=2k\) on both sides. Such a
reversal has zero signed fee and the two side readings agree
under exchange. The tables for marked sides can retain both
indices.

Every low-high contact, with low slot \(u\), pays to its two
incident sides the following amounts, one to each occurrence.
The indicator \(\tau\) is one on a triangular side and zero
otherwise.
\begin{equation}\label{eq:donors-direct}
  \frac{K+[u\in\mathcal T]\big(B[u]+B_{710}[u]\big)}{2}
                -\tau B_{740}[u] .
\end{equation}
The \(99\) nonzero entries of \(B_{710}\) are on the slots
of \file{active.direct}, in \(\mathcal T\). The \(285\) nonzero
entries of \(B_{740}\) are in \(\mathcal T\) with exactly one
triangular side. Thus the full charge at this slot, in addition
to \(K\), is \(B[u]+B_{710}[u]-B_{740}[u]\) on \(\mathcal T\),
and zero elsewhere. The support checks use \file{duty.rs} in
\file{checks/triangles}. The splitting
applies also when a side belongs to a long walk.

Use the compensation in Lemma~\ref{lem:levels-contact} when
both sides use the alternative levels for a quadrangle with
two adjacent low and two adjacent high corners. If the two
levels are \(A'\) before and \(B'\) after, the extra required
at this contact is
\begin{equation}\label{eq:donors-qq}
                        (A'-B')^+ ,
                 \qquad x^+=\max(x,0).
\end{equation}
The data \file{qq.txt} have denominator \(D_1\) and \(2662\)
positive entries. A row \(h,j,u,g,z\) charges \(z/D_1\)
once when slot \(j\) of high row \(h\) faces \(u\) by chart
\(g\) from the high to the low frame, and both adjacent high
slots face non-lows. Both turns at \(j\) must be marked.
We allow the expense under this weaker condition even if
the actual compensation is not required. The compensation
increases both the boundary charge and its supporting
payment by the same amount.

On each quadrangle with a high corner opposite a low one,
include \(K\) at that high corner. Below we include it in
the stated total whenever such a corner is under discussion.
This payment and the two payments at a low-high contact
are distinct.

Finally use a transfer of \(2\,200\,000\) into a high owner
at each of the following four slots, provided its neighbour
there is non-low.
\begin{equation}\label{eq:donors-transfer}
 (84037,4),\qquad(84717,4),\qquad(302464,3),\qquad(217109,3).
\end{equation}
The neighbour pays, whether high or exterior. The rule acts
once for each indicated receiving end. If both ends were
receivers, the two transfers would cancel. Only the balance
across \(E\)-to-\(H\) contacts will remain in a sum over all
high owners.

\subsection{Triangle payments}

The following payments at high corners are additional to
\eqref{eq:donors-direct}. For a high turn use its value \(h'\)
in \file{donor.txt} of Lemma~\ref{lem:gains-elig}.
The lower bounds are \(4\,100\,000\) at triangular turns
and \(9\,100\,000\) at marks. Let \(\omega\) be the integer
array \file{oePW7.bin}, generated by the two cyclic
maximizations in \file{generators/high/main.rs}. It has
\(59309814\) signed little-endian \(32\)-bit entries,
all between \(0\) and \(8\,500\,000\).

We give the request convention in full. In \file{active.req},
the first field \(400\,000\,000+r\) specifies a pair on a
triangle, with fifth field \(v_r\). For a first field \(j\)
in \([500\,000\,000,600\,000\,000)\) the fifth field is a
saving and the last three fields are a quadrangular key
defined below. Consume the following line as continuation
data. Among the remaining lines the first field
\(600\,000\,000+s\) specifies a singleton on a triangle.
Write \(P_*\) and \(I_*\) for the two sets of specified
triangle indices. Membership is tested even when the
amount at that key is zero. There are \(21350\) distinct
pair indices, \(315\) singleton indices and \(145980\)
marked triples. The latter use \(2434\) distinct first
fields. Repeated pair requests have the same \(v_r\).

With no low on the triangle charge \(T_0\) at each high corner.
With just one low turn \(i\), the high neighbour facing
its slot \(u\) on side \(\chi\) pays
\begin{equation}\label{eq:donors-single}
             \min\{h',T_0+\lceil X_i^+/2\rceil\}
                     + I_h(u,\chi).
\end{equation}
For \(u\in S\) set
\[
 I_h(u,\chi)=[u\notin\mathcal T]\omega[58\,000\,000+s]
     +\begin{cases}
         B_{600}[s] & s\in I_*,\\
         B_{210}[s] & s\notin I_*,\ u\in\mathcal T,\\
         0 & \text{otherwise}.
       \end{cases}
\]
For \(u\in O\) set \(I_h(u,\chi)=0\). In maximizing the
bill we retain the array amount on the eight specified
sides of \(O\). These have \(s=39223,\ldots,39226\),
\(78861,78862,124061,124062\). Their \(B_{600}\) entries
all vanish and their array amounts are positive, so
discarding these payments is safe.

With two low corners let \(Y_0=X_R\) be their default
sum including the signed fee \(p_D\). Use \(Y\) for the
same sum with the two triangle overrides, using the
actual low-low contact label and zero on each spoke
to the high owner. Write \(t=12r_F/U\) for the triangle
slack, without contact slacks. The payment at H is
\begin{equation}\label{eq:donors-pair}
 U_h(r)+
 \begin{cases}
  \max\{T_0+Y,v_r\}-\lfloor t\rfloor & r\in P_*,\\
  \max\{-30\,000\,000,\min(h',T_0+Y-\lfloor t\rfloor)\}
        & r\notin P_* .
 \end{cases}
\end{equation}
If \(J\) denotes the condition that both low owners are
in \(\mathcal T\), the further signed term is
\[
 U_h(r)=[\neg J]\omega[r]+
       \begin{cases}
           B_{400}[r]&r\in P_*,\\
           B_{300}[r]&r\notin P_*,\ J,\\
           0&\text{otherwise}.
       \end{cases}
\]
In particular the \(400\) entry replaces the \(300\)
entry on a specified pair. This formula explains the use
of the triangle slack in the run test. Suppose \(t_*\le t\),
with \(t_*\le v_r+30\,000\,000\) on a specified pair.
Adding \(t\) to the payment and subtracting \(Y_0\)
gives at least
\[
 U_h(r)+\max\{T_0+Y-Y_0,\ t_*-30\,000\,000-Y_0\}.
\]
For the ordinary case use Lemma~\ref{lem:gains-elig},
which gives \(h'+t\ge T_0+Y\). For the specified case
use \(t-\lfloor t\rfloor\ge0\). In both cases this
spends the triangle slack once.

\subsection{Conditional payments on triangles}

Two mechanisms let the calculation use information about
the actual neighbours on a triangle. First, a single
conditional payment can depend on the two adjacent
states at the high owner. Second, a payment can be moved from one
high corner to the other on the same triangle.

\begin{lemma}\label{lem:donors-links}
For a triangular turn \(j\) of high row \(h\), consider a
row
\[
                         q,\ h,\ j,\ u,\ g,\ v,\ f
\]
of \file{active.arms}. The last four fields specify the
neighbours at slots \(j\) and \(j+1\) by their absolute low
slots and charts from H to their frames. The symbol \(654907\)
with chart field zero stands for a non-low. At a match add
\(B[q]\) to the bill of this high turn. These additions
cover the maximum of the conditional claims at that high
corner under the \(J\) readings of Section~\ref{sec:levels}.
\end{lemma}

\begin{proof}
The first field belongs to the \(730\) block and the amount is
nonnegative. A claim in \file{active.links} specifies this key,
\(I\) or \(P\), the index \(s\) or \(r\) respectively, and a
\(J\) label. The two files \file{levels.txt} and
\file{literal.txt} supply readings \((u,h,k,g)\) at low
slot \(u\), with \(k\) the slot on row \(h\) and \(g\) mapping
the high frame into the low one. In each reading check that
the two records at the contact are exchanged. Read the two
adjacent high records in the low frame, reversing their order
under reflection. If these two records and \(u\) identify a
unique label of \file{levels.txt}, allow \emph{all} high
readings giving that observation for this label. They are
found by indexing all high slot records and taking all
\(96\) charts at the queried low slot. Otherwise use the
individual reading. For \file{literal.txt} use each
individual reading, including both labels in a tie.
This permits every reading used for a claim, including
a grouped label resolved by the two neighbouring records.

In \(I\), the other high spoke faces a non-low. In \(P\),
try either traversal of the given low-low contact, using
both sides when the direct reversal is fixed. This
determines the second low radial slot. If \(a\) maps that
low owner's frame into the first, the high chart at the
second low is \(a^{-1}g\). On a side after \(u\), the
high turn starts at \(k-1\) if \(g\) is direct and at
\(k\) otherwise. On a side before \(u\) the choices
interchange. Require exchange at the second spoke on
this same turn. These tests are necessary in one common
chart, also when an owner recurs.

The program \file{arms.rs} enumerates the resulting
ordered transitions, checks that the key is unique per
transition and writes \file{active.arms}. The counts are
\[
\begin{array}{lrr}
 &\text{claims}&\text{matching readings}\\
 \text{individual in \texttt{literal.txt}}&7724&7724\\
 \text{grouped in \texttt{levels.txt}}&514&6110\\
 \text{individual in \texttt{levels.txt}}&2339&2339
\end{array}
\]
They account for all \(8051\) distinct entries of
\file{active.arms}. Multiple claims at one high turn
are covered by paying the maximum once. On a triangle
with two high turns apply this rule separately at each
of them.
\end{proof}

For the second mechanism write \(z_0=B_{700}[0]\) and
\(z_1=B_{700}[1]\). Both are nonnegative. Use the transfer
list \file{active.trade} only at a triangular H turn \(j\)
with exactly one low neighbour. Its key specifies the high
row, \(j\), a bit \(\delta\) indicating that the low is
across slot \(j+\delta\), the low slot \(u\), and the chart
\(g\) taking that low into the high frame. This chart has
the inverse direction to those in \file{active.arms}.
Include the signed entry from this list in the high bill.

\begin{lemma}\label{lem:donors-trade}
These signed entries need no change to the total payment
on a triangle with two high corners. On a triangle with
one low, one high and one exterior corner, the following
deductions from the payment suffice.
\begin{equation}\label{eq:donors-trade}
\begin{array}{crr}
 \text{low turn}&\text{mask}&\text{deduction}\\
 34371&2& z_0\\
 20865&1& z_1
\end{array}
\end{equation}
The first bit of the mask indicates E at the first exposed
slot of the low turn and the second bit indicates E at its
next slot.
\end{lemma}

\begin{proof}
The four signed entries decreasing the bill have the
following data. The last column gives the subscript of
the amount subtracted.
\[
\begin{array}{rrrrrr}
 h&j&\delta&u&g&\text{subscript}\\
 102471&1&0&34371&74&0\\
 30506&1&0&34371&74&0\\
 14549&2&1&34371&31&0\\
 294983&0&0&20866&35&1
\end{array}
\]
In each case the two known positions fix the other slot
at the low turn and both required records at the third
corner. The low turn precedes slot \(u\) if and only if
\(\delta=0\) and \(g\) is direct, or \(\delta=1\) and
\(g\) is reflected. This gives \eqref{eq:donors-trade}
when the third corner is exterior.

For a third high corner, exchange the two remaining
outward records in the common frame. Try each of the
\(96\) charts \(y\) carrying that high into this frame.
Take the inverse images of the records and read the
pair in turn order, reversed for a reflection. In this
reading the bit at the third corner is \(1-\delta\)
for \(y\) direct and \(\delta\) otherwise, and its low
chart is \(y^{-1}g\). Scan all unmarked high turns for
this pair. The program \file{trade.rs} in
\file{checks/trades}
performs these tests and recovers the list exactly,
with \(166\) entries with a plus sign. Thus each
expense decrease on a triangle with two high corners
has a matching increase of the same size. A high
corner of this triangle can balance only the single
other high corner. An unmatched increase only enlarges
the bill being tested.
\end{proof}

There is also a possible subtraction \(B_{720}[461]\)
at the turn just before slot zero of high row \(287521\),
when that slot faces \(461\) in high-to-low chart \(6\)
and the preceding spoke faces a non-low. This entry and
\(z_1\) are both zero in the certificate.

\subsection{A marked turn with one low neighbour}

We give a common calculation for the quadrangles used
in the observation tests and for longer faces. Only the
marks at an owner are known when computing its bill.
We therefore take an upper bound over the possible
openings of each mark, using the actual neighbours where
they are specified.

Suppose a high turn has one low neighbour and one non-low
neighbour in radial order. The given low touches the turn
through radial side \(s\) of a marked low turn \(i\).
Define
\[
 j_i=\lceil X_i^+/2\rceil,\qquad f_i=Q_0+j_i,\qquad
       q(Y)=\min\{9\,100\,000,Q_0+\lceil Y^+/2\rceil\}.
\]
Try every eligible low-low extension through the other
slot of turn \(i\) on this side. For each extension let
\(Y\) be the sum of the two default amounts and the signed
low-low fee, using the extension's native turns. There
are no marked overrides. Set
\[
  \mathrm{basic}_s=(f_i-K)^+,\qquad
  m_s=\max\big(\{\mathrm{basic}_s\}\cup
                      \{q(Y):\text{such an extension}\}\big).
\]
By Lemma~\ref{lem:marked-high},
\(X_i\le7\,499\,259\) and \(Y\le18\,199\,429\).
In particular \(f_i<9\,100\,000\).

Here is a compatibility test for an extension. In a
quadrangle, if the extension ends at a second low, the
fourth position faces the outer spoke there and the
remaining spoke of the given high turn. Transport the
two records into the high frame and exchange each.
A fourth high position requires these two records at
consecutive slots of a marked high turn in some chart.
Test both orders against the set of all such pairs in
the high register, admitting all \(96\) charts. The
resulting set of normalized ordered pairs has \(47161\)
members. A failed test excludes a fourth high position
on this extension. A fourth exterior position remains
possible.

For a particular high reading on this radial, form
the following upper charge:
\begin{equation}\label{eq:donors-markcharge}
 A=\min\left\{K+h',
       \max\left(\{f_i\}\cup
             \{K+d(Y):\text{such an extension}\}\right)\right\}.
\end{equation}
Ordinarily \(d(Y)=Q_0+\lceil Y^+/2\rceil\). For the
\(16437\) distinguished rows of \file{q139.allow} set
\(d(Y)=0\) on failed tests. These rows are processed
first. On them let \(w\) be \(A-K\) clipped to
\([0,9\,100\,000]\). Form two arrays by taking minima,
using \(2147483647\) for a missing value.
\begin{itemize}
 \item In \file{q139.he} enter \(w\) at side \(s\).
 \item For every passing extension enter \(w\) in
 \file{q139.hh} at its raw contact side. Put the
 entry at the end adjacent to the given high position,
 with the following conventions for a tie in the raw
 contact order. At a fixed direct reversal enter it
 at both ends of both sides. At a fixed reflected
 reversal retain the particular side and enter the
 value at the first end for either traversal.
\end{itemize}
The arrays have \(1309814\) and \(13817258\) entries,
respectively. The latter uses the \(6908629\) eligible
marked class sides in increasing order of \(2k+b\),
then the two ends in class order.

For a marked contact side exposing the same radial
side index at both ends, use the smaller of its two
stored entries at \emph{each} end. Indeed a reflected
change of endpoint keeps the side. In particular, if
\((i,i,g)=(i,i,g^{-1})\) with \(g\) reflected, then
both traversals test the same native slot with the same
chart and side. A reading at either occurrence can
therefore contribute to the first entry. The second
entry alone gives no bound there. The minimum at both
ends includes every contribution on that side and
does not pool distinct sides. For a fixed direct reversal the
side switches, which explains the four entries
used above. In the register the \(937\) marked sides
with equal exposed indices are all fixed reflected
reversals. At \(38\) of them the common minimum is
strictly smaller than \(m_s\) at an end with no
separate entry. The calculation in \file{selfkk.rs}
of \file{audit/reflections}
verifies these cases directly.

Off the distinguished list there is one optional
decrease in \eqref{eq:donors-markcharge}.
If no extension passes, replace \(A\) by
\[
        \min\{A,\max(f_i,K+\text{\texttt{q139.he}}[s])\}.
\]

\begin{lemma}\label{lem:donors-marks}
Write \(e_s=\min(m_s,\text{\texttt{q139.he}}[s])\).
A quadrangle with consecutive low positions and a high
adjacent to an exterior position can use \(K+e_s\) at
that high corner. For consecutive low positions and two
high positions define \(h_s\) at each exposed side as the
minimum of \(m_s\) and the entry of \file{q139.hh}
read with the preceding convention.
On a fixed direct reversal replace \(h_s\) by its maximum
with \(\mathrm{basic}_s\), or with \(m_s\) if no marked
spoke of any distinguished row can match this radial
record. Then \(K+h_s\) is available at this high corner,
and \(h_s\ge q(Y)\) on the actual extension.

When the given low is the only low position on the
quadrangle, the adjacent high can give
\[
 M_s=\begin{cases}
       \max(f_i,K+e_s)&\text{if there is an eligible extension},\\
       f_i&\text{otherwise}.
     \end{cases}
\]
The indicated amount includes the opposite payment
whenever it applies.
\end{lemma}

\begin{proof}
Every bound \eqref{eq:donors-markcharge} covers \(f_i\)
and, with any extension, at least \(K\). A distinguished
row therefore covers \(K+e_s\) in the latter case.
For ordinary rows the initial charge covers \(K+m_s\)
by \(h'\ge9\,100\,000\), and the optional decrease still
leaves \(K+e_s\). These facts give the first and last
claims.

In the case of two high corners the actual extension
passes, so the optional decrease is unavailable. For
each distinguished reading giving a passing extension
the recorded value covers \(q(Y)\), by the same lower
bound on \(h'\). On a fixed direct reversal, the two
sides agree under exchange and have the same \(Y\).
At a reflected contact with equal radial side indices,
the two entries being pooled concern the same raw side,
so their \(Y\) also agrees.
The entries pooled in that case still cover \(q(Y)\).
The universal bound \(f_i\) and the presence of an
extension give at least \(\mathrm{basic}_s\) beyond
\(K\). If there is no distinguished match, the actual
high must be ordinary, so the amount beyond \(K\)
can be raised to \(m_s\). These statements justify
the two possible strengthenings. The resulting
inequalities are for the actual high readings even
when distinct extensions share an index.
\end{proof}

\subsection{Other marked turns}

A high corner with no low spoke pays \(Q_0\), plus \(K\) on
a quadrangle if opposite a low. On a longer face \(Q_0\)
suffices as the corner payment for any high corner.
The direct sides are still paid by \eqref{eq:donors-direct}.
It remains to discuss a high corner of a quadrangle with
both adjacent positions low.

\paragraph{Opposite non-low.}
If the opposite corner is exterior use \(Q_0\) at the high turn.
With two opposite high corners write \(J=j_i+j_{i'}\)
for the two low turns. Use \(Q_0+J\) at each high position
except in the following case. When one high turn is turn
\(4\) of row \(199323\) and the opposite is on a
\emph{different} high row, pay respectively
\begin{equation}\label{eq:donors-alternate}
         Q_0+(J-1\,300\,000)^+,\qquad
         Q_0+J+1\,300\,000 .
\end{equation}
Their sum is at least \(2Q_0+2J\), covering the
positive parts of the two low default values together.
Both values fit under \(h'\), since the larger is at
most \(8\,799\,807\). This redistribution is made
per quadrangle. When both high corners have row
\(199323\), the ordinary amounts apply.

\paragraph{Opposite low.}
This is a run \(W\). Write \(R\) for the run and
\(Y=X_R\), using the two internal contact fees.
Put \(c_*=j_i+j_{i'}\) at the two adjacent low turns
except that \(c_*=0\) at high row \(199323\). A request
for this run is indexed by the middle low turn and the
two directed contact codes there and at the next slot.
A code \(2k\) uses the retained presentation of a
low-low class, \(2k+1\) the reciprocal. If identical
use \(2k\). The first field \(q\) and the fifth field
\(s_*\) of a marked request specify the payment.
Including \(K\) for the opposite low, use
\begin{equation}\label{eq:donors-wall}
\begin{aligned}
 A_0&=K+\min\{h',Q_0+Y-\lfloor b(F)\rfloor\},\\
 A_W&=\begin{cases}
    \max(A_0,Q_0+c_*) &\text{without a request},\\
    K+Q_0+Y-\lfloor b(F)\rfloor+s_*+B[q]
                                      &\text{with a request}.
      \end{cases}
\end{aligned}
\end{equation}
The specified formula uses the saved amount on that
particular triple, even if the duty key occurs in
several requests. The integer test includes \(A_0\)
as an alternative in every case. Using the ordinary
additional amount \((Q_0+c_*-A_0)^+\) and the
specified change on the same occurrence is forbidden
by this single-payment rule.

\subsection{Verification on the entire high register}

\begin{lemma}\label{lem:donors-high}
The stated high payments are available simultaneously.
Their sum over all face and contact occurrences, with
the deductions of Lemma~\ref{lem:donors-trade}, is at
most
\[
                   \sum_{v\in H} a(v)+2\,200\,000\,n_{EH},
\]
where \(n_{EH}\) counts the transfers of
\eqref{eq:donors-transfer} received from exterior owners.
\end{lemma}

\begin{proof}
We describe the bound used by \file{check.rs}. It
maximizes the high bill separately at each declaration
and keeps a common choice of neighbour on the two
sides of each slot. Maximizing each corner separately
would lose this constraint.

\paragraph{States.}
At a high slot take a non-low symbol \(\bot\) and one
state for every possible low slot and relative chart.
Apply the eligibility test of
Section~\ref{subsec:closed-contacts} also to a low-high
contact. It uses the actual records, their D4 tags, and
the same physical conditions on triangular sides.
In particular, a record at one end must be the exchange
of the record at the other, in the same chart.

To enumerate these choices, map the exchanged first
record to its least image, trying direct and reflected
charts, and take every map carrying the second record
to that image. Composing with the inverse of the first
map gives every relative chart, including ties from
symmetries. The calculation generates \(230922404\)
low-low and low-high classes before eligibility,
retaining \(155341586\). In the low-low subsequence
there are \(28997078\) raw classes, with \(19354374\)
eligible. The raw indices are assigned before testing
eligibility. Use both directed views with reversal of
the side on a direct change of endpoint. The signed fee \(p_D\) is applied once per internal low-low side. The
program uses the \(13603\) nonzero contact labels and
\(123112\) override entries from the low data for
unmarked turns.

\paragraph{Direct charges.}
For state \(x\) at slot \(j\) of a fixed high owner
let \(d_j(x)\) include both sides in \eqref{eq:donors-direct}
if low. At \(\bot\) deduct \(2\,200\,000\) at a
designated receiving slot and add \(2\,200\,000\)
wherever the high slot record could be the exchange
of any designated receiving record in any chart.
A deduction is thus made only for an actual receipt.
An outgoing obligation may be overcounted. Only the
one neighbour can receive on this contact.

\paragraph{Turn charges.}
Let \(C_j(x,y)\) bound the charge at turn \(j\),
given consecutive states \(x,y\), including the
opposite amount if applicable. At a triangle the two
low states, if both present, determine the needed
low-low contact. If the maps from the two low frames
to the high frame are \(a,b\), the map from the second
low frame to the first is \(a^{-1}b\). Require this
contact in the eligible list with the prescribed
slots, and recover \(12r_F\) by negating the sum of
the three D4 side amounts. Compute \(Y\) from the
actual contact labels. These steps determine
\eqref{eq:donors-pair}. A triangle with one low uses
\eqref{eq:donors-single}. Both cases include the
applicable conditional amount of Lemma~\ref{lem:donors-links}.
Include all signed bill entries from the test of
Lemma~\ref{lem:donors-trade}. The turn may be omitted
only if a necessary contact fails.

At a mark, two non-low states admit \(Q_0+K\), and
with exactly one low state use
\eqref{eq:donors-markcharge} as adjusted in
Lemma~\ref{lem:donors-marks}. Both bounds also cover
a long face. With two low states take the maximum over
the following alternatives.
\begin{itemize}
 \item Allow \(Q_0\) for a long face or an exterior
 opposite. For a possible high opposite, take the
 remaining marked contact at each adjacent low,
 exchange the records and read the second extension
 before the first in the common chart. Check the
 required ordered pair at a marked high turn, reversing
 the order on reflection.

 At row \(199323\), if such a high match exists, allow
 \(Q_0+J\), with the decrease in
 \eqref{eq:donors-alternate} at turn \(4\) only when
 the pair cannot occur at either marked turn of row
 \(199323\). At all other high rows allow \(Q_0+J\)
 unconditionally. Where a match with that particular
 turn \(4\) is possible, allow the increase in
 \eqref{eq:donors-alternate} too. The test of the
 increase includes all \(96\) images. Hence every
 decrease made in this upper bound is justified and
 every actual increase is covered.

 \item For a low opposite, extend each of the two
 low states by every eligible low-low exchange through
 its other marked spoke. Require the same opposite
 low turn and the same chart into the high frame
 from both extensions. A matching pair determines
 the two internal codes and all four side amounts.
 It gives \(2U b(F)\) by adding, on each side, its
 contact allowance less twice the D4 side amount.
 Apply \eqref{eq:donors-wall} in full. When a
 specified request is present retain its own signed
 amount as one alternative. It cannot be combined
 with the gain of another alternative.
\end{itemize}
The separable bound \(Q_0+j_i+j_{i'}\) at an ordinary
row can be processed by maximizing over the first
low slot and adding the term for the second.
At row \(199323\) the ordered pairs are instead
handled individually.

\paragraph{Closure.}
For \eqref{eq:donors-qq} let \(z_j(x)\) be its table
entry at slot \(j\) with low state \(x\), zero when
absent or at \(\bot\). A bit \(\eta\) records whether
the preceding state was non-low. Start at a layer of
smallest width and fix an initial state and bit.
Give that pair value zero and all others value
\(-\infty\). At each turn advance from \((x,\eta)\)
to \((y,[x=\bot])\) by adding
\[
       d_j(x)+ C_j(x,y)+\eta[y=\bot]\,z_j(x)
\]
and taking the maximum for each destination.
On completing a circuit keep just the value at the
initial pair, then maximize over all starts. If the
row has no possible positive compensation the bit
can be omitted. Every real reading follows a closed
path in this calculation. Each incident face
position and each direct side is counted once.
An assignment used in this upper bound need not
extend to a cover.

Let \(B_v\) be this maximum multiplied by \(D_1\).
The exact comparison, made by signed integer
arithmetic with overflow checks, is
\begin{equation}\label{eq:donors-check}
    D_1\big(12S'(v)+209000\,U c(v)\big)-U B_v\ \ge\ 0 .
\end{equation}
The first register field is already \(12S'(v)\).
For the recurrence, the value \(-2^{100}\) representing
\(-\infty\) is separated from every finite sum. The
unscaled integer turn amounts fit in signed \(64\)
bits, \(D_1<2^{25}\), the finitely many signed table
entries have absolute numerator less than \(2^{64}\),
and a path has at most \(24\) steps. These bounds
give absolute value below \(2^{96}\) for any finite
partial sum.

\begin{center}
\begin{tabular}{lr}
\toprule
High declarations tested & \(542\,030\)\\
High turn positions & \(3\,463\,089\)\\
Largest width at the starting layer & \(171\)\\
Positive compensation entries tested & \(2\,662\)\\
Negative differences in \eqref{eq:donors-check} & \(0\)\\
Smallest difference, at high row \(32485\)
   & \(34\,077\,196\,800\,000\)\\
\bottomrule
\end{tabular}
\end{center}
The simultaneous claim now follows by summing the
individual comparisons. Transfers between high
owners cancel. Lemma~\ref{lem:donors-trade} accounts
for the signed triangular entries. The remaining
receipts are exactly the stated transfers from
exterior owners.
\end{proof}

\paragraph{Reproduction.}
The driver \file{stages/arms.sh}
checks the four triangle transfers, verifies the
conditional dictionary and runs the high and
exterior comparisons. The radial calculation first
produces the charges in \file{qq.txt} without using
either output of the marked test. The high comparison
generates \file{q139.he} and \file{q139.hh}, then
the full radial computation checks that its list of
compensations is identical. The file \file{high.tsv} gives
the row number, minimum width, number of compensations and
exact balance numerator at every high owner. This order is useful
because it avoids any dependence of the high maxima
on a presumed marked allowance. The independent
check repeats the cyclic comparison and resolves the
conditional claims by direct enumeration in the low
chart. The programs in
{\small\file{audit/donors}}
use the same data and give the same minimum.

%% file: paper/exterior.tex
\section{Payments at exterior owners}\label{sec:exterior}

A contact with a low neighbour can cost more on one side
than on the other. We choose amounts on the two sides
with a prescribed sum. First we make one choice that covers
the ordinary payments for every cyclic list of neighbours.
For the signed fees of Appendix~\ref{sec:potentials} we use
the same calculation with the turns of an exterior declaration
taken together.

\subsection{The ordinary payments}

Fix \(v\in E\). We use the same absolute slot indices, low contact
indices \(k\), and set \(\mathcal T\) of 877 low declarations as in
Sections~\ref{sec:closed} and~\ref{sec:donors}. Write \(E[j]\) for the
entry with letter \(\mathtt e\) and index \(j\) in \file{duty.txt},
divided by \(D_1=28800000\), with omitted entries zero. In a condition
on a low slot, membership in \(\mathcal T\) means membership of its
declaration.

For each contact with a low neighbour, let \(i\) be its slot at that
neighbour. The payment is
\begin{equation}\label{eq:exterior-direct}
 K+d_E(i),\qquad
 d_E(i)=
 \begin{cases}
 E[i] & i\in\mathcal T,\\
 1657500 & i\notin\mathcal T .
 \end{cases}
\end{equation}
Use half on each side. Also pay \(K=2060000\) at a quadrangular
corner of \(v\) opposite a low position. The ordinary corner payment
at each mark is \(E_0=32700000\). These three amounts are separate.
In particular the opposite payment is made once even if both positions
adjacent to the corner are low.

For the additional amounts on triangles let \(t_E\) and \(e\) be
the signed integer arrays \file{ee85.bin} and \file{e37single.bin},
of respective lengths \(59309814\) and \(1309814\). The program
\file{generators/exterior-grants.rs} obtains them by iteration
from the preliminary prices. The checks below use the resulting
amounts with the final prices. The arrays use
zero-based indices and little-endian signed 32-bit entries, in parts
per billion. The radial side at low slot \(i\) has code \(s=2i+a\),
where \(a=1\) after the slot and \(a=0\) before it.

On a triangle with a single low position the contact of that position
with \(v\) specifies one such side \(s\). On a triangle with two low
positions let \(s,t\) be the sides at their contacts with \(v\).
Let \(k\) be the raw index of the contact joining the two lows, and
write \(r_c=2k+b\) with \(b=0\) after the first slot of the retained
reading and \(b=1\) before it. Use \(b=0\) on both sides for a fixed
direct reversal. In that case reversing the reading interchanges the
two exposed sides and leaves their sum unchanged.

Write \(i_s=\lfloor s/2\rfloor\) and let \(n_{\mathcal T}\) count
the two low positions in \(\mathcal T\), with multiplicity. The signed
triangle increments are
\begin{equation}\label{eq:exterior-triangle}
\begin{aligned}
 z_E(s)&=e[s]+
 \begin{cases}
 E[210000000+s] & i_s\in\mathcal T,\\
 t_E[58000000+s] & i_s\notin\mathcal T,
 \end{cases}\\
 u_E(r_c)&=e[s]+e[t]+
 \begin{cases}
 E[300000000+r_c] & n_{\mathcal T}=2,\\
 t_E[r_c]-[n_{\mathcal T}=1] & n_{\mathcal T}<2 .
 \end{cases}
\end{aligned}
\end{equation}
Here and below brackets around a condition denote its indicator.
In particular the subtraction in the last line applies also at a
zero entry. Of the \(1309814\) radial sides, the \(64314\) with
\(e[s]\ne0\) are all triangular sides outside \(\mathcal T\).
This can be checked by scanning the slots in order and testing the
mark and membership bits for each nonzero entry. Thus the singleton
calculation can read \(e[s]\) just outside \(\mathcal T\).

Denote the ordinary corner payment including any such increment
by \(P_v(F)\), indexing by the occurrence of \(v\) on \(F\).
It is \(E_0\) on a mark and \(T_0\) on a triangle with no low position.
On a triangle with one low turn \(i\) it is
\(T_0+X_i^++z_E(s)\), where \(x^+=\max(0,x)\).
On a triangle with two low turns it is \(T_0+Y^++u_E(r_c)\).
Here \(T_0=103\), and \(Y\) is the sum of the two applicable
\(X_i^*\) and the signed \(p_D\) on the low-low contact.
The ordinary direct and opposite payments are outside \(P_v(F)\).

\subsection{Balancing opposite sides}

Put \(\tau=34969000\) and \(\delta_i=d_E(i)-1657500\).
A low contact with \(v\) has two sides labelled by the two radial
codes at the low end. Write \(\bar s\) for the other side of \(s\).
We shall use the following elementary observation twice.

\begin{lemma}\label{lem:side-balance}
Suppose that opposite sides are to receive amounts of sum \(2h\).
Prescribe a lower bound on each amount and a list of requirements
\(\lambda_s+\lambda_t\ge D\), allowing repeated sides.
Start \(\ell_s\) at its prescribed lower bound. For every requirement
raise the two bounds as necessary to satisfy
\begin{equation}\label{eq:exterior-raise}
   \ell_s\ge D-2h+\ell_{\bar t},\qquad
   \ell_t\ge D-2h+\ell_{\bar s}.
\end{equation}
If the bounds stabilize with
\(\ell_s+\ell_{\bar s}\le 2h\) for every \(s\), the amounts
\[
       \lambda_s=h+\tfrac12(\ell_s-\ell_{\bar s})
\]
satisfy all the requirements.
\end{lemma}
\begin{proof}
The two amounts on opposite sides sum to \(2h\).
The bound on \(\ell_s+\ell_{\bar s}\) gives
\(\lambda_s\ge\ell_s\). Adding the two inequalities in
\eqref{eq:exterior-raise} gives \(\lambda_s+\lambda_t\ge D\),
also when \(s=t\).
\end{proof}

The ordinary payments use \(h=\tau\). We include an extra
\(\tau-E_0=2269000\) per mark for use at quadrangular corners.

\begin{lemma}\label{lem:exterior-side}
For \(v\in E\) of degree \(d\) with \(m\) marks,
\[
 \sum_{F\text{ at }v}P_v(F)
   +\sum_{i\text{ facing }v\text{ at a low end}}\delta_i
   +2269000m\ \le\ \tau d .
\]
\end{lemma}

\begin{proof}
For each radial side \(s\) at a low slot \(i_s\) initialize a number
\(\ell_s\). On a mark set it to \(\tau+\delta_{i_s}\). On a triangle
whose low turn is \(i\), set it to
\[
             2(T_0+X_i^++z_E(s))-\tau+\delta_{i_s}.
\]
This covers a triangle with one low position when the other
incident side at \(v\) supplies \(\tau\). On each eligible
triangular side of a low-low contact let \(s,t\) be the
exposed sides. For \(P=T_0+Y^++u_E(r_c)\) require
\[
           \lambda_s+\lambda_t\ge 2P+\delta_{i_s}+\delta_{i_t}.
\]

Here is the finite verification of these requirements. Enumerate
the low-low contacts as in Section~\ref{sec:closed}, before taking
the selection of any subsets of low owners. Test the two physical
flanks and keep both directions of every eligible reading,
with a single copy at a fixed reversal.
If the joining slot at one end is \(j\) and the triangle is after
\(j\), the radial slot at that end is \(\operatorname{next}(j)\)
and its side is before it. For a triangle before \(j\) take
\(\operatorname{prev}(j)\) and its after side. At the other end
the triangle is on the opposite native side for a direct chart
and the same native side for a reflection. These rules determine
the two side indices and the two low turns. To obtain \(Y\) use
the contact label for the joining slot, zero for the exterior
slot, and the sign of \(p_D\) at the retained reading.
Every actual two-low case occurs in this enumeration.

There are \(28997078\) raw contacts. On eligible triangular sides
the counts by \(n_{\mathcal T}=0,1,2\), before adding reverse
directions, are respectively
\(30152778,1605594,41747\).
Of these, \(23015\) have a fixed reversal. For a reflection
the two exposed side indices coincide, so the reverse
inequality is identical. For a direct chart the opposite
triangular side gives the reverse inequality, since \(p_D=0\)
by \eqref{eq:closed-reversal} and the two terms of the tagged
sum are exchanged.
Raise the left sides of \eqref{eq:exterior-raise} to the maximum
of their current values and all required right sides.
The independent verification uses the previous sweep throughout
each update and checks all inequalities again after stabilization.
The exact results are
\[
\begin{array}{lr}
 \text{directed comparisons} &63577223\\
 \text{positions raised in successive sweeps}&9825,\ 81,\ 14,\ 0\\
 \max_s D_1(\ell_s+\ell_{\bar s})&2014214400000000 .
\end{array}
\]
The maximum is \(2D_1\tau\), attained separately for slots incident
with zero, one and two marks. Both of the following supplement directories
contain a \file{check.rs} and a \file{replay.txt}.
\begin{center}\small
\file{checks/donors}\\
\file{audit/exterior}
\end{center}
The first program updates in place. The second gives the
synchronous counts above. Both use integer numerators
on denominator \(D_1\).

Lemma~\ref{lem:side-balance} therefore gives the required
amounts \(\lambda_s\) on contacts with lows.
At a contact of \(v\) with a non-low neighbour assign \(\tau\)
to both sides. For a corner at \(v\) take half the sum of the two
incident side amounts. On a two-low triangle we have
\(\lambda_s+\lambda_t\ge 2P+\delta_{i_s}+\delta_{i_t}\).
With just one low the initial bound plus \(\tau\) suffices.
With no low both side amounts are \(\tau\).
At a mark each low side supplies at least \(\tau+\delta_{i_s}\).
Thus each corner covers its payment, half the adjustment for
each incident low slot, and the claimed extra at a mark.
The half sums total \(\tau d\) around \(v\), proving the lemma.
No positivity assumption on the adjustments was used.
\end{proof}

\subsection{Transfers and the remaining amount}

Write \(r\) for the number of contacts of \(v\) with lows,
\(s=d-r\), and \(t\) for the number of quadrangular corners at \(v\)
opposite a low. Let \(k\) count the outgoing transfers of \(2200000\)
in \eqref{eq:donors-transfer}. Such a transfer is made on a contact
to a specified high slot, so \(k\le s\), and \(t\le m\).
Include all these outgoing transfers in the expense \(C(v)\) at \(v\),
along with the ordinary direct, opposite and corner payments.
In the global account they are received at the high ends.

Write \(\eta(v)=12S'(v)/(Ud)\). Appendix~\ref{sec:roster}
defines the weighted register \(\mathcal R^*\), its sublist
\(E_{140}\) of exterior declarations with
\(\eta<55\,000\,000\), and the number \(N_D\) of distinguished
slots. Put \(B_0=15\,849\,001\) and set
\begin{equation}\label{eq:exterior-rate}
\begin{aligned}
 \alpha_v&=
 \begin{cases}
 \eta(v)-39\,000\,000 & \text{on }E_{140},\\
 B_0 & \text{otherwise},
 \end{cases}
 &
 \Xi_v&=
 \begin{cases}
 0 & \text{on }\mathcal R^*,\\
 34\,000\,000N_D & \text{otherwise}.
 \end{cases}
\end{aligned}
\end{equation}
The allowance \(\alpha_v\) is available at each turn.
The reserve \(\Xi_v\) belongs to the whole owner. In particular,
a registered declaration outside \(E_{140}\) has the constant
allowance \(B_0\) and zero reserve.

\begin{lemma}\label{lem:exterior-budget}
All ordinary payments at \(v\) and its outgoing transfers can
be made simultaneously. Their total satisfies
\begin{equation}\label{eq:exterior-sharing}
 \begin{aligned}
  a(v)-C(v)&\ge d(\alpha_v+174166)+\Xi_v+1517500s\\
           &\qquad{}+2200000(s-k)+2060000(m-t).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:exterior-side} gives
\[
 C(v)\le \tau d-2269000m+1657500r+K(r+t)+2200000k .
\]
Subtract this from \(12S'(v)/U+209000(12-2d-m)\).
Substitution of \(r=d-s\) gives
\[
 a(v)-C(v)\ge
 \frac{12S'(v)}U+2508000-39104500d
   +1517500s+2200000(s-k)+2060000(m-t).
\]
Apply Lemma~\ref{lem:roster-reserve} and use
\(39278666-39104500=174166\).
\end{proof}

\subsection{When the transfer cannot occur}

The term \(2200000(s-k)\) in \eqref{eq:exterior-sharing}
allows an extra payment when a non-low contact does not send
the specified transfer. In a short face this can often be
certified by the reading at a nearby low slot.

\begin{lemma}\label{lem:exterior-masks}
Suppose that on the same short face a high position is
adjacent on one side to \(v\) and on the other to a low
position. At the low slot facing this high position take the
bit of \file{e119exc.txt} for the side on this face. The
bit values for triangle before, triangle after, mark before
and mark after are \(1,2,4,8\), respectively. A missing
entry means a zero mask. If the bit is clear the contact
from \(v\) to this high position sends no transfer.
\end{lemma}

\begin{proof}
At each of the four possible high receiving slots in
\eqref{eq:donors-transfer}, consider both adjacent slots in
the high reading. The preceding slot has the common face
after it, the following slot before it. Map the adjacent
slot record into the low reading by each of the 96 charts,
exchange its two triples and mark every low slot giving
that record. The native side switches for a direct chart
and is preserved for a reflection. The mark is determined
on that side. This includes every possible placement of
the required low contact if the transfer occurs.
The union of the indicated bits gives \(2156\) nonempty
masks with counts \(17,31,1011,1180\) in the stated bit
order. In the two directories cited in the proof of
Lemma~\ref{lem:exterior-side}, \file{cancel.rs} in the first
generates the masks. The independent test \file{adjacent.rs}
in the second maps the low records into the high frame and
gives exactly the same masks.
\end{proof}

\subsection{Division among incident faces}

We specify how to use \eqref{eq:exterior-sharing}. The terms
in the following list refer to distinct parts of its right
side. All counts are of incidences, including on a walk that
visits an owner more than once.

\begin{itemize}
\item Give each corner \(\alpha_v\). This is the exterior
contribution used in the face minima in Appendices~\ref{sec:gains}
and~\ref{sec:walls}. On a named face the exterior fee
calculation uses only the remainder \(\Delta_F\) of
\eqref{eq:potentials-residual} after allowing for the amount
already taken from the rate and the face slack together.
\item The separate \(174166\) at a corner can be used once
on a triangle with a low, or on a quadrangle with two adjacent
lows or three lows. On a quadrangle with one low or two
opposite lows, give \(87083\) to each adjacent low occurrence.
\item On each side of a non-low contact allow \(758750\).
If the contact does not send a transfer, allow another
\(1100000\) on each side. This is automatic for an
exterior-exterior contact. At a high neighbour one may use
Lemma~\ref{lem:exterior-masks}. In the absence of a
justification for this second payment it is omitted.
Each such use is attached to the particular side, for
example at the triangle with one low or the quadrangle
with two adjacent lows.
\item A quadrangular corner opposite a non-low can supply
\(1030000\) to each adjacent singleton low run. This
uses at most \(2060000\) at that corner from the last
term of \eqref{eq:exterior-sharing}. In the same situation
the ordinary \(E_0\) payment may be split equally,
giving \(16350000\) per adjacent singleton. Both halves
may be required on an alternating face.
\item Reserve \(\Xi_v\) for the exterior fees of
Appendix~\ref{sec:potentials}. Each distinguished slot of an
omitted declaration can supply \(17\,000\,000\) to each of
its two turns.
\end{itemize}

Any unused nonnegative allowance can be discarded. This
applies, in particular, to a marked corner on a longer
face. The signed direct changes still apply at its incident
low contacts.

%% file: paper/openings.tex
\section{Checking the openings of a low run}\label{sec:openings}

On a face containing both low and non-low positions, cut the walk at
its non-low positions. The pieces we must pay for are the maximal
nonempty runs of low positions. Each has exactly two exposed sides,
one at each end. The cost already fixed by the low tables is
\(X_R+Z_R\) on a run \(R\). We will see which of the payments in
Sections~\ref{sec:donors} and~\ref{sec:exterior} cover that cost
together with the charges at the two openings. The calculation is
particularly sensitive to the signs at an opening, and to the one
case where two low runs use the same face allowance.

\subsection{An inequality for a run}

Use the same reading of an owner throughout, including its chart.
Recall the constants \(K=2\,060\,000\), \(E_0=32\,700\,000\),
\(T_0=103\) and \(Q_0=547\), in parts per billion.
At a low radial slot \(u\) write \(\chi=+1\) for the side after
the slot and \(\chi=-1\) for the side before it. Let
\(\Omega(u,\chi)\) be the direct amount assigned to this side for
its actual neighbour. For \(H\) take \eqref{eq:donors-direct},
with the whole \(B_{740}\) deduction on the triangle side. For
\(E\) take the half in \eqref{eq:exterior-direct}. In particular,
outside \(\mathcal T\) these are \(K/2\) and
\((K+1\,657\,500)/2\), respectively. Let \(\Omega_R\) be the sum
of the two amounts, even when both exposures face one corner.

Write \(D_R^0\) for the sum of the two signed levels before the
compensation in Lemma~\ref{lem:levels-contact}. For each of the
realized observations Section~\ref{sec:levels} supplies a bound
\[
                         D_R^0-P_R\le C_R .
\]
As in \eqref{eq:levels-upper}, \(P_R\) is the amount already used.
It may contain a deduction of \(X_R\), payments at specific
non-low turns, or a share of the face slack. The formulas below
specify the \emph{remaining} allowance \(M_R\). For a term left
out of the observation table we specify the bound \(C_R\)
directly.

Two more signed costs enter the comparison. Write \(F_R\) for
the wing costs less credits of Appendix~\ref{sec:wings}, and
\(A_R\) for the sum of the signed exterior fees of
Appendix~\ref{sec:potentials} at the exposures facing \(E\).
Use the actual fees here. The potentials of that appendix
serve only to bound their sum at an owner. A debit increases
the left side of the test
\begin{equation}\label{eq:openings-test}
              Z_R+C_R+F_R+A_R\ \le\ \Omega_R+M_R .
\end{equation}
Together with \(D_R^0-P_R\le C_R\), this gives
\begin{equation}\label{eq:openings-lift}
 X_R+Z_R+D_R^0
 \ \le\ \Omega_R+X_R+P_R+M_R-F_R-A_R .
\end{equation}
The term \(X_R+P_R+M_R\) makes explicit what must be funded in
addition to the direct payments. When a bound supplies two
alternatives for the same amount we may use the larger one,
once.

The following conventions apply in all the checks.
\begin{itemize}
\item An isolated low turn \(i\) has exposures \((i,+1)\) and
\((\operatorname{next}(i),-1)\). For a pair of lows, read
their contact in the order of Section~\ref{sec:closed}. At
each end a side after slot \(s\) exposes
\((\operatorname{next}(s),-1)\), and a side before it exposes
\((\operatorname{prev}(s),+1)\). Switch the choice of side
between the two internal ends on a direct chart, and preserve
it on a reflected chart. The same rule at the outer lows of a
three-low run determines its exposures.
\item Number the exposed slots in this order. In a two-bit
mask \(m\) a set bit indicates \(E\), with bit of weight one
for the first exposure and bit of weight two for the second.
If the two openings meet the same non-low corner its class is
used twice as a label. Payments at that corner which are due
once are taken only once.
\item The correction \(Z_R\) uses each \(y_i\) on the run and
the signed \(p\) once on each internal low-low side. The sign
of the latter is positive after the first native slot of the
retained contact, negative before. Use the same signs on
\(p_D\) in \(X_R\). The tagged sum \(Y\) used by some donors
can differ from \(X_R\) only at a pair on a triangle. We use
the two actual tags there.
\end{itemize}

We will use the following extra at an exterior corner of a
triangle with one low or a quadrangle with two adjacent lows.
In these cases each \(E\) has one neighbouring non-low on
the face. Put
\begin{equation}\label{eq:openings-extra}
  \epsilon_R=174\,166+758\,750+
        1\,100\,000[\text{the outgoing transfer is excluded}].
\end{equation}
The last term applies at both ends for \(EE\). With a single
\(E\), check the bit at the \emph{high-facing} low slot of
Lemma~\ref{lem:exterior-masks}. In the file
\file{e119exc.txt}, test bit value \(1\) before or \(2\)
after for a triangle, \(4\) before or \(8\) after for a
quadrangle. Use the extra when the bit is zero. A missing row
has zero mask. In particular on a pair with \(m=1\) the slot
is at the second end, and we test \(4\) for an internal side
after its slot and \(8\) otherwise. This reversal of side is
precisely the exposure rule above. Use the first end when
\(m=2\). Lemma~\ref{lem:exterior-budget} supplies the first
summand per corner and the other two on the indicated side
of the non-low spoke. All are separate from the exterior
rate available to a face or a conditional comparison.

\subsection{Triangles}

\paragraph{One low.}
Set \(x=X_i\), \(j=\operatorname{next}(i)\) and \(x^+=\max(x,0)\).
Both radial labels at the low end face non-lows, so \(X_R=x\).
Let \(I_R\) be the sum of the two signed singleton additions,
one per opening. At an \(H\) end take \(I_h(u,\chi)\) of
\eqref{eq:donors-single}, including its substitution on
specified sides. On \(O\) this addition is zero. At an \(E\)
end take the addition \(z_E(s)\) for \(s=2u+[\chi=+1]\) of
\eqref{eq:exterior-triangle}, including \file{e37single.bin}.
From this sum subtract
\[
 B_{700}[0]\,[(i,m)=(34371,2)]+
 B_{700}[1]\,[(i,m)=(20865,1)] .
\]
These are the single-ended cases in
\eqref{eq:donors-trade}. With two high
positions the transfer cancels within the face.

Use Lemma~\ref{lem:levels-single} for \(C_R\). At \(HH\)
the term \(P_R\) already includes the two capped high
payments, \(12r_F/U-x\), and the conditional payments with
their prescribed debit. Thus \(M_R=I_R\). At an omitted
\(O\) turn neither high slot is enabled, so the signed sum
of levels is zero. There we use
\[
  C_R=-\max\{\text{\texttt{valHHfull.bin}}[i]/U,\ T_0+(-x)^+\},
       \qquad M_R=I_R .
\]
Here we set \(P_R=-C_R\), justified by both bounds on the
same allowance in Lemma~\ref{lem:gains-hi}. No conditional high receipt is needed
in this case.

With at least one \(E\), \(C_R\) retains any conditional
high receipt and debit specified by
Lemma~\ref{lem:levels-single}. For the other terms put
\(a=\min(4\,100\,000,T_0+x^+/2)\), and let \(n_E\) count
the exterior corners. Use
\begin{equation}\label{eq:openings-I3}
\begin{split}
 M_R={}&I_R+\text{\texttt{ei3exact.bin}}[i,m]+n_E\epsilon_R\\
       &+\begin{cases}
         a+T_0+x^+-x &\text{one } E,\\
         2(T_0+x^+)-x &\text{two } E .
       \end{cases}
\end{split}
\end{equation}
Indeed each exterior corner pays \(T_0+x^+\), and the high
corner if present supplies at least \(a\) by
\eqref{eq:donors-single} and its cap bound. Both expressions
in braces dominate \(T_0+(-x)^+\). They have spent no triangle
slack. The increment of Lemma~\ref{lem:gains-ei} uses that
slack and the applicable exterior rates. If the other corner
is high and a record is observed there, take its reach index
with this same \(C_R\) for the wing lookup. Otherwise use
the unspecified record as in Appendix~\ref{sec:wings}.

\paragraph{Two lows.}
Write \(Y_0=X_R\), \(\delta=Y-Y_0\). At each of the two
turns the actual tag on the internal side is paired with
zero on the exposed side. Use the default for two zero tags,
and the indexed value in \file{gamma.txt} otherwise. Put
\(r=2k+b\) for raw contact \(k\), with \(b=0\) after its
first slot and \(b=1\) before. At a fixed direct reversal use \(2k\) on both
sides for \file{e3exact.bin} and the donor key. Use the
actual side for \file{minhighfull.bin} and the paying labels
of Appendix~\ref{sec:wings}. For all \(10\,424\) eligible fixed
direct triangle contacts, \file{audit/openings} checks that
the two side entries coincide in each binary table.

With \(H\), take \(C_R\) from Lemma~\ref{lem:levels-common}.
Its \(P_R\) takes just the one conditional receipt available
for the common high turn. Write \(t_*\) for the corresponding
entry of \file{minhighfull.bin} divided by \(U\), reduced
to at most \(30\,000\,000+v_r\) on a specified pair of
\eqref{eq:donors-pair}. Then
\begin{equation}\label{eq:openings-P3H}
 M_R=U_h(r)+\max\{T_0+\delta,\ t_*-30\,000\,000-Y_0\}.
\end{equation}
Here \(t_*\le 12r_F/U\). For an ordinary high payment the
lower truncation gives the second bound, and the cap
inequality of Lemma~\ref{lem:gains-hp} gives the first.
For a specified pair the payment before \(U_h(r)\) is
\(\max(T_0+Y,v_r)-\lfloor 12r_F/U\rfloor\). Adding the
slack and subtracting \(Y_0\) again gives both bounds. The
signed term \(U_h(r)\) uses the specified payment in place
of the ordinary one.

With \(E\) take \(C_R\) equal to the signed sum of the levels
and \(P_R=0\). Use \(u_E(r)\) from \eqref{eq:exterior-triangle},
including both radial additions, and \(e_3\) from
\file{e3exact.bin} at \(r\). Put
\begin{equation}\label{eq:openings-P3E}
 M_R=u_E(r)+T_0+\max(\delta,-Y_0)
          +e_3+174\,166 .
\end{equation}
The elementary part is \(T_0+Y^+-Y_0\). The increment \(e_3\)
uses the triangle slack and exterior allowance by
Lemma~\ref{lem:gains-ep}. A triangle with two selected
positions uses its actual pair label in the wing accounts.
With exactly one selected position, use the singleton
paying label on that side, both bits set for \(E\), both
clear for \(H\). The exterior observation is unspecified
in this substitution. It receives no wing credit.
Appendix~\ref{sec:wings} justifies its use. With both
positions in \(O\) the wing cost is zero.

\subsection{Quadrangles}

\paragraph{Isolated lows.}
At an isolated low turn \(i\) use \(x=X_i\) and
Lemma~\ref{lem:levels-single}. The two possibilities give
\begin{equation}\label{eq:openings-I4}
 M_R=\begin{cases}
       (-x)^+ & HH,\\
       n_E(E_0/2+1\,030\,000+87\,083)-x & n_E>0 .
     \end{cases}
\end{equation}
For \(HH\) the observation calculation takes the increment
of Lemma~\ref{lem:gains-q1} plus any permitted additional
amount in \file{q145.bin}. If a second low opposite this
one has not been excluded, the face slack used at this run
is at most \(6r_F/U\). If the opposite is proved non-low,
the amount retained in \(P_R\) may instead include twice
that slack bound and the two high payments less \(x^+\).
Adding \((-x)^+\) then subtracts exactly \(x\). No other
run occurs in that case.

On an alternating face each of the two low turns sees
the same two non-low positions, possibly interchanged.
With \(HH\), each opposite-low test made must admit the
actual other low. Together the two increments use at most
\(12r_F/U\), and the two high payments cover the sum of
the two \(x^+\)'s, including the redistribution at high row
\(199323\) in \eqref{eq:donors-alternate}. With an
\(E\) neighbour, the position opposite this \(E\) is
non-low. It can pay \(E_0\), the \(2\,060\,000\) available
there, and \(174\,166\), each in two halves by
Lemma~\ref{lem:exterior-budget}. This suffices also for
a single low. In this latter comparison no high payment
or face slack is required. These divisions explain why
the two singleton inequalities can be added.

\paragraph{Adjacent lows.}
A quadrangle with a pair of adjacent lows has a single
run. Both non-low positions are opposite a low. Use
Lemma~\ref{lem:levels-pair} and set
\begin{equation}\label{eq:openings-P4}
 M_R=2K+
 \begin{cases}
 Q_0+(-X_R)^+ & HH,\\
 n_E(E_0+\epsilon_R)-X_R & n_E>0 .
 \end{cases}
\end{equation}
For example, if the additional high payments beyond \(K\)
are \(h_1,h_2\) in the first case, \(P_R\) includes the
adjustment \(h_1+h_2-Q_0-X_R^+\). Combining this with
the first line gives \(h_1+h_2-X_R\) in addition to the
two opposite payments. With just one high, \(P_R\) includes
its appropriate addition, while the second line above
already subtracts \(X_R\). The bounds in
Lemma~\ref{lem:donors-marks} apply to these payments at
the actual turns. In particular, if both exposed radial
side indices agree, use the smaller entry of the two
columns of \file{q139.hh} at both ends. A fixed reflected
reversal can put either occurrence in the first column.

In each case \(P_R\) also takes the appropriate amount
from \file{q2expanded.bin} of Lemma~\ref{lem:gains-q2}.
Any refinement at a pair of high observations replaces
the unconditional bound on the same slack. For a pair
in \(O\) both marked levels are zero, and the calculation
uses the mask allowance together with the addition from
\file{q139.bin} directly. Positive entries are tested at
every supported mask. A zero mask entry in the first
file is an exclusion certified in the construction of
that file.

\paragraph{Three consecutive lows.}
Use the name \((i,p,q)\) of Appendix~\ref{sec:walls}, with
middle turn \(i\) and directed contacts \(p,q\) through
\(i,\operatorname{next}(i)\). In both \(X_R\) and \(Z_R\)
the two internal signs are \(\tau(p),-\tau(q)\), where
\(\tau\) is \(-1\) for an odd code with a direct chart and
\(+1\) otherwise.

For \(H\), \(C_R\) is the common upper bound of
Lemma~\ref{lem:levels-common} on three selected lows.
Otherwise use the sum of the two individual upper bounds
with the transported records of the opposite ends, or
their wildcard bounds where specified. They hold on the
same actual presentation. For \(E\), \(C_R\) is the signed
sum. Here \(P_R=0\). The allowance is
\begin{equation}\label{eq:openings-W}
 M_R=K+\begin{cases}
 Q_0+s_R & H,\\
 E_0-X_R+174\,166+\omega_R & E .
 \end{cases}
\end{equation}
Use \(s_R\) and \(\omega_R\) as in Lemma~\ref{lem:walls-bound}.
At a high corner take for \(s_R\) a lower bound on the ordinary
saving or, on a specified run, the prescribed adjustment even
if it is negative. This test uses \(b(F)\), including all four
half-contact slacks, as in \eqref{eq:donors-wall}. At an
exterior corner \(\omega_R\) uses the face slack, the two
internal half-contact slacks and the exterior allowance.

For every triple facing \(E\) use \((i,p,q)\) at both
exposures. If any low lies in \(O\), then \(F_R=0\) and
Appendix~\ref{sec:walls} checks \eqref{eq:openings-test} after
subtracting the common terms.

\subsection{Long walks}

\begin{lemma}\label{lem:openings-long}
The long comparison \eqref{eq:criterion-long} holds with
the assigned direct amounts and any exterior debits.
\end{lemma}
\begin{proof}
At a marked side of a low slot \(u\) use the amount
\[
       q(u,\chi)=
       \begin{cases}
        V[2n+2u+[\chi=+1]] & u\in S,\\
        33\,000\,000 & u\in O ,
       \end{cases}
       \qquad n=654907 ,
\]
where \(\mathtt V\) is the array in \file{values.txt}.
For each marked turn \(i\) with \(j=\operatorname{next}(i)\)
the verifier checks
\begin{equation}\label{eq:openings-longturn}
             y_i+q(i,+1)+q(j,-1)\le 67\,000\,000 .
\end{equation}
On a marked low-low side with signs \(\chi,\psi\) at
the two ends it checks that \(q(u,\chi)+q(v,\psi)\)
covers \(\chi p(u,v,g)\), reading from the first end \(u\). For an exposure
to a non-low it checks
\[
 q(u,\chi)+\Omega(u,\chi)
       \ \ge\ \text{signed level}+\text{exterior debit}.
\]
Use the ordinary wildcard upper bound for \(H\), and
the signed scalar and the default exterior charge
for \(E\). No compensation is needed on a long side.
Summing \eqref{eq:openings-longturn} counts the two
ends of each internal side and exactly one low end
of each opening. The number of low turns is at most
the length \(k\) of the walk. Thus \(Z(F)+D(F)\)
costs at most \(67\,000\,000 k\) plus the indicated
payments less the debits. A walk with no lows has
zero such cost. By Lemma~\ref{lem:marked-long} adding
\(X(F)\) raises the length coefficient to at most
\(86\,057\,632\). No \(b(F)\) has been spent on
this walk.
\end{proof}

\subsection{The finite comparisons}

\begin{lemma}\label{lem:openings-runs}
Every actual run on a mixed short face satisfies
\eqref{eq:openings-test}. All the local comparisons in
Lemma~\ref{lem:openings-long} hold.
\end{lemma}

\begin{proof}
We describe the verification and give the least margins.
Use the register of Section~\ref{sec:closed}, so even a
role used only as an endpoint of a run has an absolute
slot index. The registers are complete by
Appendix~\ref{sec:roster}. No restriction is made on whether
a low belongs to \(S\) or \(O\). The rules in
Sections~\ref{sec:levels}, \ref{sec:donors} and
\ref{sec:exterior} apply at every occurrence of its chosen
reading. We use all four masks on a singleton or on a
quadrangular pair, and the two common-corner possibilities
on a triangular pair or a run of three. Here are details
of the enumeration, including the use of omitted entries.

\begin{enumerate}
\item Scan the bounds in \file{radial.hh}, \file{radial.iq}
and \file{radial.pwb}. For every finite observation use
the low slots, chart and side to recover the low terms of
\eqref{eq:openings-test}. Retain all refinements, in
particular separate observations used for the exterior wing
of a singleton triangle. The signed adjustments of the
donor tables have the supports of
Sections~\ref{sec:donors} and~\ref{sec:exterior}. At a
triangle involving a high position the conditional payment
is accounted for in the observation even if there is also
a signed substitution in the duty table. The only charge
using the special index \(B_{720}[461]\) is the debit
specified in Lemma~\ref{lem:levels-single}. Its value is
zero. A sentinel for impossibility is used only with the
exclusion test of the corresponding lemma.
\item Complete the singleton tests by scanning all \(654907\)
turns. Each remaining case is in \(O\), with both required
levels zero. At an \(HH\) triangle this uses the passive
bound given above, at an \(HH\) quadrangle only the
elementary bound, and otherwise the stated exterior
payments. An additional positive marked allowance can
always be omitted. There is no inference of feasibility
from a missing low price.
\item For each eligible contact check both sides. In a
triangle use the exterior levels directly. Complete
the high comparisons at disabled \(O,O\) slots using
zero levels and no conditional high receipt, retaining
all the other signed terms of \eqref{eq:openings-P3H}.
A missing high minimum excludes the high reading by
Lemma~\ref{lem:gains-hp}. For a quadrangle scan the
eligible side and mask list of Lemma~\ref{lem:gains-q2}.
The only required extra cases beyond the observation
list are \(O,O\). All three choices of classes \(S,S\),
\(S,O\) and \(O,O\) thus receive their own price test.
\item At a run of three selected lows, the two directed
arms and the fourth-corner status suffice. Use the
finite common high entries, and for an exterior
corner the corresponding products of the directed
arms passing the window test of
Appendix~\ref{sec:walls}. Of \(3\,800\,280\) exterior
entries, \(3\,785\,596\) are distinct keys. Repetitions
have the same terms. Lemma~\ref{lem:walls-bound} includes
the \(1\,434\,665\,773\) remaining candidate products
containing an \(O\) and proves the bound at every
compatible fourth corner there.
\item For the long tests use all \(37\,489\) marked turns
and \(6\,908\,629\) eligible marked contact sides. Test both
endpoints of each turn for each non-low class with its own
price. Six high exposures are absent by the matching test
of Section~\ref{sec:levels}. No claim depending on the length
of the rest of the walk enters these computations.
\end{enumerate}

The program \file{checks/openings/check.rs} evaluates the
wing costs and uses \file{checks/openings/fees.rs} to recover
the exterior fee addresses. The table lookup in
\file{lib/openings/fees.rs} is shared with the three-low
comparison of Appendix~\ref{sec:walls}. The program
\file{lib/openings/mixed.rs} applies the run inequalities.
The scale is \(2\Lambda=359\,251\,200\,000\) integer units
per part per billion. Fractions used to bound an available
amount from below may be rounded down as specified in
their respective tests. The stored prices themselves have
exact denominators dividing this scale.

The counts below are the actual comparisons of
\file{mixed.rs}, including repeated entries. The last column
is the minimum of right side minus left side multiplied by
\(2\Lambda\). For the last row take the least among the turn,
contact and exposure tests for long walks.
\[
\begin{array}{lrr}
 \toprule
 \text{case}&\text{comparisons}&\text{least numerator}\\
 \midrule
 I\text{ on a triangle}    &  2\,850\,806 &34\,881\,648\\
 I\text{ on a quadrangle}  &     149\,824 &128\,159\,820\\
 P\text{ on a triangle}    & 49\,543\,661 &5\,520\,828\\
 P\text{ on a quadrangle}  & 16\,342\,383 &48\,170\,386\,101\,596\\
 W\text{ with all lows in }S &5\,958\,240 &56\,138\,914\,342\,392\\
 \text{long walks}          &7\,096\,068 &238\,636\,647\,184\,320\\
 \bottomrule
\end{array}
\]
The least numerator in these rows is \(5\,520\,828\), on
the before side of raw contact \(2530519\) with one low
in each of \(S,O\) and the third position high. The proof
requires only nonnegative margins. This completes the
finite tests.
\end{proof}

\paragraph{A close comparison.}
Here is a calculation of the smallest displayed mixed margin
directly from the prices. For contact \(2530519\) the two slots
are \(10117,24943\), with reflected chart \(95\).
Use the before side at the first end. The face is then on the
before side at the second end as well. Its two exposures and
the record seen at the second are shown below.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,thick,
    low/.style={circle,draw=articleblue,fill=articleblue!7,minimum size=22pt},
    high/.style={circle,draw=urlgreen,fill=urlgreen!7,minimum size=22pt}]
  \node[low] (a) at (-2.9,0) {\(O\)};
  \node[low] (b) at (2.9,0) {\(S\)};
  \node[high] (c) at (0,1.9) {\(H\)};
  \draw (a)--node[below,near start,font=\small]{\(10117\)}
       node[above,font=\small]{\(g=95\)}
       node[below,near end,font=\small]{\(24943\)}(b);
  \draw (a)--node[left,midway,font=\small]{\(10116,+\quad\)}(c)
       --node[right,midway,font=\small]{\(\quad24942,+\)}(b);
  \node[below,font=\small,align=center] at (0,-.5)
        {After observation at \(24942\)\ \(\ (462,1228,741,42,479,301)\)};
\end{tikzpicture}
\end{center}
The first exposure has a disabled high level, hence supplies
zero. The second has no named high entry. With the observed
record exchanged from the first low and transported to the
second frame, the after rule takes the minimum of
\[
  -467840361404040,\quad -278969225163160,\quad -481891195592440
\]
over \(D_1\). The last is the synthetic entry. Thus the
sum \(D_R^0\) is at most \(-481891195592440/D_1\).
Here \(X_R=4905213\), the tag is zero and
\(\Lambda Z_R=4272586588897687866\), including the negative
of the listed contact correction. There is no wing cost or exterior
fee, no conditional claim and no substitution. The two
direct amounts sum to \(K\) and \(U_h=4993631\). The first
branch \(T_0=103\) in \eqref{eq:openings-P3H} suffices.
The resulting surplus, multiplied by \(2\Lambda\), is
\[
 \begin{split}
  2\bigl(& (2060000+4993631+103)\Lambda\\
         &{}-4272586588897687866+481891195592440\cdot6237\bigr)
     = 5520828.
 \end{split}
\]
In particular this comparison would be sensitive to the
rounding of even a single turn price to an integer number
of parts per billion.

\subsection{Combining the payments}

\begin{proposition}\label{prop:openings-certificate}
There are simultaneous grants \(G(F)\) satisfying
\eqref{eq:criterion-bill}, \eqref{eq:criterion-short}
and \eqref{eq:criterion-long}. In these inequalities the
boundary charges are the ones of
Lemma~\ref{lem:levels-contact}, including the compensation.
\end{proposition}

\begin{proof}
Let \(H_F\) denote the amount supplied to \(F\) by \emph{all}
non-low positions, before the boundary compensation. Include
the signed direct, opposite and turn payments just used,
with each triangular transfer accounted for as in
Lemma~\ref{lem:donors-trade}. For every exterior turn include
its ordinary allowance \(\alpha_v\), its \(174\,166\), and the
applicable shares of the three last terms of
\eqref{eq:exterior-sharing}. In particular the two
half-payments on an alternating face can use only their
actual parts of this account. Keep the exterior reserve \(\Xi_v\)
outside \(H_F\). Write \(c_F\) for the
compensation actually required on \(F\) in
Lemma~\ref{lem:levels-contact}. It is added to the positive
side of the pertinent contact and to the payment for the
same face. The high bill allowed for this expense. Thus
Lemmas~\ref{lem:donors-high} and~\ref{lem:exterior-budget}
give
\begin{equation}\label{eq:openings-source}
 \sum_F (H_F+c_F)+\sum_{v\in E}\Xi_v
                  \le \sum_{v\in N}a(v).
\end{equation}
Transfers between owners cancel, including the transfers
from exterior to high in \eqref{eq:donors-transfer}. It
suffices here to use the amounts paid on actual occurrences,
even where a donor check reserved more.

With \(\Delta_F\) as in Appendix~\ref{sec:potentials}, on
every mixed short face the allowances satisfy
\begin{equation}\label{eq:openings-reserve}
  \sum_{R\text{ on }F}(\Omega_R+X_R+P_R+M_R)+\Delta_F
                    \le b(F)+H_F.
\end{equation}
Indeed, a named face has a single exterior corner, say at \(v\).
On a triangle \eqref{eq:openings-P3E} uses \(e_3\) out of the
face slack and \(\alpha_v\). On a quadrangle \eqref{eq:openings-W}
uses \(\omega_R\) out of the face slack, the two internal
half-contact slacks and \(\alpha_v\). In either case the amount
left is precisely \(\Delta_F\) in \eqref{eq:potentials-residual}.
The separate \(174\,166\) occurs only in the run allowance.
On the other faces \(\Delta_F=0\), and the claim follows from
the run calculations, with the explicit division in
\eqref{eq:openings-I4} on the sole pattern having two runs.

Write \(T_F\) for the sum of \(F_R+A_R\) on a short face,
or of the default exterior fees on a long face. Put
\[
                    G(F)=H_F+c_F-\Delta_F-T_F .
\]
Then \eqref{eq:openings-lift} and
\eqref{eq:openings-reserve} prove
\eqref{eq:criterion-short} for mixed faces, since the
charges after compensation sum to
\(\sum_R D_R^0+c_F\). On a short face consisting entirely
of lows the grant is zero and Section~\ref{sec:closed}
applies. On a short face without lows the demand is zero,
and the non-low corner amounts and \(b(F)\) are
nonnegative. On long faces \(\Delta_F=c_F=0\), and
Lemma~\ref{lem:openings-long} applies. Any further
non-low turn payments on such faces are nonnegative.

On summing Lemma~\ref{lem:potentials-total} over the exterior
owners we count each nonzero \(\Delta_F\) once and every
exterior fee with its multiplicity. Thus by
Lemma~\ref{lem:wings-sum},
\[
        \sum_F(\Delta_F+T_F)\ \ge\ -\sum_{v\in E}\Xi_v .
\]
Together with \eqref{eq:openings-source} this proves
\eqref{eq:criterion-bill}.
\end{proof}

%% file: paper/assembly.tex
\section{Conclusion}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:apex}]
Take the contact map of Section~\ref{sec:domain}. Use
one fixed reading at each vertex. The first redistribution
gives \eqref{eq:ledger-main} and \(b(F)\ge0\) by
Section~\ref{sec:ledger} and Appendices~\ref{sec:initial}
and~\ref{sec:marked}. The classification in
Section~\ref{sec:criterion} covers all owners, by
Appendix~\ref{sec:roster}.

For the second redistribution, Proposition~\ref{prop:closed-comparisons}
gives \eqref{eq:criterion-low}, the required signed reversals and
the comparison on short all-low faces. Lemma~\ref{lem:levels-contact}
gives a nonnegative sum of the boundary charges on each exposed
contact. Proposition~\ref{prop:openings-certificate} gives
\eqref{eq:criterion-bill}--\eqref{eq:criterion-long} using these
same charges. In particular its bound on the bill is for the
simultaneous expenditure on the entire map. Finally
Lemma~\ref{lem:marked-long} gives \eqref{eq:criterion-long-X}.
All hypotheses of Proposition~\ref{prop:criterion-test} now
hold, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By the reduction in Section~\ref{sec:intro}, the existence
of a non-projective graph with a finite planar cover implies
the existence of a finite planar cover of \(\base\), contrary
to Theorem~\ref{thm:apex}. The inverse image construction of
the same section proves the converse.
\end{proof}

The comparison can be summarized numerically. The integer
in the second column below is the excess of the negative
term available from \eqref{eq:ledger-main} over the greatest
allowed expenditure on long faces, multiplied by
\(\Lambda\). The first row is present once, regardless of
the number of faces. Put \(A=86\,057\,632\).
\[
\begin{array}{lr}
\toprule
\text{Term} & \text{Scaled amount}\\
\midrule
24c_0 & 4\,310\,113\,397\,990\,400\,000\,000\\
W_5-5A & 193\,670\,729\,866\,800\,000\\
W_6-6A & 246\,096\,839\,622\,124\,800\,000\\
W_{k+1}-W_k-A\quad(k\ge6) &400\,192\,256\,436\,220\,800\,000\\
\bottomrule
\end{array}
\]
The length-five comparison leaves the least room per position.
The non-strict bounds at the low owners and on closed short
walks are sufficient. No positive error per owner could
simply be discarded here, since the number of owners is
unbounded.

%% file: paper/initial.tex
\section{Initial prices, contacts and triangles}\label{sec:initial}

The ledger in Section~\ref{sec:ledger} uses prices on individual
ends, steps and sides.  Here we define the two tables that supply
them and prove the local inequalities for contacts and triangles.
Appendix~\ref{sec:marked} treats the other faces.  The first table
provides a nonnegative amount at a contact, with further amounts
at a triangle and at each of its corners.  The second table takes
advantage of the owner's whole declaration.  We will check how much
of the first table's amounts it uses, retaining the \emph{same}
choice of a corner at both of its incident contacts.

\subsection{Records and table conventions}

Work in the domain of Lemmas~\ref{lem:contact-map}
and~\ref{lem:contact-records}. At position \(i\) of an owner, write
\[
 K_i=(e_i,e_{i-1},e_{i+1}),\qquad
 (\ell,u,v,r)=(e_{i-1},Xe_i,e_{i+1},e_{i+2}).
\]
Call \(K_i\) an end and \((u,v)\) its following step.  Subscripts
are cyclic. Both flanking records are kept, even at marks.  Number
fields of each record from zero.  A step is marked just when
\(u[0]\) is blank. At a side of a contact write
\begin{equation}\label{eq:initial-join}
\begin{gathered}
 K=(Xu,\ell,v),\qquad K'=(u,Xw,b),\\
 J=(u,v,w,\ell,b),\qquad J^\circ=(Xu,b,X\ell,Xw,v).
\end{gathered}
\end{equation}
Here \(J\) records the join of \((w,u)\) to \((u,v)\) and
\(J^\circ\) records the opposite side. A reflection retaining the
side exchanges its two ends, giving
\[
 J^\dagger=(Ru,Rw,Rv,Ib,I\ell).
\]
In particular the reflected corner is \((Ir,Rv,Ru,I\ell)\).
The symbols \(X,I,R\) in these expressions denote the operations
on records from Section~\ref{sec:domain}. We use a \emph{signed
map} to mean one of the \(48\) permutations of the six symbols
preserving the three opposite pairs. It acts on all records of
a key simultaneously.

The following convention will justify the finite alignments
throughout. In storing a key up to signed maps one can first
minimize a designated word and then minimize the whole tuple over
\emph{all} maps attaining that first minimum. This picks one element
of each orbit, even if the designated word is not the first field.
A mirror, when allowed, is tried as a second reading. To align two
keys having a common subtuple, choose one map taking the subtuple
of the first key to its chosen representative. For the other key
retain every map taking its corresponding subtuple to that
representative, with the remaining fields attached. Indeed an
actual relative map composed with the first map occurs among those
retained. Pulling back by the first map therefore covers every
relative placement. This includes ties from nontrivial stabilizers.

At each triangular step apply the window test of
Lemma~\ref{lem:contact-records} to
\[
                   (u[3],u[4],u[5],v[2]).
\]
Use \(\operatorname{Fit}_4\) when complete and
\(\operatorname{Fit}_3\) if exactly one outer word is blank.
There is no test here if both are blank. At a triangular side
with root \((u,v,w)\) one may test all three steps obtained
cyclically.  For a marked step the corresponding test uses
the pair \(u[4],v[1]\) and each available extension by one word
as in the same lemma.  These restrictions remain necessary at
degree four and for repeated occurrences on a longer walk.

\subsection{The first table}

All amounts in this appendix, except where scaled explicitly,
are integers in the units of \(D_0=199584000000000\). Paths to
the digital supplement below are relative to \file{supplement/}.
Start with the following two files.
\begin{itemize}
\item {\small\file{certificate/initial/prices.txt}}\par
The file has denominator \(7200000000\) followed by rows consisting of a
six-word record and a value. Multiply the values by \(27720\)
to obtain the first summand of \(q(e)\).
\item {\small\file{certificate/initial/fees.cols.zst}}\par
The program \file{generators/columns.rs} decodes this file as
\file{generated/initial.txt}, giving the entries in Table~\ref{tab:initial-first}.
Each row gives a letter, an amount and the
records in the indicated order. The blank is \(1296\).
\end{itemize}
We use \(q\) for the end price only in this ledger, and denote
the first table's marked step price by \(B\). The letter
\(\mathtt E\) in the second file adds to \(q\). Both summands
are invariant under \(I\), negate under \(X\) and vanish on
unlisted orbits. A missing price for \(F,Z,J_0,\operatorname{Arm}\)
is zero. The other defaults are given below. A listed zero still
defines a listed key.

\begin{table}[htbp]
\centering
\caption{First table. All rows admit simultaneous signed maps.
The last column gives the additional mirror when present.}
\label{tab:initial-first}
\begin{tabular}{crll}
\toprule
Letter & Rows & Term & Mirrored arguments\\
\midrule
\(\mathtt E\)&25580&summand of \(q(e)\)&\(Ie\)\\
\(\mathtt P\)&172901&\(P(e,\ell,r)\)&\(Ie,Ir,I\ell\)\\
\(\mathtt A\)&274078&\(A(u,v)\)&\(Rv,Ru\)\\
\(\mathtt Q\)&46541&\(B(u,v)\)&\(Rv,Ru\)\\
\(\mathtt F\)&122978&\(F(u,v,w)\)&\(Ru,Rw,Rv\)\\
\(\mathtt Z\)&25572&\(Z(u,v,w)\)&\(Ru,Rw,Rv\)\\
\(\mathtt J\)&13228&\(J_0(u,v,w)\)&\(Rv,Ru,Rw\)\\
\(\mathtt L\)&53240&\(\operatorname{Arm}(u,v,w,\ell)\)&none\\
\bottomrule
\end{tabular}
\end{table}

For an unlisted end of centre \(e\), set \(P=-\lambda(e)\),
where \(\lambda(e)\) is the maximum of zero and the listed
\(P\)'s of centre \(Xe\), up to signed maps and \(I\). For
\(J\) in \eqref{eq:initial-join} set
\begin{align*}
 W(J)&=F(u,v,w)+\operatorname{Arm}(u,v,w,\ell)
                  +\operatorname{Arm}(Ru,Rw,Rv,Ib)
                    &&\text{on a triangle},\\
 W(J)&=Z(u,v,w)       &&\text{at a mark},\\
 \beta&=W(J)+W(J^\circ)-P(K)-P(K').
\end{align*}
The two arms interchange under \(J\mapsto J^\dagger\).
All four terms \(F,Z,J_0,\operatorname{Arm}\) are nonnegative.

Use listed steps in a common frame to define the two missing-step
prices. For triangles, \(p^A_1(s)\) is the maximum of zero and
the prices \(A(s,t)\) over listed successors \(t\). Put
\[
 R_A(a,b)=\max_{t}\{A(b,t)+A(t,a)+F(t,a,b)\}
\]
over listed two-step paths from \(b\) to \(a\). Include zero in
this maximum. Put \(R_A=0\) if the closing step \((a,b)\) fails
the triangular window test. At an unlisted triangular step take
\begin{equation}\label{eq:initial-A}
 A(a,b)=-\max\left\{\left\lceil p^A_1(b)/2\right\rceil,
      \left\lceil p^A_1(Ra)/2\right\rceil,R_A(a,b)\right\}.
\end{equation}
For marks, let \(p^B_j(s)\) be the greatest cost of a path of
at most \(j\) listed marked steps starting at \(s\), allowing the
empty path. Its cost sums \(B\) over steps and \(Z(u,v,w)\)
at each interior join from \((w,u)\) to \((u,v)\). Let
\(R_B(a,b)\) be the maximum of zero and all such costs for paths
of exactly three steps from \(b\) to \(a\). Set it to zero when
the closing step fails the marked test. At an unlisted marked
step take
\begin{equation}\label{eq:initial-B}
 B(a,b)=-\max\left\{
  \left\lceil\frac{p^B_2(b)}2\right\rceil,
  \left\lceil\frac{p^B_2(Ra)}2\right\rceil,
  \left\lceil\frac{p^B_1(b)+p^B_1(Ra)}2\right\rceil,
  R_B(a,b)\right\}.
\end{equation}
Both defaults respect step reflection, by reversing paths with
\(R\) on the records. To see explicitly why the window
in a triangular return is preserved, the listed steps \(u,v\)
satisfy \(v[0]=u[4]\), \(v[1]=u[5]\) and \(v[5]=u[0]^*\).
These identities are checked on the list and follow around
the third step from any two such steps and the exchange of
the two middle words in a record. Reflection therefore tests
the same word window in reverse order with barred words.

At a triangular corner define the deduction
\begin{equation}\label{eq:initial-delta}
\begin{split}
 \delta(\ell,u,v,r)=\max\bigl(0,\max_w\{&
     \operatorname{Arm}(u,v,w,\ell)\\
   &+\operatorname{Arm}(Rv,Ru,Rw,Ir)-J_0(u,v,w)\}\bigr).
\end{split}
\end{equation}
Use zero at marks. The two arm terms are those at this corner
from its two contacts. In fact the corner supplies the first
end of \eqref{eq:initial-join} and the second end
\((v,Xu,r)\) of the following contact. This also proves the
mirror symmetry of the deduction. Write \(c=12-2d-m\) as
in Section~\ref{sec:ledger}. The first score is
\begin{equation}\label{eq:initial-base}
 S_0=-D_0c+\sum_i(q(e_i)+P(K_i))
        +\sum_{\rm triangles}(A-\delta)+\sum_{\rm marks}B .
\end{equation}

\subsection{Amount available before the second table}

For a triangle let
\[
\begin{split}
 \rho&=-\sum_{\rm cyclic}
             (A(u,v)+F(u,v,w)+J_0(u,v,w)),\\
 d_a&=\delta(\ell,u,v,r)+J_0(u,v,w)
       -\operatorname{Arm}(u,v,w,\ell)
       -\operatorname{Arm}(Rv,Ru,Rw,Ir)
\end{split}
\]
where \(a\) is the corner at \((u,v)\) with its actual flanks.

\begin{lemma}\label{lem:initial-base}
At every contact \(\beta\ge0\), and at every triangle
\(\rho\ge0\) and \(d_a\ge0\) at all three corners.
\end{lemma}

\begin{proof}
For \(\beta\), if an end is missing the opposite price is at
most its \(\lambda\), and both \(W\)'s are nonnegative.
For two listed ends only positive sums need testing.
Order their table indices, including equality, since
exchanging the ends exchanges the two sides. Fix the first
and insert both readings of each possible second end at every
placement minimizing its centre under signed maps. Align with
the exchanged first centre as above. Check both triangular
windows whenever applicable, using all three steps of each
triangular side. The results of \file{pairs.rs} from the
first table's directory are
\[
\begin{array}{r|rrr}
 \text{marked sides}&\text{positive sums}&\text{passing windows}
                                    &\text{least }\beta\\ \hline
 0&1574570&759241&0\\
 1&151122&103617&0\\
 2&193860&193860&0
\end{array}
\]
Stopping a descending list at the first nonpositive sum omits
no needed comparison.

To prove \(\rho\ge0\) begin with the support checks on the
input. A positive \(F(u,v,w)\) requires both \((w,u)\)
and \((u,v)\) to be listed. A positive \(J_0\) requires all
three steps to be listed. The verifier also checks
\[
          \operatorname{Arm}(u,v,w,\ell)\le J_0(u,v,w).
\]
For every listed \(J_0(u,v,w)\), both \(u\) and \(v\) are full,
meaning fields zero and two are nonblank. Thus a positive
\(\delta\), which requires both arms positive, is possible only
when both central slots are full. This justifies the
\file{fullslot} restriction when restoring the score in
Appendix~\ref{sec:roster}.
For two successive listed steps take both senses of the first
and use all alignments of the second at their shared record.
The third step is fixed. On \(3949220\) two-step paths,
\(595214\) have a listed return. Evaluating all three cyclic
terms gives \(\rho\ge0\) with \(63922\) equalities. With one
missing step the only possible positive \(F\) is at the middle
of the listed path, and \(R_A\) pays for the path including
this \(F\). The greatest tested \(R_A\) is \(93804480000000\).
There are \(244227\) missing keys requiring more than the two
half bounds in \eqref{eq:initial-A}. With just one listed step
the two adjacent gaps pay halves of its positive part, using
the reversed step for one half. With none, all terms in the
sum are nonpositive.

Finally \(d_a\ge0\) by \eqref{eq:initial-delta}. To compute
the entire deduction it suffices to join two positive arms,
since each alone is at most \(J_0\). Fix a listed triple for
\(J_0\) up to its mirror. This is valid since reflection swaps
the arms. Align the first arm on that triple and the other
on \((Rv,Ru,Rw)\), taking all stabilizer images on both lists.
Bring the second flank back to the first frame and apply \(I\)
to recover \(r\). Keep the greatest positive excess at each
four-record key. The \(46209\) positive alignments give
\(28448\) positive deductions.
\end{proof}

\subsection{Whole-owner information and the D4 table}

For an owner form the lexicographically least integer list of
alternating \(T_i,Y_i\) over all cyclic starts and all charts.
In reflection, the \(T_i\) are barred in reverse order, and the
following entry at the image of \(i\) is
\(\overline{Y_{i-1}^*}\). Look up this list in the generated
\file{generated/active}.
A row begins with a tag and \(S_0\), then gives the list.
The prescribed pairs in \file{certificate/choices/activation.txt.zst} give
a zero-based index in \(\mathcal R_{85}\) and a tag. The score and
words come from the enumeration in Appendix~\ref{sec:roster}. Put
\(b_0=85D_0/1000\) and \(t=38D_0/1000\). Use the rule
\begin{equation}\label{eq:initial-activity}
 \text{status}=
 \begin{cases}
  \text{active with the given tag}&\text{if listed},\\
  \text{cold}&\text{otherwise}.
 \end{cases}
\end{equation}
Tags are nonnegative, may repeat, and include zero.
The active list is a subset of the register \(S_0<b_0d\)
verified in Appendix~\ref{sec:roster}. Of the \(3193929\)
declarations in that register, \(176942\) are active using
\(14487\) different tags. The lookup fixes a single tag for all
corners of an active owner. There is no choice of status at a face.

The D4 prices are in \file{certificate/angular}.
The six names in Table~\ref{tab:initial-second} refer to
the expanded files in \file{generated/}. For the \(H\) and \(P\)
keys, \file{generators/angular.rs} uses the cyclic records of
the active declarations. An address \(96i+g\) specifies slot \(i\)
in the concatenated active list and chart \(g\).
One such address gives a turn, and two give the ends of
a join. For \(Y'\) the common words and their exchanges are
restored from the step.
Each row has a letter, amount, any applicable tags in order,
then its six-word records. All missing amounts are zero. Each
listed key admits all simultaneous signed maps. In addition to
the mirrors displayed, \(E(Xe)=-E(e)\) and
\(\pi(k,j,J^\circ)=-\pi(j,k,J)\). The reader inserts the signed
images and checks agreement at any coincident keys.

\begin{table}[htbp]
\centering
\caption{D4 entries. A minus sign in the last column negates
the price. The arguments \(j,k\) are owner tags.}
\label{tab:initial-second}
\begin{tabular}{llrll}
\toprule
Stem & Letter & Rows & Term & Mirror\\
\midrule
owners&\(\mathtt E\)&16046&\(E(e)\)&\(Ie\)\\
owners&\(\mathtt G\)&239&\(G(e)\)&\(-\,Ie\)\\
angles&\(\mathtt H\)&321964&\(H(j,\ell,u,v,r)\)&\(j,Ir,Rv,Ru,I\ell\)\\
angles&\(\mathtt Y\)&579180&\(Y'(u,v)\)&\(Rv,Ru\)\\
marks&\(\mathtt Q\)&4988&\(N(u,v)\)&\(Rv,Ru\)\\
marks&\(\mathtt V\)&4865&\(V(u,v,\ell)\)&none\\
roles&\(\mathtt R\)&47680&\(z(u,v,w)\)&\(Ru,Rw,Rv\)\\
skew&\(\mathtt P\)&766572&\(\pi(j,k,J)\)&\(k,j,J^\dagger\)\\
extra&\(\mathtt D\)&11&\(d_0(e)\)&\(Ie\)\\
extra&\(\mathtt B\)&663&\(h_0(u,v)\)&\(Rv,Ru\)\\
\bottomrule
\end{tabular}
\end{table}

In \eqref{eq:ledger-step}--\eqref{eq:ledger-face} use \(z\)
at a marked join and \(\pi\) at a join with two triangular
sides only when \emph{both} ends are active. The tag order in
\(\pi\) is \(K,K'\) from \eqref{eq:initial-join}. In the
following \(z(J),\pi(J)\) include this status rule.
The table checks give \(Y',d_0,h_0\ge0\), \(N\le t\)
and \(z\le b_0\). A \(d_0\) key has both adjacent sides marked.
A \(V\) key has \(u[2]\) blank. Since \(V\) is used at a marked
step, its centre also has both sides marked.

Equivalently, the score \(S\) of \eqref{eq:ledger-owner} is
\(S_0+\sum_i E(e_i)\) plus the turn correction shown below.
\[
\begin{array}{c|cc}
 &\text{triangle}&\text{mark}\\ \hline
 \text{active}&H(j,\ell,u,v,r)&
           N(u,v)-V(u,v,\ell)-V(Rv,Ru,Ir)\\
 \text{cold}&-Y'(u,v)&-t-h_0(u,v)-d_0(Xu)-d_0(v).
\end{array}
\]
Indeed the two \(V\)'s at an active slot between marks appear
at its following and preceding turns. The two \(d_0\)'s at
a cold slot between marks arise the same way. The adjustment
\(L_0/2\) at an active slot is applied on passing to \(S'\).

\begin{lemma}\label{lem:initial-guard}
If \(S_0\ge b_0d\), then the owner is cold and
\[
                 S\ge S_0-b_0d-8376620000\,d.
\]
\end{lemma}

\begin{proof}
Membership in the strict register of every active owner gives
the first assertion. For the second put
\[
 C(e)=b_0+E(e)-G(e)-2d_0(e).
\]
Assign \((C(Xu)+C(Iv))/2\) to the turn \((u,v)\).
The \(G\)'s cancel since \(G(Ie)=-G(e)\). The sum of these
amounts equals \(b_0d+\sum_i(E(e_i)-2d_0(e_i))\).

For an unlisted \(Y'\) group the possible first ends by
fields \(1,2,3\) of \(Xu\), say \((x,y,z_1)\), up to signed
maps. The corresponding group at \(Iv\) is necessarily
\((\bar y,\bar x,\overline{z_1^*})\) by the record definition.
Use the lesser of \(b_0\) and the minimum explicit \(C\) in each
group, allowing \(b_0\) also for a missing group. It suffices
to take the support of \(E,G,d_0\) and its symmetry images,
since elsewhere \(C=b_0\). The group correspondence is an
involution, so iterating over this support also covers a
minimum with only its second group present. For marked steps
with missing \(h_0\) use the individual minima for a record
with a following mark, once at each end. The two remaining
tests are on the listed steps themselves. The lower bounds are
\[
\begin{array}{lr}
 C(e)-t\quad\text{at a following mark}&-8376614241\\
 C(Xu)+C(Iv)-2(t+h_0(u,v))\quad\text{listed}&-8376614242\\
 C(Xu)+C(Iv)-2Y'(u,v)\quad\text{listed}&-8376614243\\
 \text{sum of group minima}&-12532977283 .
\end{array}
\]
The first is at least \(-8376620000\), and the other three
are at least twice that number. This proves the assertion
after summing over the turns.
\end{proof}

\subsection{D4 contact comparisons}

\begin{lemma}\label{lem:initial-contacts}
For every contact, \(\beta\ge0\) and \(r_e\ge0\).
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:initial-base}. Only two marked sides require
a further comparison for \(r_e\). If both ends are cold the
root terms vanish and both deductions in
\eqref{eq:ledger-contact} are nonnegative.
For exactly one active end take it first. The table check gives
\[
                     V(u,v,\ell)+d_0(u)\ge0
\]
on every listed \(V\) key, with minimum zero. This holds on
unlisted keys as well. For the other \(V\) at the same end use
\(RXu=Iu\) and \(d_0(Iu)=d_0(u)\). Thus the two copies of
\(d_0(u)\) at the cold end suffice. In particular the proof
allows negative \(V\).

For two active ends take all occurrences between marks in the
active file. There are \(3439\) end keys up to symmetry.
Align opposite centres using both senses and all stabilizer
images as before. For each such pair the expression
\[
\begin{split}
 &\beta+z(J)+z(J^\circ)+V(u,v,\ell)+V(Ru,Rw,Ib)\\
 &\hspace{35mm}{}+V(Xu,b,Xw)+V(RXu,RX\ell,Iv)
\end{split}
\]
has minimum \(-2781608566\) on \(1903663\) tests. This sum is
\(r_e-L_0\), and \(L_0=2782000000\).
\end{proof}

For a triangle we will sometimes know the first end and only
the two leading records of the second end. The next bound avoids
any search over the degrees and distant turns of the second owner.

\begin{lemma}\label{lem:initial-ghost}
Suppose the first side is triangular and \(u,v,w,\ell\)
are known as in \eqref{eq:initial-join}. A lower bound
\(\beta_1\ge0\) on \(\beta\) is the minimum of
\[
        \lambda(u)-P(K)+F(u,v,w)
                   +\operatorname{Arm}(u,v,w,\ell)
\]
and all exact \(\beta\)'s from listed second ends with
leading records \(u,Xw\) that pass the triangular windows
on each applicable side.
\end{lemma}

\begin{proof}
If the second end is unlisted, its price is
\(-\lambda(u)\). The displayed expression drops only
nonnegative terms in the two \(W\)'s. It is nonnegative
because \(K\) has centre \(Xu\). For the listed case store
every listed end in both senses, with its first two records
in a common minimizing frame and its last record in every
corresponding placement. Align the actual \(u,Xw\) with this
frame and bring each last record back. This includes every
admissible \(b\). Each retained \(\beta\) is nonnegative
by the test in Lemma~\ref{lem:initial-base}, which used no
further restrictions on such pairs. One can stop at zero.
\end{proof}

\subsection{The triangular face check}

\begin{lemma}\label{lem:initial-triangles}
At each triangular face \(F\) the ledger has \(r_F\ge0\).
\end{lemma}

\begin{proof}
For an active corner write \(H_a\) for its D4 entry.
Each side \(s\) of \(F\) has the following lower bound \(g_s\)
on \(W(J)-w_s\), by \eqref{eq:ledger-sides}.
\[
\begin{array}{c|cc}
 \text{active ends}&\text{opposite triangle}&
                        \text{opposite mark}\\ \hline
 0&0&0\\
 1&\lfloor\beta_1/2\rfloor&\beta_1\\
 2&\lfloor\beta/2\rfloor+\pi(J)&\beta+z(J^\circ)
\end{array}
\]
For one active end read it first in
Lemma~\ref{lem:initial-ghost}, using \(J^\dagger\) if necessary.
The floors in the table only reduce the credits since the ledger
uses exact halves. In the two-active test with a mark opposite,
the code also looks up the two \(V\) entries on that mark.
Both vanish. Their first records are \(Xu\) and \(RXu\), whose
fields at index two are \(u[5]\) and \(\overline{u[0]}\).
Neither is blank on this triangular side, whereas the support
of \(V\) requires that field to be blank.

Summing the two arms per corner as in \eqref{eq:initial-delta}
gives
\[
 \sum_{\rm corners}(A-\delta)+\sum_{\rm sides}W(J)
                     =-\rho-\sum_{\rm corners}d_a .
\]
Consequently it suffices to check
\begin{equation}\label{eq:initial-demand}
 \sum_{\rm active}(H_a-d_a)-\sum_{\rm cold}Y'
                 -\rho-\sum_s g_s \ \le\ T .
\end{equation}
Here we discarded the nonnegative \(d_a\)'s at cold corners.
With no active corner the left hand side is at most zero.

We give the enumeration for the other cases. First gather
\((\ell,u,v,r)\) together with the tag at every triangular
turn in the active file. This gives \(656478\) distinct keys
including those with \(H_a=0\). In particular a zero offer
cannot remove a corner from the two-active or three-active
tests.

\paragraph{One active corner.}
It suffices to test positive \(H_a\). For each such key the
third record must have the form
\[
                  w=(v[4],v[5],x,y,u[0],u[1]).
\]
Indeed the steps \((v,w)\) and \((w,u)\) must continue the
same facial triangle. If the following turn at the contact
represented by \(w\) is marked, \(x,y\) are both blank.
Otherwise take every \(x\) for which \(v[5],x\) is an
admissible consecutive pair and every third word \(y\)
closing the triangle there. Specifically, for a pair
\(a,b\) the two other required pairs are \(b^*,y^*\)
and \(y,a^*\). This rule gives \(219384\) nonblank choices
summed over the \(49560\) admissible pairs. Check the
triangular windows at \((v,w),(w,u)\). Use
Lemma~\ref{lem:initial-ghost} on
\((u,v,w,\ell)\) and \((Rv,Ru,Rw,Ir)\) with this same \(w\).
The remaining side has credit zero. Before either call the
test may stop if the demand is already nonpositive.

\paragraph{Two or three active corners.}
Make a list for each directed step representative under
signed maps, entering each active key in both senses with
\emph{all} placements attaining that representative.
Each item includes the two flanks and the tag. To generate
the possible cycles join two consecutive steps of this list.
Such a pair exists in every case under consideration. Keep
one frame on the first step, and align the next at the
shared record, retaining every stabilizer image there.
The third step must close the cycle. Test its triangular
window. Up to cyclic start, mirror and signed maps this
gives \(466203\) triples.

For each resulting triple recover the lists of full corner
keys at its three directed steps by pulling back from their
representatives. Index these steps cyclically. For each pair
of choices at positions \(i,i-1\) the first position supplies
\(\ell\) and the other its right flank \(b\), so the common
contact has precisely the data in \eqref{eq:initial-join}.
Reject a pair failing a triangular window on either side
of that contact. Otherwise compute its two-active credit.
A value may be shared between identical signed images and
mirrors of the joint key including both tags, swapping the
tags on reflection.

For exactly two active corners use each such pair in turn.
At positions \((u,v)\) and \((w,u)\), for example, the
other two incident contacts are evaluated with the reflected
and direct one-active tests respectively. The remaining
corner supplies \(-Y'(v,w)\). For three active corners try
one entry from each of the three lists simultaneously.
Use the pair values for \((0,2),(1,0),(2,1)\), always with
the same entry at each occurrence. This checks the entire
joint choice without requiring independent realizability
of extra triples in these lists.

The resulting maxima for \eqref{eq:initial-demand}, including
zero when a test is skipped at a nonpositive value, are
\[
\begin{array}{r|rr}
 \text{active corners}&\text{tests}&\text{maximum}\\ \hline
 1&5759477 &45737095613\\
 2&29197492&45737095614\\
 3&50750059&45737095615
\end{array}
\]
These are at most \(T=45737200000\).
\end{proof}

\subsection{Exact side fields and verification files}

Two equivalent calculations of the short-face amounts occur
in the supplement. For a pair of adjoining steps write
\(a=(u,v)\), \(b'=(w,u)\), carrying their actual flanks and
statuses. At a triangular face use \(C(a)=\alpha(a)\)
of \eqref{eq:ledger-step} and \(D(a,b')=-2w_s\) for their
common side. Then
\begin{equation}\label{eq:initial-direct}
       12r_F=6\left[2\left(T-\sum_a C(a)\right)
                             +\sum_{a,b'} D(a,b')\right] .
\end{equation}
In particular a prescribed high completion can be costed
by the same expressions as two adjacent low positions.
In the code, \file{InitialLedger::corner} and \file{InitialLedger::edge}
give \(C,D\). The latter uses precisely the left flank of
\(a\) and right flank of \(b'\) in \eqref{eq:initial-join}.
It takes \(-2W(J)\) plus \(\beta+2\pi(J)\) when both
sides are triangular, and plus \(2(\beta+z(J^\circ))\)
when the other is marked. The feasibility test in this
calculation checks all triangular windows on either side.

Every accepted triangular completion satisfies
\(12r_F<2^{59}\), the sentinel used for missing completions.
In fact all entries of the two lettered tables have absolute
value at most \(5D_0\), also bounding the omitted \(P\)'s.
The input check bounds the listed \(A\)'s in absolute value by
\(2\cdot93804480000000<D_0\). The test of \(R_A\) and the
half bounds give this same estimate for the missing \(A\)'s.
Also \(\delta\le5D_0\) since each arm is at most \(J_0\).
Thus \(|\alpha|\le11D_0\) on triangles. Each \(W\) is
between zero and \(15D_0\). We have
\(W(J)-\beta=P(K)+P(K')-W(J^\circ)\ge-25D_0\),
so \(|w_s|\le30D_0\). This gives
\(12r_F\le12(1+33+90)D_0<2^{59}\).
These bounds use only the displayed table rules, so they
also hold with extra admissible placements in the finite tests.

The file \file{lib/ledger/ledger.rs} evaluates
\eqref{eq:ledger-raw} on a whole contact. In its function
\file{evaluate}, the variable \file{alpha} stores
\(-\alpha\), and \file{dues} stores \(12\kappa\). For
two triangular sides the values before distributing the
two corner shares are
\[
 12\big(P(K)+P(K')\big)
   \ \pm\ 12\big(W(J)-W(J^\circ)-2\pi(J)\big).
\]
Halving gives \(12w_s\) on the respective sides. With a
mark opposite a triangle, the marked side receives
\(12(Z+z)\) and the triangle the remainder of
\(12(P(K)+P(K'))\). At two marks the additional contact
field is \(12r_e\). Each signed side field refers to its
own occurrence, including both sides of a contact whose
end records happen to coincide.

The drivers \file{base.sh} and \file{ledger.sh} in
\file{stages} run the following checks.
\begin{enumerate}
\item The program \file{search.rs} in
\file{checks/register} enumerates the
declarations of Appendix~\ref{sec:roster}.
The \file{nested.rs} test extracts the strict sublists
\(\mathcal R_{85}\) and \(\mathcal R_{140}\) for comparison.
The program \file{checks/angular/correction.rs} reads
the first of these sublists, \file{one/strict85}. It invokes
\file{pairs.rs} and \file{marks.rs} from \file{lib/fees}. In \file{Terms::read} the arm comparison and
missing triangular returns are checked before any provisional
deductions for the owner enumeration. The lookup
\file{base_step} restores these deductions on listed steps.
Missing steps use the extra return entries only when stronger
than the displayed half bounds. Thus the path estimates for
enumerating owners do not change the face prices.
\item In \file{correction.rs}, \file{Offers::outside}
checks the guard and the one-active \(V\) bound.
\file{Offers::inventory} reads every active declaration
exactly once from the strict register and checks its \(S_0\).
The procedures \file{quadrangles} and \file{triangles}
include respectively the two-active contact test and
\eqref{eq:initial-demand}. The reported counts and extrema
appear in \file{checks/angular/replay.txt}.
\item \file{wide.rs} in
\file{checks/triangles} inserts exact
comparisons into the contact and triangle enumeration.
Its source is \file{check.rs} in
\file{lib/triangles}.
It compares the register of \(28997078\) low contact classes
and the outputs of \file{ledger.rs} against
\file{wide.edges}, \file{wide.sides}, \file{wide.grants},
including the record at zero, the header of \file{wide.edges}
and the positions excluded by the contact tests. Each integer
is compared in little-endian order. Of the raw contacts
\(19354374\) are retained. This identifies the initial
amounts used in the later low-face computations.
\end{enumerate}
The additional mixed-face computations in that driver use
\eqref{eq:initial-direct} and are treated in
Appendix~\ref{sec:gains}.

%% file: paper/marked.tex
\section{Marked walks and the high payment at a quadrangle}
\label{sec:marked}

A marked walk can have arbitrarily many turns. A finite computation
on paths of listed steps suffices to bound its cost at every length.
For a quadrangle we also need an estimate that retains the individual
amounts at three consecutive low turns. There the common frame of
the four steps matters.

\subsection{Prices on a marked walk}

Use the prices of Appendix~\ref{sec:initial}. By
Lemma~\ref{lem:contact-records} each pair of successive steps
has the form \((w,u)\) followed by \((u,v)\) in a common
frame. Write \(\Phi_0\) for the sum of the first table's
\(B\) over the steps and \(Z(u,v,w)\) over their joins,
including the join across the starting point.
For \(\Phi\), add to \(\Phi_0\)
\begin{itemize}
\item \(N(u,v)\) at an active step and \(-t-h_0(u,v)\) at a cold
step,
\item \(z(J)\) at a join with both steps active.
\end{itemize}
Here activity refers to the D4 designation of the owner at that
turn, independent of the division into low, high and exterior
owners. The terms \(V,d_0,L_0\) have already been assigned at
the ends of the contact in \eqref{eq:ledger-ends}. Thus
\(\Phi\) is exactly the amount subtracted from the face allowance
in \eqref{eq:ledger-face}.

\begin{lemma}\label{lem:marked-slack}
For any face \(F\) of length \(k\ge4\), the prices satisfy
\[
\begin{array}{c|cc}
 & \Phi_0 & \Phi\\ \hline
 k=4    & \le 0 & \le Q\\
 k\ge5  & \le C_k & \le C_k+(t+b_0)k .
\end{array}
\]
In particular \(r_F\ge0\) at every marked face.
\end{lemma}

\begin{proof}
We use \file{check.rs} in the directory specified at the
end of this appendix. All paths are relative to
\file{supplement/}. The verifier reads the first table's \(\mathtt Q,\mathtt
Z\) entries and forms all literal images under the 48 signed maps
and the reflections of Table~\ref{tab:initial-first}. It checks
agreement on duplicates and that \(Z\) vanishes unless both
incident steps are listed. This gives \(4\,459\,008\) different
listed steps and \(2\,454\,672\) listed joins in a common labelled
frame. All listed steps pass the marked window test. Every walk
in this proof permits repetitions.

\paragraph{Gaps and runs.}
Call an unlisted step a gap. In \eqref{eq:initial-B} abbreviate
\(p_j^B\) to \(p_j\). The maximum of \(p_1\) over its starting
records is \(149688000000000\), and that of \(p_2\) is
\(292646067436800\). For a gap \((a,b)\), the \(p_1\) sum in
the default pays half the positive part of the preceding step
and half that of the following step, whenever those steps are
listed. The \(Ra\) argument works by reversing the preceding
step. No \(Z\) crosses a gap.

For successive listed steps give their join the doubled weight
\begin{equation}\label{eq:marked-weight}
       c(w,u,v)=B(w,u)+B(u,v)+2Z(u,v,w).
\end{equation}
On a cycle of listed steps, summing these weights gives
\(2\Phi_0\). On a run between gaps the sum omits one copy of
the first and last \(B\) from the doubled cost. The gaps
pay both missing copies, including for a one-step run.
Thus in the presence of gaps, \(2\Phi_0\) is at most the sum
of the weights of the interior joins of all the runs.

\paragraph{Quadrangles in the first table.}
For three successive listed steps fix the middle one up to
signed maps and reflected reversal. Try every literal predecessor
and successor independently at its two ends. This enumerates
\(295\,857\,271\) paths. Close with the step from the last
record to the first. If listed, count all four \(B\)'s and
all four \(Z\)'s. The \(1\,170\,724\) such tests have maximum
zero. If the closing step is unlisted it pays for the other
three steps and their two joins by the \(R_B\) term of
\eqref{eq:initial-B}. To implement this term we retain, on
passing the marked test at the closing step, the greatest
cost above the three half bounds for its key. There are
\(19\,340\) such keys up to signed maps and reflection.

With two consecutive listed steps and two gaps, each gap
pays half the positive part of that listed run by its
corresponding \(p_2\) bound. In the remaining patterns of
gaps there are no interior joins in runs. This proves
\(\Phi_0\le0\) for quadrangles.

\paragraph{Pentagons and longer walks.}
Build a directed graph on the \(92\,896\) listed step classes
under signed maps alone. For each representative \((w,u)\)
take every literal successor \((u,v)\) as an arc to its step
class, with weight \(c(w,u,v)\). This gives \(9\,107\,993\)
arcs. Any actual sequence can be put in the chosen frame at
each join, so it gives a path with its exact join weights.
Allowing independent choices of frame between joins can only increase
the maximum. The verifier computes \(p_2\) from the same arcs
by adding both step prices and one copy of the join price.

The maxima of the sums of arc weights over paths of at most
one, two and three arcs are respectively
\[
       292646067436800,\quad
       528053602044823,\quad
       777267296422534 .
\]
These are three passes of maximization over outgoing arcs,
starting with zero and allowing a stop at each pass.
For a pentagon with a gap there is at most one run with
an interior join, since two such runs would require four
listed steps and two gaps. It has at most three joins.
Thus \(\Phi_0\le777267296422534/2<C_5\).

In a listed pentagon either every doubled weight is less
than \(3D_0/4\), giving \(\Phi_0<15D_0/8<C_5\), or we can
start at a join of at least that weight. Fix the second
step there up to signed maps alone. Take all possible
first steps, extend forward one step, and close by two
listed steps in this same frame. The scan gives \(2682\)
initial pairs, \(337\,422\) extensions and \(57\,557\)
closures. The sum of all five step and all five join
prices has maximum \(389897680506708=C_5\).

For the length-independent bound put \(M=9D_0/8\).
The verifier constructs a potential on the directed graph
by starting at zero and applying the synchronous update
\[
   p(i)\ \gets\ \max\bigl(\{p(i)\}\cup
            \{c_{ij}-M+p(j): i\longrightarrow j\}\bigr)
\]
thirteen times, reading \(c_{ij}\) on each arc.
The maximum is \(201082270292596\). The verifier checks
the following inequalities at every vertex and arc.
\[
           0\le p(i)\le 2M,\qquad
           c_{ij}\le M+p(i)-p(j).
\]
On a listed cycle the potential telescopes. If there are
\(f\) listed steps in \(g\) nonempty runs separated by gaps,
the \(f-g\) interior joins have total weight at most
\((f-g)M+2gM\le kM\), since there are at least \(g\)
gaps. This includes the all-gap case. Thus at \(k\ge6\)
we have \(\Phi_0\le kM/2=C_k\).

\paragraph{Adding the D4 terms.}
Read the marked steps in the \(176\,942\) active declarations
of Appendix~\ref{sec:initial}. They form \(15\,961\) classes up
to signed maps and reflection. Expand both senses to obtain
\(1\,529\,088\) literal steps. The \(4988\) entries for \(N\)
are on this list and the other active prices \(N\) are zero.
The \(47\,680\) entries for \(z\) are joins of such steps.
Their expansion gives \(4\,573\,392\) literal keys.
The maxima of \(N,z\) are \(t,b_0\), respectively. The
\(663\) entries of \(h_0\) are nonnegative. This gives the
claimed bound at every \(k\ge5\). If a quadrangle has no
two consecutive active corners, there are at least as many
cold corners as active ones and no \(z\) is added. Its
total is at most zero.

Suppose just two successive steps \((w,u),(u,v)\) are active.
Fix the first up to signed maps, keep every literal successor
in the active list and use the upper bound
\[
             N(w,u)+N(u,v)+z(J)-2t
\]
on the increment. This gives \(941\,926\) pairs, of which
only \(2045\) have positive increment. In these cases
we bound \(\Phi_0\) more precisely. If neither remaining
step is listed in the first table, use
\[
 B(w,u)+B(u,v)+Z(u,v,w)
 -\left\lceil p_2(Rv)/2\right\rceil
 -\left\lceil p_2(w)/2\right\rceil .
\]
Indeed the gaps \((v,a),(a,w)\) pay these amounts for every
\(a\). Otherwise enumerate \(a\) from both the listed
successors of \(v\) and the listed predecessors of \(w\).
Require both hidden steps to pass the marked tests and
evaluate the full \(\Phi_0\), using the actual default
at any missing step. Take the maximum of the bounds and
intersect with \(\Phi_0\le0\).

For three successive active steps anchor the middle one as
in the first quadrangle test. Use its literal predecessors
and successors on the active list. The remaining step is
fixed. Check its marked test and use the full \(\Phi\),
once with this step cold, including its \(h_0\), and also
with it active if on the active list. In \(12\,954\,342\)
paths the respective numbers of tests are \(820\,227\)
and \(82\,074\). The upper bounds obtained for two successive,
three, and four active corners are
\[
            87040978967,\qquad 87040978968,\qquad 87040978968 .
\]
Each is below \(Q=87041200000\), completing the proof.
\end{proof}

\subsection{Low turns and a high fourth corner}

We now use the low and high lists of Lemma~\ref{lem:roster-lists}
and the prices \(X_i,p_D\) of the main argument. These
comparisons are in parts per billion. For a marked run \(R\),
\(X_R\) sums the default \(X_i\)'s and the signed \(p_D\)
on its internal contacts. There is no triangular override
at a mark. Write \(h'\) for the individual high payment
before any conditional changes.

\begin{lemma}\label{lem:marked-high}
At a marked high turn \(h'\ge9100000\). At a marked low
turn \(X_i\le7499259\). For two consecutive marked low
turns on the same face with signed common fee \(p_D^{\rm side}\),
\[
     X_i+p_D^{\rm side}\le14499714,\qquad
     X_i+X_j+p_D^{\rm side}\le18199429 .
\]
At a quadrangle with three consecutive lows and one high,
the high payment satisfies
\begin{equation}\label{eq:marked-W}
        h'\ \ge\ Q_0+X_R-\frac{12r_F}{U},\qquad Q_0=547.
\end{equation}
\end{lemma}

\begin{proof}
The verifier in \file{mixed.rs} of the same directory reads
the two lists with their native slots and D4 designations.
For each of the \(241\,968\) high marks it compares both
donor tables. They agree entry by entry at marks and the
minimum is \(9100000\). On the \(37\,489\) low marks the
maximum \(X_i\) is \(7499259\).

To obtain the other bounds, fix a central low turn in
its own frame. At each of its two contacts try all
96 inverse images of its exchanged record and every low
slot matching each image. When the other side is
triangular apply the three window tests of
Lemma~\ref{lem:contact-records} on that side. A turn
after a contact is paired to the turn before the matched
slot in a direct chart, and after it in a reflected chart.
Use the opposite choices for a turn before a contact.
This gives \(13\,811\,017\) admissible directed continuations
at marked sides. The fee has positive sign after the first
slot in the normalized key and negative sign before it.
Interchanging the ends reverses the sign at an after-side
exactly in a direct chart. The scan verifies the two
displayed upper bounds for a low pair.

Write the steps around the face as
\[
                 (w,u),\quad(u,v),\quad(v,s),\quad(s,w),
\]
where \((u,v)\) is the central low step. Project its
possible neighbours on the left to the record \(w\)
and on the right to \(s\), retaining the D4 bit of
each. For each key keep the largest neighbouring
\(X_i+p_D^{\rm side}\). At the high step \((s,w)\)
retain the least \(h'\) separately for each bit.
Expand high steps under all signed maps and reflected
reversal. The projection is valid because these four
records and four bits determine the exact \(\Phi\)
and hence \(r_F=Q-\Phi\), including any junction of
two active steps. Constraints on unstored data can
only remove choices.

Of \(1\,444\,721\,040\) pairs of low extensions the
projection leaves \(87\,963\,888\) pairs of keys.
There are \(3\,039\,909\) high continuations. The
maximum of \(U(X_R-h')-12r_F\) is \(-5318936736\),
below \(-547U=-1310069376\). This proves
\eqref{eq:marked-W}. In particular, since the cap
and \(X_R\) are integral, the high cap covers
\(Q_0+X_R-\lfloor12r_F/U\rfloor\), and also
\(Q_0+X_R-\lfloor b(F)\rfloor\).
\end{proof}

At an adjacent low pair with two high
turns, \(18199429+547\le2\cdot9100000\). Thus each high
cap covers half the sum \(Q_0+X_R\) when this is positive.
At two isolated low neighbours of a high turn the two
rounded-up halves of their positive defaults and \(Q_0\)
also fit under \(9100000\). These are local cap bounds.
The simultaneous use of payments around a high owner is
addressed in Section~\ref{sec:donors}.

\begin{lemma}\label{lem:marked-long}
At every face of length \(k\ge5\) one has
\(X(F)\le19057632k\).
\end{lemma}
\begin{proof}
The largest absolute \(p_D\) among all low-low contacts
with a marked side is \(11558373\), by direct scan of
the normalized table with zero on absent keys.
There are at most \(k\) such sides and at most \(k\)
low turns. Use \(7499259+11558373=19057632\).
There is also a stronger bound. Orient the walk and assign
each low-low side to its preceding low occurrence. Each low
turn thereby receives at most one fee. By
Lemma~\ref{lem:marked-high}, its contribution together with
the fee, if any, is at most \(14499714\). This gives
\(X(F)\le14499714k\) even for a walk with repeated owners.
\end{proof}

\paragraph{Verification files.}
The inputs to \file{checks/marked}
are the physical projections of Section~\ref{sec:domain},
the activation list and the two price tables of
Appendix~\ref{sec:initial}, the low and high lists of
Appendix~\ref{sec:roster}, and the native prices in
\file{certificate/defaults} with the second
\file{donor.txt} from \file{certificate/boundary}.
The script \file{replay.sh} specifies the files and compiles
the integer verifier. Its comparison with \file{complete.txt}
also checks the marked entries of the ledger implementation
used by the later programs. In particular it compares all
listed step prices after restoration, all exceptional
missing-step prices, the endpoint maxima at \(192\,744\)
literal records and the D4 marked tables. The subsequent
four-low comparison in the script is redundant for the
lemmas here.

%% file: paper/roster.tex
\section{Certifying the lists of owners}\label{sec:roster}
\begingroup
\setlength{\emergencystretch}{2em}
\def\UrlBreaks{\do\-\do\/\do\.\do\_}

We enumerate all declarations requiring individual price tests.
The cutoff depends on the degree and on the number of slots
with either of two specified records. This dependence gives
a lower bound on the amount available at such slots in every
omitted declaration.

\subsection{Which declarations have to be listed?}

Use \(S_0\) from \eqref{eq:initial-base}, the activity rule
\eqref{eq:initial-activity} and \(S,S'\) from
\eqref{eq:ledger-owner}. For a declaration of degree \(d\) put
\[
        \eta=\frac{12S'}{Ud},\qquad
        \mathcal R_s=\{\,\text{declarations with }
                         S_0<sD_0d/1000\,\}.
\]
Here and below, enumeration of declarations uses the necessary
conditions from Section~\ref{sec:domain}. Each list includes
representatives up to a change of initial slot and chart. Use
the lexicographically least alternating list \(T_0,Y_0,\ldots,
T_{d-1},Y_{d-1}\), with the word numbers of
Section~\ref{sec:domain-check}. For the reflected order, the
successive entries at the image of slot \(i\) are
\(\overline{T_i},\overline{Y_{i-1}^*}\). Sort each \(\mathcal R_s\)
by \(S_0\) and then by this alternating list.

Let \(j\in\{0,1\}\), with \(\gamma_0=783\), \(\gamma_1=733\). Put
\begin{equation}\label{eq:roster-pattern}
 a_j=(\gamma_j,473,219,582,814,897).
\end{equation}
Call a slot \emph{distinguished}
if its six-field record is a signed permutation of \(a_j\)
or \(Ia_j\) for either \(j\). Write \(N_D\) for the number
of distinguished slots on a declaration. Each position is
counted only once. The weighted register \(\mathcal R^*\)
uses the same representatives and order as above, with the
strict cutoff
\begin{equation}\label{eq:roster-cutoff}
 S_0< \tau d+\beta N_D,\qquad
 \tau=\frac{140175D_0}{10^6},\quad
 \beta=\frac{34D_0}{1000}.
\end{equation}
Both coefficients are integers. In particular
\(\mathcal R_{140}\subseteq\mathcal R^*\).

\begin{lemma}\label{lem:roster-lists}
The files \file{d/low.txt} and \file{d/high.txt} give complete lists
of the low and high declarations, respectively. The file
\file{d/ex140.txt}, denoted by \(E_{140}\), lists exactly the
exterior declarations with \(\eta<55\,000\,000\).
They all belong to \(\mathcal R_{140}\).
Every exterior declaration outside \(E_{140}\) has
\(\eta\ge55\,000\,061\).
Table~\ref{tab:roster} counts the rows and slots in
\(\mathcal R^*\), retaining every position in each row.
There are exactly \(231\) active exterior declarations, including
one outside \(E_{140}\).
\end{lemma}

\begin{table}[htbp]
\centering
\caption{The three lists and the rest of \(\mathcal R^*\).
The mark and slot counts sum over all rows in the indicated class.}
\label{tab:roster}
\begin{tabular}{lrrrr}
\toprule
Class & Cold rows & Active rows & Slots & Marks\\
\midrule
\(L\)          & \(12\,343\) & \(91\,947\) & \(654\,907\)   & \(37\,489\)\\
\(H\)          & \(457\,266\) & \(84\,764\) & \(3\,463\,089\) & \(241\,968\)\\
\(E_{140}\)    & \(638\,778\) & \(230\)     & \(4\,117\,892\) & \(279\,178\)\\
Remaining rows & \(14\,370\,080\) & \(1\) & \(96\,137\,504\)& \(6\,507\,493\)\\
\bottomrule
\end{tabular}
\end{table}

The programs of this appendix are in
\file{supplement/checks/register}.
The search uses the physical word tables and initial prices
of Section~\ref{sec:domain} and Appendix~\ref{sec:initial}.

\subsection{Carrying the third words}\label{sec:roster-graph}

Begin with the \(68\) scaffold representatives and their graphs
of successive pairs of words in Section~\ref{sec:domain-check}.
At a pair \(a,t\) retain an additional choice \(x\). This can
be a blank, or any word such that \(x,a^*\) and \(t^*,x^*\)
are possible successive pairs at the other two corners of a
triangle. There are \(219\,384\) nonblank choices in total
over the \(49\,560\) pairs. A transition
\[
                  (a,t,x)\longrightarrow(t,c,y)
\]
uses an underlying transition appending \(c\). If \(x,y\) are
both present, require \(\operatorname{Fit}_3(y,t^*,x^*)\).
The record on the transition is \(e=(a,t,c,y,t^*,x^*)\),
blanking \(a\) if \(x\) is blank and \(c\) if \(y\) is blank.
The displayed states still carry their underlying graph nodes.
Lift the starts to all choices of \(x\). Require a return
to the same start with the same \(x\).
Lemmas~\ref{lem:contact-words} and~\ref{lem:contact-records}
show that these walks cover every actual owner. The lifted
graphs have \(83\,343\) starts, \(1\,847\,894\) states and
\(82\,241\,386\) transitions. A walk advances around the
crossing positions, so the graph between starts is acyclic.

\paragraph{A lower bound using only successive transitions.}
For a record \(e\) write \(-\lambda(e)\) for the default
value of \(P(e,\ell,r)\). Put \(\chi_D(e)=1\) if the slot
is distinguished and zero otherwise. Give the transition
the preliminary cost
\begin{equation}\label{eq:roster-cost}
 \Gamma(e)=2D_0+D_0[\,y\text{ blank}\,]+q(e)-\lambda(e)
                -\tau-\beta\chi_D(e).
\end{equation}
The two least representatives for testing \(\chi_D\), up to
direct charts and reflection, are
\[
 (0,175,1046,145,844,1283),\qquad (0,175,1036,145,844,1283).
\]
A left endpoint key in the lifted search already specifies the
whole record up to a direct chart, so it fixes this cost too.
For successive records \(e,f\), price the join by the step
\(u=Xe,v=f\), with value \(A(u,v)\) or \(B(u,v)\) as appropriate.
Make the following two provisional deductions from the steps.

\begin{enumerate}
\item For each listed centred value \(P(e,\ell,r)\) with
\(z=-\lambda(e)-P(e,\ell,r)>0\), request a deduction
\(\lceil z/2\rceil\) at this end of each of its incident
steps. The function \texttt{prepaid} checks that both steps are listed.
Use the maximum request at each end, including zero.
Specifically, for the two requests use the directed keys
\((Xe,r)\) and the reversal of \((X\ell,e)\), up to direct
charts. Deduct at a step the amounts at its directed key
and its reverse key.
\item At a triangular step deduct the maximum \(\delta\)
over the two outer records with this step. This is computed
by the same enumeration as the full deduction in
Appendix~\ref{sec:initial}, keeping also the maximum at the
two middle records.
\end{enumerate}

Write \(\Gamma_2(e,f)\) for the resulting join price. On a closed
walk of length \(d\) we have
\begin{equation}\label{eq:roster-restoration}
    S_0-\tau d-\beta N_D=\sum_i\bigl(\Gamma(e_i)+\Gamma_2(e_i,e_{i+1})\bigr)
                  -12D_0+\Delta,\qquad \Delta\ge0 .
\end{equation}
Indeed, to restore the exact sum, add back both provisional
deductions, add \(P(e_i,e_{i-1},e_{i+1})+\lambda(e_i)\) at each
centre, and subtract the actual \(\delta\) at each triangle.
The two halves cover any loss at a centre and the maximum
covers the actual deduction at a triangle. This proves the
sign of the total restoration \(\Delta\).

\paragraph{Nonnegative joining costs.}
We describe the shift in \file{Path::build}, since the order
in which successors are tested uses its sign. Keep oriented
endpoints modulo direct charts. For a step \(u,v\) the two
endpoint keys are \(Ru,v\). At both keys reserve at least
half the loss rounded up for every listed step after the
provisional deductions. Do the same for each missing step
with an explicit additional loss from a return path.
Use also the path maxima of \eqref{eq:initial-A}
and \eqref{eq:initial-B}, including the empty path and using
the initial step costs. These include the interior root price
on a two-step marked path. At each triangular key \(w\) reserve
at least \(\lceil p^A_1(w)/2\rceil\), and at each marked key
at least \(\lceil p^B_2(w)/2\rceil\). Use the maximum of these
requirements. The endpoint parts of the missing-step rules
of Appendix~\ref{sec:initial} are covered. In particular the
sum of the two marked reserves dominates
\(\lceil(p^B_1(Ru)+p^B_1(v))/2\rceil\) as well as either
individual half of \(p^B_2\).

Let \(b_L(e),b_R(e)\) be these reserves at \(e,Ie\),
respectively. The latter key is \(R(Xe)\). Thus replacing
\(\Gamma(e)\) by \(\Gamma(e)-b_L(e)-b_R(e)\) and \(\Gamma_2(e,f)\) by
\(\Gamma_2(e,f)+b_R(e)+b_L(f)\) preserves the cyclic sum and makes
all joins nonnegative. For a triangular join the two records
share the three words \(T_i,T_{i+1},Y_i\). The implementation
uses the same signed permutation on this triple at both ends.
For each listed join it takes both readings and all signed
images carrying their shared triple to the chosen frame.
At a mark both ends can retain their
literal frame. This ensures that even a triple with a nontrivial
stabilizer uses the price for the actual pair of records.

\paragraph{Pruning the search.}
Denote shifted costs by \(c_i\) on transition \(i\) and
\(j_{ik}\) on joining \(i\) to \(k\). Work backwards from the
returns to compute a bound \(h_i\). At a return use
\(c_i+\min_k j_{ik}\), over all starting transitions \(k\)
there. Otherwise put \(h_i=c_i+\min_k(j_{ik}+h_k)\).
An empty minimum gives infinity. With successors ordered by
\(h_k\) the scan may stop when \(h_k\) alone is at least the
best suffix found, since \(j_{ik}\ge0\).
Start a walk at cost \(h_i\). Continuing from \(i\) to \(k\)
adds
\[
                  j_{ik}+h_k-h_i+c_i\ge0 .
\]
Discard a continuation if even the least cost of arriving
there would exceed \(12D_0-1\). The traversal then fixes the
start and uses only states from which it is reachable. At a
return replace the provisional minimum by the join to the
actual first transition, then use \eqref{eq:roster-restoration}.

One further saving records unsuccessful prefixes. A failure
may be reused for the same start and last transition at a
cost at least as large, with at least three transitions
already used in both attempts. Then any next return has
length at least four. A prefix counts as failed only when
it has no return meeting the provisional test. In particular
a return rejected only by the final join or the restoration
prevents recording a failure. The continuation test thus
depends on no earlier flank. No degree cutoff below the
physical maximum of \(24\) is imposed.

The integer \(2^{59}\) used as infinity is separated from every
finite suffix. Indeed, direct inspection of the first tables
gives absolute values below \(2D_0\) for each summand of \(q\)
and below \(D_0\) for each other listed price. Thus \(\lambda\),
\(\delta\) and the sum of the two rounded requests at a step
are each at most \(D_0\), using that \(D_0\) is even. A listed
step after deductions has magnitude at most \(3D_0\).
The missing-step bounds use at most three listed steps and
two intervening \(Z\)'s, or the shorter triangular rule, so
\(5D_0\) suffices. Each endpoint reserve is at most \(3D_0\).
Consequently \(|c_i|\le16D_0\) and \(0\le j_{ik}\le11D_0\).
There are at most 24 charged positions to the next cut.
Even \(25(16+11)D_0<2^{59}\), including the additional
slot deductions in \eqref{eq:roster-cost}.

\subsection{Reading the register}\label{sec:roster-prices}

\begin{proof}[Proof of Lemma~\ref{lem:roster-lists}]
The search in \file{search.rs} made \(4\,510\,190\,657\)
visits. Of \(54\,804\,810\) returns before the closing tests,
\(32\,075\,326\) met \eqref{eq:roster-cutoff}.
Sort by \(S_0\) and canonical declaration and
remove duplicates. The \(15\,655\,409\) rows in the resulting
\(\mathcal R^*\) have the following degree counts.
\[
\begin{array}{c|rrrr}
d&4&5&6&7\\ \hline
\#&251&113\,228&7\,067\,296&6\,531\,397\\[2pt]
d&8&9&10&11\\ \hline
\#&1\,807\,205&135\,272&755&5
\end{array}
\]
No higher degree occurs in the register. Applying the
strict filters in the initial score gives
\[
\begin{array}{c|rrrr}
s&85&95&125&140\\ \hline
|\mathcal R_s|&3\,193\,929&4\,404\,885&10\,441\,830&15\,578\,986 .
\end{array}
\]

The checker \file{verify.rs} with \file{model.rs} verifies
canonical order. It checks \eqref{eq:roster-cutoff} by forming
the signed and reflected images in \eqref{eq:roster-pattern}
directly. The respective counts at \(N_D=0,1,2\) are
\(15\,620\,476\), \(34\,915\) and \(18\), with none larger.
The checker matches all \(176\,942\) active declarations, with
\(14\,487\) different tags. It requires a unique match with the
prescribed \(S_0\) in the strict list \(\mathcal R_{85}\)
for every active entry. Different rows can share a tag.
In particular tag zero is active. An owner keeps its chosen
representative at all its slots, including when a symmetry of
the declaration permutes those slots. The subsequent tests
retain all positions in each representative.

For the D4 substitution, each price key is an ordered tuple of
records, with a tag where required. The centre word of the first
record begins with two labels of distinct parts. For each allowed
orientation of the key, enter both direct charts carrying that
ordered pair of labels to \((0,2)\). These differ by just the
remaining part exchange. Consequently one such lookup on a query
tests its full direct orbit. The checker rejects collisions of
distinct price entries and inconsistent values within an orbit.
Exchange negates the endpoint price \(E(e)\). Reflection takes
a step to \((Rv,Ru)\), and a key \((\ell,u,v,r)\) to
\((Ir,Rv,Ru,I\ell)\). The two \(V\) arguments at an active marked
turn are \((u,v,\ell)\) and \((Rv,Ru,Ir)\), with only direct
charts applied to either one. At a cold slot between two marks
deduct \(2d_0(e)\). These rules evaluate
\eqref{eq:ledger-step} and \eqref{eq:ledger-ends}, grouping
the two active \(V\) terms by turn. With \(m\) marks and
\(h\) as in \eqref{eq:ledger-owner}, use the integer
\[
                  12S'=12S-4T(d-m)-3Qm-6L_0h .
\]
The count \(h\) vanishes at a cold owner and is local to this
owner at an active one. No test of the other endpoint occurs
in it.

The direct comparison with \(Ud\) times the cutoffs
\(9\,650\,000\), \(39\,000\,000\) and \(55\,000\,000\)
gives Table~\ref{tab:roster}, assigning equality to the
higher interval. The respective least values of
\(\lfloor\eta\rfloor\) in its four rows are
\[
                -365\,570,\quad 9\,650\,152,\quad
                      39\,000\,005,\quad 55\,000\,061.
\]

Number the slots of each list from zero, taking the declarations
in list order and the slots of each declaration in native cyclic
order. The low and high files use the header fields
\(12S'\), tag, active index, register index and \(S_0\),
then the alternating words. Both activity fields are \(-1\)
for cold declarations. The register indices, starting at zero,
refer to \(\mathcal R_{95}\) for the low file and
\(\mathcal R_{125}\) for the high file. For the low list, the
register index identifies the block of turn prices in
\file{certificate/defaults/turns.txt.zst}. A row of this file
gives the index, the first slot number and a pair of integers
for each slot in native order. The pairs form the corresponding
rows of \file{slots.txt}. The verifier requires one block for
each low declaration, of the correct degree, and no others.
Their intervals must partition the slots \(0,\ldots,654906\).
Reading the blocks by first slot number gives the low list.
The high list follows the register order. The checker compares
every field of both lists with the enumeration.
It emits \(E_{140}\) in \(\mathcal R_{140}\) order
with register field \(-1\). The \(76\,423\) additional rows of \(\mathcal R^*\)
outside \(\mathcal R_{140}\) have
\(\lfloor\eta\rfloor\ge75\,051\,462\).

It remains to bound the declarations omitted from
\(\mathcal R^*\). They are cold by the match above.
Lemma~\ref{lem:initial-guard} bounds the loss beyond
\(85D_0d/1000\) in passing from \(S_0\) to \(S\)
by \(8\,376\,620\,000\) per turn. At a cold owner the
double-mark adjustment in \(S'\) vanishes. Applying
\eqref{eq:roster-cutoff} on its omitted side gives
\begin{equation}\label{eq:roster-guard}
 \begin{aligned}
 Ud\eta
   &\ge d\bigl(12(\tau-85D_0/1000-8\,376\,620\,000)
                  -\max(4T,3Q)\bigr)+12\beta N_D\\
   &\ge U(55\,024\,001d+34\,000\,000N_D).
 \end{aligned}
\end{equation}
In the last line we rounded the coefficient of \(d\) down
after dividing by \(U\), and used \(12D_0=10^9U\).
Together with the direct tests on \(\mathcal R^*\), this
proves the list and rate assertions.

Finally, removing the active low and high rows leaves precisely
the \(231\) rows in \file{outside-active.txt}. Of these, \(230\)
occur in \(E_{140}\). The other has active index \(132995\),
tag \(0\), degree \(5\) and \(\lfloor\eta\rfloor=62\,696\,235\).
Thus a test using an arbitrary exterior endpoint must allow all
\(231\) active cases in addition to the cold rule.
\end{proof}

\subsection{The exterior reserve}

The per-turn allowance \(\alpha_v\) and the reserve \(\Xi_v\)
are defined in \eqref{eq:exterior-rate}. We verify that they
can be used together.

\begin{lemma}\label{lem:roster-reserve}
For every exterior owner of degree \(d\),
\[
 12S'(v)/U+2\,508\,000
       \ \ge\ d(39\,278\,666+\alpha_v)+\Xi_v .
\]
\end{lemma}

\begin{proof}
On \(\mathcal R^*\) we have \(\Xi_v=0\). The checker subtracts
the right side from the left after multiplying by \(U\).
On \(E_{140}\) the score cancels exactly, leaving
\(U(2\,508\,000-278\,666d)\). Elsewhere in the exterior
class use \(\alpha_v=15\,849\,001\). The least difference
over all registered exterior declarations is
\(14\,370\,048=6U\).

On an omitted declaration the term \(34\,000\,000N_D\) of
\eqref{eq:roster-guard} supplies \(\Xi_v\). Since
\(39\,278\,666+15\,849\,001=55\,127\,667\), the remaining
difference in parts per billion is at least
\[
      2\,508\,000-(55\,127\,667-55\,024\,001)d
        \ \ge\ 20\,016
\]
by \(d\le24\).
\end{proof}

\subsection{Checking the enumeration}\label{sec:roster-replay}

The script \file{rebuild.sh} runs \file{search.rs} from
\file{checks/register} to write
\(\mathcal R^*\) to \file{one/register}. The program
\file{generators/owners.rs} evaluates the prices, matches
the turn blocks by register index and writes the low and
high lists.
In the \file{verify} phase of \file{one.sh}, \file{verify.rs}
checks both lists against the register and writes
\(\mathcal R_{85}\) and \(\mathcal R_{140}\)
to \file{one/strict85} and \file{one/strict}. It also writes
\file{one/ex140.txt} and \file{one/outside-active.txt}.
The exterior calculation in Appendix~\ref{sec:potentials} reuses
the same register. The scripts
compare the results with \file{search.txt} and \file{generate.txt}.
The separate script
\file{cross/one-register/replay.sh} conducts
a reverse enumeration and a further test starting at
distinguished slots. The latter compares all \(34\,933\)
rows with at least one such slot. All programs are compiled
with integer overflow checks.
\endgroup

%% file: paper/gains.tex
\section{Slack at mixed triangles and quadrangles}\label{sec:gains}

A short face can leave slack even after paying for the steps and
sides in \eqref{eq:ledger-face}. We need lower bounds that can be
read from the low positions of the face. This appendix gives these
bounds for a single low \(I\) and an adjacent pair \(P\).
The three consecutive lows of a quadrangle are treated in
Appendix~\ref{sec:walls}.

Write
\[
 R_F=12r_F,\qquad \rho_F=R_F/U,\qquad
 x^+=\max(x,0),\qquad x^-=\max(-x,0).
\]
Thus \(\rho_F\) is in parts per billion. None of the bounds here
uses any \(r_e\). For a triangle with low run \(R\), the basic amount
we estimate is
\begin{equation}\label{eq:gains-tri}
 \rho_F+\sum_{\text{non-low turns}} q_0-Y_0 ,
 \qquad Y_0=X_R.
\end{equation}
Here \(q_0\) is the corner payment before the separate signed
changes, with any specified replacement made first.
The \(H\) budgets are proved in Section~\ref{sec:donors}. At an
\(E\) position we may also use the allowance of
\eqref{eq:exterior-rate}. The direct payments, levels and
other changes are handled separately. In particular a bound in this
appendix, when included with a minus sign in an upper bound on the
levels, does not supply a second credit.

\subsection{Recovering the local data}

We recall the orientations needed in the tests. Write \(X\) without
a subscript for exchange of the two triples of a record. An ordered
turn has data
\[
       (l,u,v,r)=(e_{i-1},Xe_i,e_{i+1},e_{i+2})
\]
and step \((u,v)\). A reflection takes this quadruple to
\((Ir,Rv,Ru,Il)\), using the record operations of
Section~\ref{sec:ledger}. In a common frame the consecutive steps
around a triangle are \((u,v),(v,w),(w,u)\). A quadrangle uses
\((u,v),(v,w),(w,t),(t,u)\). The outside records of a triangular
turn must be retained for the side costs.

Use the slot numbers and eligible contacts of
Section~\ref{subsec:closed-contacts}. For \(I\) take the native
turn \(i\) with contacts \(i\) and
\(j=\operatorname{next}(i)\), in that order. For \(P\) let \(k\)
be the index of the contact between the two low positions, with
normalized presentation \((s,t,g)\), where \(g\) takes the frame at
\(t\) to the frame at \(s\). In side number \(2k+b\) the bit \(b\)
is zero after \(s\), one before it. The corresponding side at
\(t\) is the opposite native choice if \(g\) is direct, and the
same choice if reflected. At either end an after choice takes the
turn there and exposes the next slot. A before choice takes the
preceding turn and exposes the preceding slot. Use the order of
\(s,t\) for the exposures throughout, even when the walk round
the face uses the other order. The two-bit mask of either kind of
run has a one for \(E\), zero for \(H\), with the first exposure
in the units bit.

For \(P\), denoting the two low turns by \(i,j\), we have
\[
       Y_0=X_i+X_j+(-1)^b p_D(k).
\]
Write \(Y\) for the same expression using the triangular overrides
\(X_i^*,X_j^*\) when applicable, and put \(\Delta X=Y-Y_0\).
The ordered pair of labels at a triangular turn is the label of
the low-low contact followed by zero on an after choice, and zero
followed by that label on a before choice, using its own end label
at each low. For \(I\) both labels are zero and \(Y=Y_0=X_i\).
The labels used for these overrides have no role in deciding
whether a turn is active in \eqref{eq:ledger-step}.

By Lemma~\ref{lem:contact-records}, the indicated common frame exists
on the actual walk. For instance, to write a triangle with its step
\((w,u)\) at the first low, use the native turn at \(s\) for \(b=0\)
and the reflected preceding turn for \(b=1\). At \(t\) use the
reflected turn there for an after choice and the native preceding
turn otherwise, transporting the labels by the permutation of \(g\).
This gives the step \((v,w)\). The third step must be \((u,v)\).
At a contact fixed by direct reversal one can interchange the two
presentations. The signed price is then zero. The triangular grant
code uses \(2k\) on both sides in this case. The tables of triangle
minima below are checked for equality of these entries.

\paragraph{Completing a triangle.}
For fixed turns compute \(R_F\) by \eqref{eq:initial-direct},
using \(\alpha\) and \(-2w_s\) and the two outside flanks at a
join. Check the necessary windows on either side of the contact
when that side is triangular. The same two ends determine the
opposite side.

For an unknown turn from a finite list, group the quadruples
above, together with their activity tags including the cold
symbol, under changes of frame. Retain the least attached
payment when a lower bound is sought. Index the possible turns
by the ordered step, allowing the reflection of the turn and
all permutations giving the chosen canonical step. To answer a
query one may use one permutation taking its step to this key
and pull all the indexed images back. The choice is immaterial
because all ties, including those from stabilizers, are kept.
Thus the lookup includes every physical reading with all
price data preserved except for a possible decrease in payment.

For \(P\) just the third step is needed. For \(I\), fix its
step \((u,v)\) and join the two catalogues at their common
record \(w\) in \((v,w),(w,u)\). In a search with an unspecified
third record one may use
\begin{equation}\label{eq:gains-third}
              w=(v[4],v[5],a,b,u[0],u[1]).
\end{equation}
Indeed \(w\) follows \(Xv\) at one end, and \(Xw\) precedes \(u\)
at the other. The pair \((a,b)\) is either blank in both fields
or ranges over the choices closing the pair \(v[5],a\) by a
triangle on the other side as in Appendix~\ref{sec:roster-graph}.
Apply the necessary windows
of Lemma~\ref{lem:contact-records} at both remaining turns.
All searches are over positions. In particular they do not
require different owners at nonconsecutive positions of a face.

\subsection{High turns on triangles}

\begin{lemma}\label{lem:gains-elig}
The integer \(h'\) in \file{donor.txt}, in high row and turn
order, satisfies
\[
  h'\ge 4100000\quad\text{at a triangle},\qquad
  h'\ge 9100000\quad\text{at a mark}.
\]
At a triangle with only \(H\) positions besides the low run,
\begin{equation}\label{eq:gains-elig}
       U(Y-h)\le R_F-T_0 U,\qquad
       h=\begin{cases}
            h'&\text{for }P,\\
            2\min(h'_1,h'_2)&\text{for }I .
          \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The first two tests read the mark from the declaration at
each of the \(3463089\) positions, as in
\file{checks/donors/check.rs}.
For the remaining inequalities use the triangular completion
procedure above. For a common priced view take the minimum
\(h'\) among high options, and for singleton low turns one
may take the maximum \(X_i\). Each replacement can only
decrease \(R_F+U(30-Y+h)\). The initial lists of \(654907\)
low and \(3463089\) high turns give \(431707\) and \(1973410\)
classes respectively in this calculation. The exact comparison
gives the following counts and minima.
\[
\begin{array}{lrrr}
\toprule
 &\text{trials}&\text{accepted}&\min\{R_F+U(30-Y+h)\}\\
\midrule
 P(H)   &444083209&279870236&318536076\\
 I(H,H) &587453464&304116406&318537432\\
\bottomrule
\end{array}
\]
Both minima exceed \(133U=318536064\), giving the result since
\(T_0=103\).
\end{proof}

\begin{lemma}\label{lem:gains-hp}
At \(P(H)\) let \(m_H\) be the entry of \file{minhighfull.bin}
at \(2k+b\), divided by \(U\). The sentinel \(2^{59}\) before
division excludes the arrangement on an eligible triangular
side. For a specified replacement with fifth field \(v\)
in \file{active.req}, replace \(m_H\) by
\(\min(m_H,30000000+v)\). Then \eqref{eq:gains-tri} is at least
\[
           \max\{T_0+\Delta X,\ m_H-30000000-Y_0\}.
\]
\end{lemma}

\begin{proof}
The table takes the minimum \(R_F\) over the \(P(H)\) completions,
using no high payment in this minimum. The scan has the same
trial and acceptance counts as the first line above. The
minimum starts at \(2^{59}\). Every accepted numerator is
smaller by the bound following \eqref{eq:initial-direct}.
See \eqref{eq:donors-pair}
for the payments. In the ordinary case
\[
 q_0=\max\{-30000000,\min(h',T_0+Y-\lfloor\rho_F\rfloor)\}.
\]
By integrality and \eqref{eq:gains-elig}, \(h'\) is at least
the second argument of the inner minimum. Thus \(\rho_F+q_0\)
is at least both \(T_0+Y\) and \(m_H-30000000\).
In the specified case \(q_0=\max(T_0+Y,v)-\lfloor\rho_F\rfloor\).
The indicated cap on \(m_H\) gives the same two inequalities,
including for negative \(v\).
\end{proof}

\begin{lemma}\label{lem:gains-hi}
At \(I(H,H)\) put \(x=X_i\), \(a=T_0+\lceil x^+/2\rceil\).
The amount in \eqref{eq:gains-tri} equals
\[
       \rho_F+\min(h'_1,a)+\min(h'_2,a)-x.
\]
It is at least \(\max\{v_i/U,T_0+x^-\}\), where \(v_i\)
is entry \(i\) of \file{valHHfull.bin}.
\end{lemma}

\begin{proof}
The equality uses \eqref{eq:donors-single}.
For each priced view of the low turn take three minima
over the admissible continuations. The expressions minimized are
\[
 R_F,\qquad R_F+U\min(h'_1,h'_2),\qquad
 R_F+U(h'_1+h'_2).
\]
Calling the results \(p_0,p_1,p_2\), the table for a literal
unmarked turn uses
\[
             v_i=\min(p_0+2Ua,p_1+Ua,p_2)-Ux .
\]
These are exactly the alternatives with two, one or no caps at
\(a\). Separate minimizers give a valid lower bound. The computation
uses the second line of the completion counts above, with \(197121\)
plans for the common record. Of the low turns \(37489\) are marked
and \(177989\) have no admitted two-high continuation. The smallest
entry on an unmarked turn is \(246695088\). An absent continuation
does not impose an inequality on an actual face.

For the other bound use Lemma~\ref{lem:gains-elig}. If \(x<0\)
each payment is \(T_0\). If \(x\ge0\) each \(h'_j\), and also
\(a\), is at least \((T_0+x-\rho_F)/2\). This proves the claim.
One may use the exact expression in a maximization with levels and
additional signed changes or the bound on an unconditioned turn.
The two uses draw on the same slack.
\end{proof}

\subsection{Exterior turns on triangles}

At an exterior position \(z\) use \(\lfloor U\alpha_z\rfloor\)
in numerator units. On the list \file{ex140.txt} this is
\(\lfloor12S'(z)/d_z\rfloor-39000000U\), where \(d_z\) is the
degree. Off the list it is \(UB_0\). Distinct turns on the walk
have their own shares, even at repeated occurrences of an owner.
We bound
\begin{equation}\label{eq:gains-exterior}
                  \rho_F+\sum_{z\text{ at }E\text{ turns}}\alpha_z .
\end{equation}
The separate reserve of Lemma~\ref{lem:roster-reserve} is not
part of this expression.

\paragraph{A lower bound without an exterior list.}
At a cold triangular step \((u,v)\) the sum of \(\alpha\) and
the two \(\operatorname{Arm}\) terms at this turn is at most
\begin{equation}\label{eq:gains-cold}
                  A(u,v)-Y'(u,v)+J_0(u,v,w).
\end{equation}
Indeed \(\alpha=A-\delta-Y'\), and the two arms sum to at
most \(\delta+J_0\) by Lemma~\ref{lem:initial-base}.
At such a step the signed active correction \(\pi\) and
the opposite marked correction \(z\) in \eqref{eq:ledger-sides}
are both zero. We can therefore lower bound \eqref{eq:initial-direct}
with any number of unknown cold positions by the following rule.
At each unknown step use \eqref{eq:gains-cold} in place of its
charge and its two arms. Keep the three \(F\) terms of the
triangular joins, the other turns and their own arms, and the
exact corrections at fully known joins. Drop the nonnegative
\(\beta\) credits on the other joins, or use any certified
lower bounds on those credits. A negative lower estimate of
\(R_F\) may be increased to zero by Lemma~\ref{lem:ledger-local}.

We also need the alternative of an active exterior position.
Deleting from the \(176942\) active rows the \(176711\) active
rows of the low and high lists leaves \(231\). These give all
possibilities for an active exterior step with its tag and
flanks. This test allows the full list even when the exterior
position must satisfy further restrictions.

\begin{lemma}\label{lem:gains-ep}
For a triangular \(P(E)\) take the entries \(e_3^{\rm g}\)
and \(e_3\) of \file{e3ghost.bin} and \file{e3exact.bin}
respectively at the triangular side code. Then
\[
            e_3^{\rm g}\le \rho_F,\qquad
            e_3\le \rho_F+\alpha_z .
\]
The amount \eqref{eq:gains-tri} together with \(\alpha_z\) is
at least \(T_0+\max(\Delta X,-Y_0)+e_3\).
\end{lemma}

\begin{proof}
Fix the two low turns. For an unknown cold third step
use \eqref{eq:gains-cold}, sharpening the credit on each
incident join by Lemma~\ref{lem:initial-ghost}. More
explicitly, in the orientation with known end
\(K=(Xu,l,v)\) and opposite end \(K'=(u,Xw,b)\), start
with the nonnegative part of
\[
          \lambda(u)-P(K)+F(u,v,w)+\operatorname{Arm}(u,v,w,l)
\]
for the unlisted case, with \(-\lambda(u)\) the default
end price at centre \(u\). Take the minimum also with
the exact \(\beta\) for every listed compatible \(K'\),
testing the flanks and the triangular windows. Reflect
to place the known end first when necessary. The
coefficient of this credit in \(-2w_s\) is one for two
triangular sides and two for a triangular side with
a mark opposite. Hence the two bounds can be used at
the respective joins even if different choices minimize them.

Minimize also over the active exterior completions above.
The resulting lower bound on \(\rho_F\), rounded down
and capped at \(2147483647\), is \(e_3^{\rm g}\).
For an exterior position outside the explicit list this
gives \(e_3^{\rm g}+B_0\) for \eqref{eq:gains-exterior}.
For the other case fill the third step from the explicit
catalogue, retaining the least exterior amount at each
identical priced view. Include this numerator together
with \(R_F\). Minimize with the outside bound in the
same units, then divide by \(U\), round down and apply
the same cap. This gives \(e_3\).

The \(31800119\) eligible triangular sides are considered
in both scans. The first accepts \(641982\) active completions
where a comparison is needed and the second accepts \(232176535\)
explicit completions. In the first scan zero already bounds
all the other candidates from below. Finally the ordinary
\(E\) payment is \(T_0+Y^+\). Subtraction of \(Y_0\) gives
\(T_0+\max(\Delta X,-Y_0)\), leaving exactly
\eqref{eq:gains-exterior} for the table.
\end{proof}

\begin{lemma}\label{lem:gains-ei}
At a triangular \(I\) with at least one \(E\) let
\(e_{I3}\) be the entry of \file{ei3exact.bin} at the turn
and mask. It bounds \eqref{eq:gains-exterior} from below.
With \(x=X_i\), \eqref{eq:gains-tri} plus the exterior rates
is at least \(e_{I3}+\max(T_0+x^-,c)\), where
\[
 c=\begin{cases}
  \min(4100000,T_0+x^+/2)+T_0+x^+-x & \text{one }E,\\
  2(T_0+x^+)-x & \text{two }E .
 \end{cases}
\]
\end{lemma}

\begin{proof}
Use \eqref{eq:gains-third} for a first pass.
For two cold unknowns use \eqref{eq:gains-cold}
at both. For a single cold unknown fix the other turn in
the high or active exterior catalogue as required, use the
exact join between the two known positions and apply the
same rule at the unknown. For no cold unknowns both remaining
positions have finite catalogues and \eqref{eq:initial-direct}
applies. Both orders are included, interchanging the
two exposures on reversal. These alternatives give a
lower bound on \(\rho_F\), rounded down and capped as
for \(e_3^{\rm g}\). The bound is stored in \file{ei3.bin}.

If even one exterior position lies outside the explicit list,
add \(B_0\) just once. All other exterior positions have
nonnegative rates. For the entirely explicit case join the
two required catalogues at every common \(w\) and include the
amount of each exterior position in the minimum, as in the
preceding proof. The explicit comparison tries \(2070226352\)
assignments and accepts \(1063661670\). Divide down and cap
the minimum over both cases as above. The masks \(1,2,3\)
cover the \(617418\) triangular low positions.

Each \(E\) pays \(T_0+x^+\) before the rate increment.
A high position pays \(\min(h',T_0+\lceil x^+/2\rceil)\)
by \eqref{eq:donors-single}. Lemma~\ref{lem:gains-elig}
therefore gives \(c\) after subtracting \(x\). Both choices
of \(c\) also dominate \(T_0+x^-\). These calculations
use none of \eqref{eq:gains-exterior}.
\end{proof}

\subsection{Quadrangles with at most two low positions}

For a marked step \((a,b)\) only these two arguments and the
activity bit are needed for \(\alpha\). At its incoming side,
\(w_s\) uses the previous record as well and the supplementary
marked price requires both incident steps active. Hence the
four directed records and four activity bits suffice to compute
\(R_F\) exactly by \eqref{eq:ledger-face}. The marked step lists
are formed with both senses and all changes of names. They give
\(47161\) canonical high steps and \(63692\) step and bit keys
from the \(639008\) explicit exterior rows. For a fixed exterior
key retain the least \(\min(B_0,\lfloor \alpha_z\rfloor)\).

A necessary test for two consecutive records \(p,q\) of a
declaration, at a marked turn, is that
\begin{equation}\label{eq:gains-window}
                (p[0],p[1],q[1],q[2])
\end{equation}
occur in a \(\operatorname{Fit}_4\) window with either or
both outside entries permitted to be erased. In fact these
are the four consecutive words at that owner, apart from
possible blanks at the two outer positions. The positions
are distinct even at degree four. Expanding in all charts,
including reversal with the bars, and admitting the blank
variants gives \(25162344\) literal windows.

\begin{lemma}\label{lem:gains-q1}
At a marked \(I\) between two high positions, use the native
low frame at \(i\). At the first high take the record just
before its contact to the low and at the second the record
just after its contact to the low, in this frame. Entry
\(q_1\) of \file{q1exact.bin} for the turn and this ordered
pair satisfies
\[
                         q_1\le \rho_F/2.
\]
An absent key excludes the observation. The bound is valid
even with a low opposite. The two high payments together
cover \(X_i^+\), and if the opposite position is low they
cover both positive parts simultaneously.
\end{lemma}

\begin{proof}
Take \(u=Xe_i\), \(v=e_{i+1}\). The high steps
\((t,u)\) and \((v,w)\) give precisely the observations
\(Xt,w\), or \(r_1(i),r_0(j)\) in Section~\ref{sec:levels}.
Enumerate both high steps and bits, and require
\eqref{eq:gains-window} at the opposite position with
\(p=Xw,q=t\). Here admit the cold bit unconditionally
and the active bit if the step \((w,t)\) occurs among the
full \(176942\) active declarations. This includes all
possible classes opposite \(i\). For each observation take
the minimum of
\(\min(10^9,\lfloor R_F/(2U)\rfloor)\). The verifier
checks that no negative minimum occurs. In carrying the
canonical step back to the low frame one applies the inverse
permutation and on reversal takes \((Rw,Rt)\) in place of
\((t,w)\) before forming the two observations. Because the
actual reading is present, this gives the claimed bound.
Keys with a completion of value zero are retained.

Of \(98408224\) observation pairs tried at \(13827\) canonical
low steps with their bits, \(4330141\) pass the window test.
There are \(29290023\) resulting rows at literal low turns.
Of \(37489\) marked low turns, \(9130\) have no completion
and \(616\) have minimum zero among their observations.

For the payment assertion put \(J_i=\lceil X_i^+/2\rceil\).
When there is a single low, each high neighbour can pay at
least \(Q_0+J_i\) by Lemma~\ref{lem:donors-marks}. If there
is another low at turn \(j\), set \(V=J_i+J_j\). Normally
both high positions provide \(Q_0+V\). In
\eqref{eq:donors-alternate}, when one high is turn \(4\)
of row \(199323\) and the other belongs to a different
row, the two amounts are
\[
         Q_0+(V-1300000)^+,\qquad Q_0+V+1300000.
\]
Their sum is at least \(2(Q_0+V)\). The second is at
most \(8799807\) by Lemma~\ref{lem:marked-high}.
This proves the simultaneous assertion also when the
opposite low repeats an owner.
\end{proof}

Consequently, after charging the low defaults, each qualifying
singleton can keep \(X_i^-\) as well as \(q_1\). When a separate
test excludes a low opposite \(i\), the whole amount \(2q_1\)
can be used and the high payments can be refined. In that
case only the one low makes a claim.

\begin{lemma}\label{lem:gains-q2}
For an adjacent low pair with two non-low positions on a
quadrangle, take \(q_2\) from \file{q2expanded.bin} at the
actual contact, side and mask. Then
\[
                 0<q_2\le\rho_F+\sum_{z\text{ at }E\text{ turns}}\alpha_z .
\]
A zero entry excludes the arrangement. With two highs the
ordinary amount after the two opposite payments \(K\)
are set aside and the low defaults and common signed fee
are charged is at least \(Q_0+Y_0^-\), in addition to \(q_2\).
\end{lemma}

\begin{proof}
Write the cyclic steps as \((u,v),(v,w),(w,t),(t,u)\),
with lows first and last. For an after choice, \(u\) goes
from the second low to the first in normalized order.
Thus \(u\) is the exchanged first contact record, \(v\)
the next record there, and \(t\) the exchange of the other
exposed record in this frame. For a before choice interchange
the roles of the low positions in the walk, maintaining the
original order for the mask. This determines \(u,v,t\)
and both low activity bits. At the two remaining turns the
consecutive records must be
\[
                         Xv,w\qquad\text{and}\qquad Xw,t .
\]
Minimize over the following choices for the two positions.

\begin{itemize}
\item A high or explicit exterior position uses its listed
step and an available activity bit. Each such step determines
\(w\), so when both steps are listed require a common \(w\).
\item An exterior position may instead use the outside
bound \(B_0\). If just one does so, require
\eqref{eq:gains-window} on its records. Allow the cold bit,
and allow the active bit when its step occurs among the
\(223\) canonical marked steps of the \(231\) active
exterior declarations.
\item When both positions are taken outside the explicit
list, include the candidate \(2B_0\) alone. In all other
cases use \(\min(10^9,\lfloor R_F/U\rfloor)\) plus the
indicated exterior amounts.
\end{itemize}

The last rule discards only nonnegative slack in the
two-outside case. Every physical choice is included with
at most the available amount. Where the list of choices is
empty write zero. On each mask the least evaluated numerator
\(R_F\) is \(2652384>U\), proving the strict positivity for
nonempty cases.

There are \(6908629\) eligible marked sides, including both
sides on a fixed direct reversal. Up to direct changes of
names and keeping both bits, these give \(679385\) distinct
queries. The resulting literal counts are
\[
\begin{array}{crrr}
\toprule
 \text{mask}&q_2=0&0<q_2<30000000&q_2\ge30000000\\
\midrule
 0&4278063&1022988&1607578\\
 1&3329236& 354001&3225392\\
 2&3145404& 385692&3377533\\
 3&      0&  58199&6850430\\
\bottomrule
\end{array}
\]
For the high payment claim, \(Y_0\le18199429\) by
Lemma~\ref{lem:marked-high}. Each high has at least
\(\min(9100000,Q_0+\lceil Y_0^+/2\rceil)\) beyond \(K\)
by Lemma~\ref{lem:donors-marks}. Twice this lower bound is
at least \(Y_0^++Q_0\). Subtracting \(Y_0\) gives the claim.
\end{proof}

The two marked tests apply to disjoint types of face.
A conditional estimate with a more specific common record
can replace the corresponding minimum, using the same slack
once. Similarly \eqref{eq:gains-exterior} and the marked
pair bound each include the rate allowance at their exterior
positions. Only an independently proved excess above this use
can support any further claim at one of these positions.

\subsection{Exact checks and table conventions}

All paths below are relative to \file{supplement/}.
The scripts in \file{stages} assemble the
inputs from the fixed lists and prices of the proof.
The relevant checks are as follows.

\begingroup
\raggedright
\begin{itemize}
\item \file{ledger.sh} builds the triangle comparisons from
\file{lib/prices/assemble.rs} and
\file{checks/boundary/adjust.rs},
using twice the lesser high cap for the two-high test.
It builds the passive table with
\file{checks/triangles/assemble.rs}
and \file{passive.inc}. The table is one signed 64-bit
numerator per native low position.
\item The triangle catalogues and minima are in
\file{checks/grants}.
The program built with \file{assemble.rs} writes the triangle
tables \file{minhighfull.bin}, \file{e3ghost.bin},
\file{e3exact.bin}, \file{ei3.bin} and \file{ei3exact.bin}.
The pair tables use index \(2k+b\),
with \(k\) starting at one and a reserved pair of entries
at index zero. The high minimum is a signed 64-bit numerator.
The exterior tables are signed 32-bit amounts in parts per
billion. The two singleton exterior tables take four fields
per literal turn in mask order and use masks \(1,2,3\).
\item The marked tests are in
\file{checks/marked-bounds/marked.inc}
with its \file{assemble.rs}. A singleton entry is a 32-bit
turn index, two six-word records with 16-bit word indices
and a 32-bit amount. A pair entry is the 32-bit side number
followed by four 32-bit amounts in mask order.
\end{itemize}
\endgroup

All these binary fields use little-endian order.
The last two groups of tests are run by \file{base.sh}.
Every displayed rounding down is performed before using
the bound in a finer common unit.

%% file: paper/walls.tex
\section{Quadrangles with three low positions}\label{sec:walls}

A quadrangle with three low positions has a single run \(R\) of type
\(W\). Its fourth corner serves both ends of the run. In particular,
when that corner is high, the two choices of a high row and slot
cannot be made independently. We describe the common-corner test
and the amount of the face allowance used at an exterior corner.
We specify this latter amount even when the run needs no extra
payment, since Appendix~\ref{sec:potentials} uses what remains.

\subsection{The two directed arms}\label{ssec:walls-arms}

Use the low and high lists of Lemma~\ref{lem:roster-lists}, in their
fixed readings. At the middle low turn \(i\), call the contact
through \(i\) the first arm and the contact through
\(\operatorname{next}(i)\) the second arm. A raw low--low
contact \(k\) of Section~\ref{sec:closed} gives code \(2k\) when
traversed from its first end, and \(2k+1\) from its second.
Use the inverse chart in the second case. When the two slots
have the same index and the chart is its own inverse, use only
\(2k\). Retain the side of the contact that lies on the quadrangle.
The name of the run is \((i,p,q)\), with \(p,q\) the first and
second directed codes.

Let \(j,j'\) be the slots at the outer lows on these two
contacts, with charts \(g,h\) from their respective frames into
the middle frame. Write \(u,v\) for their exposed slots facing
the non-low and \(k_1,k_2\) for their turn indices. Explicitly,
\[
\begin{array}{c|cc}
 &\text{direct chart}&\text{reflected chart}\\ \hline
 (u,k_1)\text{ using }g&
 (\operatorname{prev}(j),\operatorname{prev}(j))&
 (\operatorname{next}(j),j)\\
 (v,k_2)\text{ using }h&
 (\operatorname{next}(j'),j')&
 (\operatorname{prev}(j'),\operatorname{prev}(j'))
\end{array}
\]
Indeed the quadrangle is after the first contact and before the
second at the middle owner. On crossing to an outer low the side
switches precisely for a direct chart. The exposed sides at \(u,v\)
therefore have signs \(\chi=\sigma(g)\), \(\chi'=-\sigma(h)\).
In computing \(X_R,Z_R\) both internal fees have to be taken in
the raw order. Define \(\tau(c)=1\) for an even code or a reflected
chart, and \(\tau(c)=-1\) otherwise. The signs are \(\tau(p)\)
and \(-\tau(q)\) on the respective fees. This follows from the
same side switch. In a fixed direct reversal the signed fees are
zero. All three turns are marked, so use the default low costs
at \(i,k_1,k_2\).

Use \(X\) on a record for exchange of the two triples, as in
Lemma~\ref{lem:contact-records}. In the middle frame put
\[
         a=X(g e_u),\qquad b=h e_v .
\]
Starting with the first outer low, the four steps in succession are
\begin{equation}\label{eq:walls-steps}
 (a,Xe_i),\quad (Xe_i,e_{\operatorname{next}(i)}),\quad
 (e_{\operatorname{next}(i)},b),\quad (b,a).
\end{equation}
In particular the records at the fourth position occur in
the order \(Xb,a\). This order is used in the high and exterior
tests alike.

To generate the domain, take both directions of each eligible
contact as above. For a directed code starting at slot \(s\)
insert it in the first list of turn \(s\) when that turn is marked,
and in the second list of turn \(\operatorname{prev}(s)\) when
that turn is marked. At each \(i\) take the full product of the
two lists. The actual two sides necessarily occur in the product,
including when one or both outer occurrences lie at an owner
already encountered. This gives \(13\,811\,017\) arms and
\(1\,444\,721\,040\) names. Write \(SSS\) when all three low
positions are in \(S\). This accounts for \(10\,055\,267\)
names. We keep the other \(1\,434\,665\,773\), each having at
least one position in \(O\), in the same conventions.

\subsection{The high allowance}\label{ssec:walls-high}

Suppose the fourth position is at a high owner. Its ordinary
corner amount \(h'\) is taken at the actual turn, as in
Lemma~\ref{lem:gains-elig}. Recall the notation of
\eqref{eq:donors-wall},
\[
 A_0=K+\min\{h',Q_0+X_R-\lfloor b(F)\rfloor\},\qquad
 c_*=\left\lceil\frac{X_{k_1}^{+}}{2}\right\rceil+
   \left\lceil\frac{X_{k_2}^{+}}{2}\right\rceil ,
\]
replacing \(c_*\) by zero on high row \(199323\).
By \eqref{eq:marked-W}, \(h'+12r_F/U\ge Q_0+X_R\).
Thus either entry of the minimum gives
\[
                    b(F)+A_0-X_R\ \ge\ K+Q_0 .
\]
This uses \(b(F)\ge12r_F/U\) from Lemma~\ref{lem:ledger-local}.
The payment already includes the opposite grant \(K\).

Call the run specified when \((i,p,q)\) occurs in the last three
fields of a quadrangular request of \file{active.req} in
Section~\ref{sec:donors}. Use the first field \(j_*\) and the
fifth field \(s_*\) of this request, including signs. Membership
is by triple, even if several triples use the same first field
or the duty is zero. There are \(145\,980\) triples and \(2\,434\)
different first fields.

On an unspecified run, \eqref{eq:donors-wall} allows
\(\max\{A_0,Q_0+c_*\}\). An extra amount above \(K+Q_0\)
after subtracting \(X_R\) is therefore
\begin{equation}\label{eq:walls-extra}
 \begin{split}
 d_H&=\max\{0,Q_0+c_*-A_0\}\\
    &=\max\{0,\ Q_0+c_*-K-h',\
                \lfloor b(F)\rfloor-X_R-K+c_*\}.
 \end{split}
\end{equation}
On a specified run use the payment
\(K+Q_0+X_R-\lfloor b(F)\rfloor+s_*+B[j_*]\)
in \eqref{eq:donors-wall}. It gives the signed extra
\(s_*+B[j_*]\), since the fractional part of \(b(F)\)
is nonnegative. The unspecified extra is then omitted.

Here is how we obtain the lower bound \(s_R\) on the extra.
On a specified run use \(s_*+B[j_*]\) directly. Otherwise take
the minimum of \eqref{eq:walls-extra} over the high matches
described next. In comparisons needing no positive extra, zero
suffices for the unspecified case.

\paragraph{Matching the high turn.}
For a prescribed exposed low slot enumerate all high slots
whose records exchange with its record under a chart. One may
index by the least image under the \(96\) charts. Fix a map to
that image for the query and keep every minimizing map for the
stored slot. Composing with the inverse query map recovers every
possible alignment. Apply the contact tests of the ledger,
including the requirements on the other side of the contact.
Among \(39\,990\,767\) low--high exchanges with a marked flank,
\(34\,511\,406\) pass.

For each arm compose its high-to-outer chart with the
outer-to-middle chart. If the resulting chart is direct, the
first arm meets the \emph{second} of the two consecutive slots at
the high turn, by \eqref{eq:walls-steps}. Thus for a match at
slot \(l\) the turn starts at \(\operatorname{prev}(l)\).
For a reflected chart it starts at \(l\). On the second arm
interchange these two choices. Intersect the lists on the
absolute high turn and the entire composite chart. These are
necessary equalities since the two arms reach the same corner
with a single reading. In particular any true match is retained.

For \(SSS\) one may equivalently match the two consecutive
records together against all high marked turns, interchanging
their order on reflection, and test all four contacts. The
same minimizing-map argument applies to the pair. Here
\file{wall.rules} records the minimum in the unspecified
calculation, keyed by \((i,p,q)\). Among \(2\,323\,376\)
keys with a matching step there are \(94\,672\,221\) matches
before testing eligibility. Of the keys, \(165\,416\) have
no eligible match (entry \(-1\)), \(132\,997\) have minimum
zero and \(2\,024\,963\) have positive minimum. Missing keys
have no matching step. A specified charge is used in place of
the minimum for its triple.

For the arithmetic write \(t_s\) for the side field
\eqref{eq:ledger-raw} and \(G_s=12r_{e(s)}\).
The value used in \eqref{eq:walls-extra} can be computed as
\[
  \lfloor b(F)\rfloor-X_R
     =\left\lfloor\frac{\sum_s(G_s-2t_s)}{2U}\right\rfloor-X_R.
\]
This uses all four contacts. The implementation can subtract
\(2U\) times each outer low cost with its signed fee in the
corresponding arm, before division, and subtract \(X_i\)
afterwards. All these low costs are integers, so the result
is the same with floor division even at negative numerators.

\subsection{The exterior allowance}\label{ssec:walls-ext}

Suppose the fourth position is at an exterior owner \(w\).
Let \(e,f\) denote the two internal low--low contacts, counted
on their respective sides of the run. With \(\alpha_w\) as in
\eqref{eq:exterior-rate} we construct a nonnegative integer
\(\omega_R\) satisfying
\begin{equation}\label{eq:walls-exterior}
    \omega_R \ \le\
        \frac{12r_F+6r_e+6r_f}{U}+\alpha_w .
\end{equation}
The two radial contacts contribute none of their contact slack
to this estimate. In particular the remainder in
\eqref{eq:potentials-residual} uses the very same \(\omega_R\).

The outside owner has two consecutive records \(Xb,a\).
Its four-word interval must have the pattern
\[
                       b[3],\ b[4],\ a[1],\ a[2] .
\]
The first and last entries may be blank. Use the
\(\operatorname{Fit}_4\) list of Section~\ref{sec:domain},
allowing erasure of either or both outer words, in all charts.
Indeed the four slots from the predecessor of the first
record to the successor of the second are distinct, since
the degree is at least four. A blank leaves that position
unspecified. The list of least images including the erasures
has \(262\,761\) patterns.

At the exterior step always try cold status. Also try active
status if this step occurs up to the chart action among the
\(231\) active exterior declarations of
Lemma~\ref{lem:roster-lists}. Keep status and step together,
minimizing the integer part of the exterior rate over all
matching explicit exterior turns and the default \(15\,849\,001\).
Write \(g_\epsilon\) for this minimum at status \(\epsilon\).
There are \(63\,692\) keys from the explicit list.
Using the default even when a turn is listed is safe. An
unlisted exterior supplies at least the default by
Lemma~\ref{lem:roster-lists}. In particular the actual
status is tried and its \(g_\epsilon\) is at most
\(\alpha_w\).

In the middle frame compute the four marked step charges
\eqref{eq:ledger-step} and the four marked side charges
\eqref{eq:ledger-sides}, using \eqref{eq:walls-steps} with
the actual low activity bits and the trial fourth bit.
At a join of \((z,u_0),(u_0,v_0)\) always use the initial
marked root at \((u_0,v_0,z)\). Add the supplementary root
exactly when both steps are active. Let \(r(\epsilon)\) be \(Q\)
less this sum. Put
\begin{equation}\label{eq:walls-floor}
 \omega_R=\min\left\{2^{31}-1,\
     \left\lfloor\frac{
        6(r_e+r_f)+\min_\epsilon
                \big(12r(\epsilon)^+ + U g_\epsilon\big)
                          }{U}\right\rfloor\right\}.
\end{equation}
For the actual bit \(r(\epsilon)=r_F\ge0\), proving
\eqref{eq:walls-exterior}. In particular replacing a
negative value for a trial by zero cannot exclude any
actual face. The array grants used for \(e,f\) are \(12r_e\)
and \(12r_f\), and the two side fields are checked against
\eqref{eq:ledger-raw}.

For \(SSS\) the array \file{e4exact.bin} gives this bound,
in the order of the directed arm products. A row consists
of four signed little-endian \(32\)-bit integers
\(i,p,q,\omega_R\). The generator may return zero without
further calculation on a failed complete four-word test.
The comparisons with blank flanks still use the physical
pattern test. On the full register, for a fixed \(i\),
group each arm by the record it prescribes at the outside
step and its outer low's activity bit. A pair of groups fixes
the pattern and all choices at the fourth step and its
two incident joins. The other costs and the two internal
contact grants are retained for each actual pair of arms.

\subsection{Coverage of the comparisons}

In the notation of \eqref{eq:openings-test}, let \(\Omega_R\)
sum the two direct half payments \(\Omega(u,\chi)\) and
\(\Omega(v,\chi')\). Use \(P_R=0\) and let \(C_R\) bound the
signed levels as in \eqref{eq:openings-W}. The alternative levels
and compensation on quadrangles with two lows do not apply here.
Write \(F_R\) and \(A_R\) for the signed transfer costs of
Appendices~\ref{sec:wings} and~\ref{sec:potentials}, respectively.

\begin{lemma}\label{lem:walls-bound}
Every \(W\) satisfies the run inequality with the allowance
\eqref{eq:openings-W}. More precisely,
\[
 Z_R+C_R+F_R+A_R\ \le\
 \Omega_R+
 \begin{cases}
       K+Q_0+s_R & (H),\\
       K+E_0+174\,166-X_R+\omega_R & (E).
 \end{cases}
\]
In the high case the run allowance on the right is covered
after subtracting \(X_R\) by the high payment and \(b(F)\).
In the exterior case it uses \eqref{eq:walls-exterior},
the exterior payment \(E_0\), the separate \(174166\)
of Lemma~\ref{lem:exterior-budget}, and one opposite \(K\).
\end{lemma}

\begin{proof}
Availability follows from the preceding calculations and the
payment bounds of Sections~\ref{sec:donors} and~\ref{sec:exterior}.
We describe the exhaustive comparisons. All costs are counted
by occurrence, with scale \(2\Lambda=359\,251\,200\,000\) per
part per billion.

For \(SSS\) use the common high maximum from
Lemma~\ref{lem:levels-common}. For an exterior use the signed
sum of the levels at the two exposed slots, with the exact
charges on their respective sides. The transfer \(F_R\) here
can include a receipt from the two triangular wings of the
quadrangle, as proved in Appendix~\ref{sec:wings}. The exterior
fee uses the exact triple \((i,p,q)\) at each leg.
Every finite high query has either a specified payment or a
valid ordinary entry. Direct evaluation of the displayed
difference, right side less left, gives
\[
\begin{array}{lrrr}
\toprule
  &\text{distinct keys tested}&\text{zero or negative}
      &\text{minimum in scaled units}\\
\midrule
 H&2\,157\,960&0&56\,138\,914\,342\,392\\
 E&3\,785\,596&0&152\,414\,997\,452\,812\\
\bottomrule
\end{array}
\]
The exterior keys are all products passing the four-word
test. There are \(3\,800\,280\) entries with repetitions in
the observation file. Among the finite high cases \(2243\)
use a specified payment, including eleven negative duties.

For a run with at least one \(O\) use the two individual
signed upper bounds of Section~\ref{sec:levels} at \(H\).
Specifically put \(f=g^{-1}h\) in the notation of the arms.
At \(u,v\) the two required observations are \(fXe_v\)
and \(f^{-1}Xe_u\) by the common fourth step. Use the
corresponding side maxima in \file{bands.txt}, falling back
to that side's overall maximum. A missing-case sentinel
excludes an actual presentation, and a disabled slot has
level zero. Both bounds hold on the same actual reading.
At \(E\) use the two signed scalar levels and the two fees
for \((i,p,q)\) from Appendix~\ref{sec:potentials}.
For both kinds of fourth corner \(F_R=0\).

Move the two direct amounts and \(K\) to the left of the
comparison. At \(H\) also subtract \(Q_0\) and, on a specified
case, the signed extra. At \(E\) subtract
\(E_0+174166-X_R\). This is the remaining demand computed
in the arm comparisons. A nonpositive demand is covered.
At positive demand use the following tests.
\begin{itemize}
\item At \(H\) a specified run must have no matching high
      completion. In the other cases compare the demand
      to \eqref{eq:walls-extra} at every match. The minimum
      search may stop at zero since all these extras are
      nonnegative. Of \(238\,301\,536\) positive demands,
      \(1\,003\,735\) have a common high completion.
      The search makes \(25\,552\,096\) comparisons,
      with no failure.
\item At \(E\) the \(87\,963\,888\) pairs of arm groups
      over the full domain allow the window test to be
      done first. It excludes \(1\,175\,244\,484\) literal
      pairs. Of the passing pairs, \(3\,785\,596\) are
      \(SSS\) and \(265\,690\,960\) have at least one \(O\).
      Among the latter, \(11\,077\) demands in \(3\,774\)
      group pairs are positive. Each is at most
      \eqref{eq:walls-floor} for its own arms.
\end{itemize}
This proves the comparison at every run of the stated type.
\end{proof}

\paragraph{Finite checks.}
The following directories lie under \file{supplement}.
\begin{itemize}
\raggedright
\item The selected products use \file{marked.rs} in
      \file{generators/paths}.
      Their high and exterior tables use \file{wall.rs} and
      \file{e4exact.inc} in
      \file{checks/grants}.
\item The selected comparisons use the mixed checker of
      Section~\ref{sec:openings}. The other products use
      \file{lib/openings/WPrices.rs} with \file{high.rs}
      and \file{exterior.inc} in \file{checks/three-low}.
      The latter directory also contains \file{marks.rs},
      which generates the full list of arms.
\item The verifier in \file{cross/all-gains} reconstructs
      the arm products and tests both fees at every admitted
      exterior triple.
\end{itemize}
The file \file{w248.arms} consists of the sorted triples of
unsigned little-endian \(32\)-bit integers giving the middle
slot, the directed code and the arm number (\(0\) first,
\(1\) second). Each code together with its arm number fixes
the middle slot. Thus storing arm terms once and adding the
terms depending on the pair at lookup preserves the full
comparison.

%% file: paper/wings.tex
\section{Transfers across two exposed contacts}\label{sec:wings}

Some short faces in Section~\ref{sec:openings} receive a
credit against their costs. For each such credit we look
across the two contacts at the ends of the low run. The
two faces seen there, called its \emph{wings}, must together
pay enough. Testing the two separately would lose the
information that their observations come from the same
non-low owner.

\subsection{Credits and debits}

Use the four nonnegative tables \(\mathsf W,\mathsf Z,
\mathsf Y,\mathsf X\) in \file{wings.txt}, with denominator
\(D_1=28\,800\,000\) and zero for a missing price.
The first two have keys in \file{tt.txt}, the last two
in \file{exterior.txt}. The sans serif letters refer only to
these tables. A centre is a face receiving a credit.
\begin{itemize}
\item A triangle with positions \(S,S,N\) receives
\(\mathsf W\), and also \(\mathsf Y\) if \(N\) is in \(E\).
A quadrangle with positions \(S,S,S,E\) receives
\(\mathsf Y\). Its middle low turn is unique, even if
the outer positions have the same owner.
\item At a triangle with positions \(S,S,N\) each exposed
low slot pays \(\mathsf Z\) on the triangle side. When
facing \(E\) it also pays \(\mathsf X\) with the record at
\(E\) facing the other low, in the paying frame.
\item At a triangle with positions \(S,N,N\) both slots
at \(S\) pay \(\mathsf Z\). Each facing \(E\) also pays
\(\mathsf X\) using the observation specified below.
\item At a triangle with positions \(S,O,N\) only the
\(S\)-to-\(N\) slot pays. Use \(\mathsf Z\) with the
singleton key at the turn of \(S\), repeating the bit
of \(N\) at both positions. For \(E\) add \(\mathsf X\)
with the unspecified observation.
\end{itemize}
All other terms are zero. Charge each debit even in the
absence of a credit across its contact. On each low run
\(R\) let \(F_R\) be the sum of the \(\mathsf Z,\mathsf X\)
debits less the \(\mathsf W,\mathsf Y\) credits.

\begin{lemma}\label{lem:wings-sum}
With the actual occurrences counted separately,
\[
 \sum\mathsf W\leq \sum\mathsf Z,\qquad
 \sum\mathsf Y\leq \sum\mathsf X,\qquad \sum_R F_R\geq 0 .
\]
\end{lemma}

\begin{proof}
We give the side conventions, the complete sets of wing
choices to be tested, and the two numerical comparisons.
At a low slot \(u\) the sign \(+1\) means after \(u\) in
its native order and \(-1\) means before. The wing is on
the opposite sign at the same slot. For \(\mathsf Z\)
use the side number \(2u\) for \(+\) or \(2u+1\) for
\(-\), followed by the face data. For \(\mathsf X\) use the slot,
sign \(+1\) or \(-1\), and observation. The unspecified
observation is a record of six blanks. Use bit 0 for
\(H\) and 1 for \(E\).

\paragraph{Face data.}
Rows and absolute slots start at zero. The contact
indices of Section~\ref{sec:closed} start at one. The
three keys, written as integer lists, are as follows.
\begin{enumerate}
\item For a singleton turn \(i\) of row \(r\) use
\([73,r,i,h,0]\), with mask \(h\) having its low bit
at slot \(i\) and the next bit at its successor.
The two signs are \(+,-\) in this order.
The substitution at \(S,O,N\) uses \(h=0\) or \(3\)
and charges only the actual exposure at \(S\).
\item For a triangular pair use \([80,k,i,j,h]\),
where the raw contact \(k\) has slots \(s,t\), in that
order, and chart \(g\) taking the second frame to the
first. Here \(h=0\) or \(3\) according to the common
\(N\). Keep both actual turns \(i,j\), even when a
different table identifies the two sides of this contact.
The side after \(s\) gives \(i=s\) and exposes its successor
with sign \(-\). The side before \(s\) gives \(i\) equal
to its predecessor and exposes that predecessor with
sign \(+\). At \(t\) use the same rule with the side
interchanged for direct \(g\) and unchanged otherwise.
\item For the quadrangle use \([87,i,p,q,1]\), with
marked middle turn \(i\) and directed contacts \(p,q\)
out of \(i\) and its successor. Each directed code is
twice the raw index plus the reversal bit, zero on a
fixed reversal. Write \(a,b\) for the charts from the
two outer positions into the middle frame. At the first
outer position the internal side is before for direct
\(a\) and after otherwise. At the second it is after
for direct \(b\) and before otherwise. Obtain the two
exposures as for a pair. The chart from the second outer
frame to the first is \(g=a^{-1}b\).
\end{enumerate}
In \file{tt.txt} the letters \(\mathtt I,\mathtt P\)
stand for the initial numbers \(73,80\), respectively,
and the terminal zero at a singleton is implicit. In
\file{exterior.txt} the bracketed list gives the
\(\mathsf Y\) key. In each file the integer following
the table letter links the key to the price.
These rules follow by going around the face, using the
fixed frames of Section~\ref{sec:domain}. In particular
the chart in a comparison uses the given occurrences,
including their chosen starting slots.

\paragraph{The wing choices.}
At each positive centre verify that both opposite signs
are unmarked turns. By Lemma~\ref{lem:contact-map} both
wings are then triangles. For a \(\mathsf W\) credit
include both singleton masks consistent with the known
bit at the paying slot, with no further record. For
\(\mathsf Y\) always include the unspecified observation.
These choices include the mixed \(S,O,N\) rule, which
requires no information at \(O\).

For each eligible \(S,S\) contact take each unmarked side
and use each of its two exposed slots as the paying slot
in turn. Add the resulting pair key with the known bit
repeated. If \(v\) is the other exposure of this triangle
and \(g'\) maps its frame to the paying frame, add the
record \(X(g'e_v)\) to this choice. It is precisely the
record at the common \(N\) toward the other \(S\), by
Lemma~\ref{lem:contact-records}. For an \(E\) exposure
use this record also as a possible \(\mathsf X\) observation.

The remaining specified observations for \(\mathsf X\)
come from singleton wings with neighbours \(E,H\).
At the slot \(u\) facing \(E\) let the paying sign be
\(s\). The slot \(v\) facing \(H\) is the successor of
\(u\) for \(s=+\) and its predecessor otherwise.
By Lemma~\ref{lem:levels-single} a specified observation
requires \(v\) to occur as a low slot in \file{levels.txt}.
For each such \(v\) take every high slot \(w\) and chart
\(a\) with \(a e_w=Xe_v\). Take \(w'\) next to \(w\),
the successor in the native high frame if
\(s=\sigma(a)\) and the predecessor otherwise.
Indeed, for \(s=+\) the triangle is before \(v\), hence
after \(w\) in the paying frame. For \(s=-\) both
sides reverse. The record at \(E\) toward \(H\) is
therefore \(X(ae_{w'})\). Include every such record,
checking its presence in \file{reach.bin} and checking
that index zero there is the unspecified record.
Two exterior neighbours give the unspecified observation
at both ends.

\paragraph{Compatibility.}
Let the centre have exposed slots \(u,v\), in the order
used for its key, and relative chart \(g\) as above. In
the first frame the two records at the common non-low
owner are \(c=Xe_u,\ d=X(ge_v)\). If the choices at the
wings give further records \(l,r\) in the respective paying
frames, use \(l,gr\) in this comparison.

For \(\mathsf W\), examine all known words in the first
triples of \(c,d,l,gr\). Reject only if two different
words use the same ordered pair of rim labels. Such a
pair is available at most once at an owner. Multiple
observations of the very same word are allowed.

For \(\mathsf Y\), take the list \(l,c,d,gr\), omitting
unspecified end records. Reverse the list when the centre
is after \(u\). The result consists of consecutive records
at \(E\). Indeed a centre after \(u\) lies before its
opposite slot in this frame, so the slot with record \(d\)
immediately precedes that with record \(c\). The two wings
use their other sides. The order reverses for a centre
before \(u\).

Read the middle word of the first triple of each record
in order, adding the preceding word of the first record
and following word of the last when known. This gives at
most six consecutive words. For distinct slot positions,
expand to ordered pairs, require no repeated pair, and
require that the first coordinates occur as a cyclic
interval in the leaf order with widths of some scaffold.
All targets used must be available there. Try every cut,
including those inside a leaf interval. To allow a repeat
of the same slot, also try every period from four up to
one less than the number of words. Require the words to
repeat with that period and the first period to pass
the same test using the complete circuit of leaf widths.
These alternatives cover every degree by
Lemma~\ref{lem:contact-map}.

\paragraph{Verification.}
The program \file{check.rs} in
\file{checks/wings} uses the two registers
\file{wide.rows}, \file{high.txt}, the contact and selection
files \file{wide.edges}, \file{selected.txt},
\file{selected.mask}, and the five files named above for
prices, keys and observations. It checks exchange at all
\(1\,159\,587\) eligible \(S,S\) contacts. The positive
entries number \(90,25\,912,835,48\,101\) for
\(\mathsf W,\mathsf Z,\mathsf Y,\mathsf X\), respectively.
There are \(169\) different queries for \(\mathsf W\)
including the bit and \(1\,122\) for \(\mathsf Y\).
Of the latter, \(756\) have the required slot in
\file{levels.txt}, giving \(828\,117\) high matches over
all charts. The interval test uses all \(4\,096\) scaffolds.
Taking the Cartesian product of the two wing lists at
each positive centre gives the following counts. The last
column is the minimum sum of the two debits less the
credit among retained pairs, in numerator units.
\begin{center}
\begin{tabular}{crrr}
\toprule
Credit & Pairs & Excluded & Minimum\\
\midrule
\(\mathsf W\) & \(348\,687\) & \(148\,155\) & \(986\,349\,920\)\\
\(\mathsf Y\) & \(357\,635\) & \(227\,833\) & \(651\,274\,360\)\\
\bottomrule
\end{tabular}
\end{center}
Every actual pair is retained. Within either account,
a paying side has just one opposite side and that side
belongs to at most one centre. Even if a face supplies
both wings, they use separate occurrences. The two
accounts use separate debits, including at a face that
also receives both credits. Summing gives the result.
\end{proof}

%% file: paper/potentials.tex
\section{Potentials at exterior owners}\label{sec:potentials}

Fix an exterior owner \(v\). At the low end of each contact
with \(v\) we charge a fee on each side. The fee can be negative.
We shall bound the sum at \(v\) by moving part of a fee from
one side to the other, as in Section~\ref{sec:exterior}.
Here the choice of how much to move can depend on the declaration
at \(v\), but must work simultaneously at all its turns.

\subsection{Fees and available amounts}

Index the radial sides as in Section~\ref{sec:exterior}.
Thus \(s=2i+b\) with \(b=0\) before slot \(i\) and \(b=1\)
after it. A row \((i,b,j,p,q,z)\) of \file{certificate/exterior/fees.txt}
assigns the fee \(z/\Lambda\) to \(s\) for the name \((j,p,q)\).
The name \((0,0,0)\) gives the default \(f_s\), zero if absent.
There are two kinds of specific name.
\begin{itemize}
\item A triangle with two lows and one exterior has name
\((0,2k+t,0)\). Here \(k\) is the index of the internal low
contact and \(t=0\) after its first slot, \(t=1\) before.
Use the actual side and the two exposures determined in
Section~\ref{sec:openings}.
\item A quadrangle with three lows and one exterior has name
\((j,p,q)\), with middle turn \(j\) and directed arms \(p,q\)
as in Appendix~\ref{ssec:walls-arms}.
\end{itemize}
Call a face \emph{named} if its specific name occurs in the
table. A specific entry at \(s\) replaces \(f_s\), even if the
entry is zero. In all other cases use \(f_s\). In particular
a long walk uses only defaults. Write \(f_s(F)\) for the fee
so obtained. Write \(A_R\) for the sum over the
exposures of \(R\) facing exterior owners, and \(A(v)\) for
the sum over both sides of all contacts of \(v\) with lows.
Both sums count occurrences.

Every named face has just one exterior corner. On such a face put
\begin{equation}\label{eq:potentials-residual}
 \Delta_F=\frac{a_F}{U}+\alpha_v-p_F,\qquad
 (a_F,p_F)=
 \begin{cases}
  (12r_F,e_3)&\text{on a triangle},\\
  (12r_F+6r_e+6r_{e'},\omega_R)&\text{on a quadrangle}.
 \end{cases}
\end{equation}
Here \(e,e'\) are the two internal low contacts of the quadrangle.
The opening test uses \(p_F\) out of the joint amount
\(a_F/U+\alpha_v\).
Its remainder \(\Delta_F\) is nonnegative by
Lemma~\ref{lem:gains-ep} and \eqref{eq:walls-exterior}.
Put \(\Delta_F=0\) on all other faces.

\subsection{Simultaneous potentials}

\begin{lemma}\label{lem:potentials-total}
At each exterior owner,
\[
                 A(v)+\sum_{F\text{ at }v}\Delta_F\ge-\Xi_v .
\]
\end{lemma}

\begin{proof}
For every possible named face with exposures \(s,t\) choose
an amount \(J_F\) as specified below. We use
Lemma~\ref{lem:side-balance} with \(h=0\) to find potentials
satisfying
\begin{equation}\label{eq:potentials-test}
 \lambda_{\bar s}=-\lambda_s,\qquad
 \lambda_s\ge-f_s,\qquad
 \lambda_s+\lambda_t\ge -f_s(F)-f_t(F)-J_F .
\end{equation}
Adding \(\lambda_s\) to each fee makes every default nonnegative
and bounds the sum on a named face below by \(-J_F\).
Each physical contact with a low supplies one occurrence of
each side, so the potentials cancel. This gives
\(A(v)\ge-\sum_{F\text{ named at }v}J_F\), even if addresses
or positions repeat. It remains to exhibit the potentials
and to bound the sum of the \(J_F\).

\paragraph{Registered declarations.}
For each exterior declaration in \(\mathcal R^*\) take one
system containing all compatible turns and placements. Use
\[
 J_F=\frac{1}{U}\max\{0,a_F+\lfloor U\alpha_v\rfloor-Up_F\}.
\]
This rounds the remainder in \eqref{eq:potentials-residual}
down to a multiple of \(1/U\) and takes the positive part.
Thus \(J_F\le\Delta_F\) on every actual face.

For a triangle write \(i,i'\) for the internal slots in their
retained order, \(g\) for the chart from the second frame to the
first, and \(u,w\) for the corresponding exposed slots.
In the first frame the cyclic list of step initials, starting
at the exterior turn, is
\[
\begin{array}{c|ccc}
 \text{after }i & e_u & gXe_w & Xe_i\\
 \text{before }i& g e_w & Xe_u & e_i .
\end{array}
\]
Indeed the step at the first low is \((Xe_i,e_u)\) after
\(i\) and \((Xe_u,e_i)\) before \(i\). Exchanging the internal
record and transporting the second low gives the other step
in each row. Match the first two initials at the exterior turn
in all \(96\) charts, taking \((a,b)\) to \((Rb,Ra)\) on
reflection. Keep all matches, including ties. The low signs
remain native. Use both flanks and the tag of the matching
turn to compute \(12r_F\) by \eqref{eq:initial-direct}.
A failed necessary window at an opposite join excludes the
placement. None of the named triangles has a fixed direct
reversal, as checked from the contact flags.

On a quadrangle match the last step of \eqref{eq:walls-steps}
in the same way. Use the actual exterior activity bit for
\(a_F\), and the minimum over statuses in \eqref{eq:walls-floor}
for \(\omega_R\). As there, one may take the positive part
of the trial face slack, since \(r_F\ge0\) on every actual face.

\paragraph{Omitted declarations.}
Use one common system for all declarations outside
\(\mathcal R^*\). They are cold and have \(\alpha_v=B_0\).
Write \(\epsilon_F=1\) if the exterior turn meets a distinguished
slot, zero otherwise. For a step \((a,b)\) the two slot records
are \(Xa,b\). Membership in the orbits of \eqref{eq:roster-pattern}
is invariant under a change of chart, so the step determines
\(\epsilon_F\). Use
\[
 J_F=17\,000\,000\epsilon_F+B_0-p_F+
       \begin{cases}
        e_3^{\rm g}&\text{on a triangle},\\
        \lfloor a_F/U\rfloor&\text{on a quadrangle at cold status}.
       \end{cases}
\]
By Lemma~\ref{lem:gains-ep} and \eqref{eq:potentials-residual},
\(J_F\le\Delta_F+17\,000\,000\epsilon_F\).
Each turn has at most one name and each distinguished slot
belongs to two turns. Summing over the named faces at \(v\)
gives \(17\,000\,000\sum_F\epsilon_F\le34\,000\,000N_D=\Xi_v\).

\paragraph{Finite checks.}
The \(374\) rows of \file{certificate/exterior/fees.txt} give
\(65\) positive defaults at \(64\) slots and \(309\) specific
entries on \(277\) triangle and \(14\) quadrangle names.
Eighteen names have entries at both ends. There are \(141\)
explicit zero entries. The program \file{checks/exterior/potentials.rs}
checks the entries against the exposed slots and forms the systems.
Of the \(15\,655\,409\) registered rows,
\(116\,553\) match a step and \(103\,574\) of these are exterior.
Their \(109\,161\) matching turns give \(162\,674\) placements.
Of \(161\,326\) triangular trials, \(128\,568\) pass the window tests.

Discard inequalities already implied by the initial bounds
\(-f_s\). At slots absent from the remaining inequalities take
both potentials zero. This leaves \(9\,661\) inequalities in
\(7\,807\) registered systems. In the common system
\(22\) names have \(\epsilon_F=1\) and \(123\) inequalities
remain. All systems pass \eqref{eq:potentials-test} by direct
substitution in units of \(1/(2\Lambda)\). The two bounds on
the sum of the \(J_F\) give the assertion.
\end{proof}

%% file: paper/replay.tex
\section{The digital supplement}\label{sec:replay}

We describe how to reproduce the finite comparisons. The programs
use integer arithmetic with overflow checks. Decimal displays of
margins are for readability only. The necessity arguments in the
text show that every actual occurrence is covered. In particular
they justify the use of grouped extrema and the exclusion of
impossible alignments. Sections~\ref{sec:ledger} and~\ref{sec:criterion}
give the summation over the map.

\subsection{Full verification}

From the directory containing \file{supplement/}, run
\begin{verbatim}
work=$(mktemp -d)
bash supplement/verify.sh "$work"
\end{verbatim}
The work directory must be empty. One may use any absolute
path on a volume with sufficient space and permission to run
the compiled programs.

Use a 64-bit little-endian Linux system, Bash, the GNU command-line
utilities including GNU tar, \file{flock}, \file{zstd}
and a Rust compiler supporting
the 2021 and 2024 editions. The programs use the Rust standard
library. No optimizer or remote data source is required. Use the
full run for verification. The driver copies only the files
listed in \file{verify.files} to \file{source/} in the work directory,
checks the inputs against \file{certificate/witness.sha256} and
runs \file{rebuild.sh} there. The computation uses only the
staged inputs and the tables built in this run. The driver sets \file{AUDIT=1}. Its
six stages are \file{base}, \file{arms}, \file{open}, \file{extra},
\file{cross} and \file{finish}. With \file{NEGAMI_SERIAL=1} it starts one program
at a time, although individual programs can still be multithreaded.
The file \file{verification/build.log} records the versions and
options. The driver exits with a nonzero status on a failed stage.
The files \file{bootstrap.sha256} and \file{derived.sha256}
in \file{generators/} give checksums for reconstructed files.
The driver also records table digests in \file{verification/tables.sha256}.
The guide \file{supplement/CLAIMS.md} locates the output of each calculation.
The shorter runs of the separate stage scripts without the audit
option omit some of the checks described here.

The accompanying files \file{BASE.md}, \file{ARMS.md},
\file{OPEN.md} and \file{EXTRA.md} in
\file{supplement/stages} give the data flow.
The scripts give complete compiler arguments, input names and
all comparisons against reference transcripts. Several programs
share source fragments. A short Rust program named
\file{assemble.rs} or an analogous source generator combines
these fragments before compilation. The combined sources are
left in the work directory. Readers can inspect the actual
arithmetic there, including the substitutions in generated
functions.

\subsection{Inputs and indexing}

A table prescribing prices is part of the witness. Its numerical
values need only satisfy the inequalities in this paper.
Lists used to restrict the domain or increase a claimed
allowance require checks. For instance the verifier generates
the low and high lists from the enumeration of
Appendix~\ref{sec:roster} and checks them against a second
enumeration. The choice of \(S\) is free. The price checks
include its complement \(O\).

The directory \file{certificate/} contains the numerical choices
and address conventions. The files ending in \file{.cols.zst} use
lossless integer columns. From the preliminary prices and address
choices in \file{certificate/seeds}, together with the shared
tables and the enumerated contacts, the programs in \file{generators/}
construct four radial address tables and three grant arrays.
The inequalities are checked on the resulting entries. The file
\file{generators/README.md} gives the input conventions.

The principal shared data are in the subdirectory \file{d/}
of the work directory. The following names refer to that
directory. They are intentionally distinguished here since the
same short file names can occur in different source directories.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.36\linewidth}X@{}}
\toprule
Files & Interpretation\\
\midrule
\file{below}, \file{low.txt}, \file{wide.rows} &
Three identical copies of the low declarations, including \(12S'\).\\
\file{high.txt}, \file{ex140.txt} & High declarations and the
explicit exterior list \(E_{140}\).\\
\file{active}, \file{active.direct} &
Tagged D4 declarations and the support of \(B_{710}\).\\
\file{selected.txt}, \file{statall} &
The \(14\,004\) and \(877\) indices used for separate prescriptions.\\
\file{wide.edges}, \file{wide.sides}, \file{wide.grants} &
Raw contacts, side amounts and contact allowances with index zero reserved.\\
\file{slots.txt}, \file{pairs.txt}, \file{gamma.txt} &
Default turn amounts, signed contact prices and tagged turn amounts.\\
\file{closed.txt}, \file{prices.Y}, \file{prices.P} &
The sparse unrestricted prices and the dense turn and contact numerators.\\
\file{values.txt}, \file{duty.txt}, \file{wings.txt} &
Signed levels, donor prices and the two wing accounts.\\
\file{obs.bin}, \file{reach.bin} &
Observation requests and the index of opposite records.\\
\file{radial.qq}, \file{radial.bands} &
Compensations at individual contacts and bounds on signed levels.\\
\file{radial.pwb}, \file{radial.iq}, \file{radial.hh} &
Bounds retaining observations at openings.\\
\file{angle.fees} &
The \(374\) signed exterior fees of Appendix~\ref{sec:potentials}.\\
\bottomrule
\end{tabularx}
\end{center}

In particular \file{closed.txt} is obtained from
\file{certificate/closed/low.cols.zst}.
A checker needing these prices under the name \file{low.txt}
uses a separate directory of links. Throughout the supplement
a contact index refers to a raw contact, including the positions
reserved for ineligible contacts, unless the file is explicitly
indexed by a sublist. A field giving the side must use the
convention of that table. The two common conventions
\(0=\text{before}\) at an exposed slot and \(0=\text{after}\)
at the first end of a raw contact are different. The correspondence
of native turns and actual sides is the one in
Section~\ref{sec:domain}.

\subsection{Index of verification obligations}

\paragraph{Geometry and enumeration.}
The \file{base.sh} driver runs the language and domain checks of
Section~\ref{sec:domain-check}. The language builder starts with
the six rim symbols. It regenerates the ordered dictionary and the
arc and window tables. The domain checker compares the scaffold
state graph. The script \file{rebuild.sh} builds the entire
weighted register by the lifted graph enumeration of
Appendix~\ref{sec:roster}. It writes all \(15\,655\,409\)
canonical rows. The strict sublists of \(3\,193\,929\)
entries at \(s=85\) and \(15\,578\,986\) entries at \(s=140\)
are both checked by \file{nested.rs}. The same weighted
register supplies the exterior turns of Appendix~\ref{sec:potentials}.

\paragraph{First redistribution.}
The calls from \file{ledger.sh} check the initial table,
the active list and the fourth angular prices. They check
the triangular tests, the low-side evaluation and the passive
bounds. The \file{checks/marked} script
checks the marked walks, the contact contributions used with
them, and the constraints on the default low fees and high
caps. The relevant input copies are compared by \file{base.sh}.
The mathematical coverage of missing entries is given in
Appendices~\ref{sec:initial} and~\ref{sec:marked}.

\paragraph{Low owners and all-low walks.}
The closed part of \file{base.sh} enumerates the raw low
contacts and produces the three contact files. It verifies
the sign conventions and the balances of every low row,
compares the two short lengths by the method of
Section~\ref{sec:closed} and checks a separate traversal
using directed joins. The \file{checks/windows}
program uses the freshly generated dictionary and windows to
reconstruct the eligibility bits at both sides of all
\(28\,997\,078\) raw contacts. Both sides must pass.
There are \(19\,354\,374\) such contacts.

\paragraph{Payments and observations.}
The remaining programs in \file{base.sh} compute the bounds of
Appendices~\ref{sec:gains} and~\ref{sec:walls} for use in the
mixed comparisons. The program \file{observations.rs} constructs the lists of
singleton, paired and three-low requests used by the checks.
The driver \file{arms.sh} checks the high transfers and
computes the compensations before testing the donor budgets.
Its second evaluation of the signed levels must give the same
charges. In particular, using a high price in a bound on a face
cannot change the compensation required at a contact. The
reflected donor check \file{selfkk.rs} compares the funding
at coincident radial indices, including the symmetric minimum
of Section~\ref{sec:donors}. The programs in \file{arms-audit.sh}
recompute the high cyclic bounds and the observation tables.

\paragraph{Exterior fees.}
The same stage supplies \file{certificate/exterior/fees.txt}
as \file{d/angle.fees}. The verifier \file{potentials.rs}
in \file{checks/exterior} reads the weighted register and
reconstructs each named turn from its low contacts.
It tests \eqref{eq:potentials-test} simultaneously for the
placements at each registered declaration and separately for
the common system of omitted declarations. The check is
recorded in \file{arms/potentials.log}.

\paragraph{Runs, transfers and the final bound.}
The driver \file{open.sh} checks the wing transfers of
Appendix~\ref{sec:wings} and the run inequalities of
Section~\ref{sec:openings}. Its call to \file{three-low.sh}
includes the \(1\,434\,665\,773\) products having at least one
low position outside \(S\). The separate pair check includes
all \(65\,886\,044\) two-low tests. The calls in \file{extra.sh}
check the low balances, omitted levels, conditional payments,
fee addresses and exterior budget. After the cross-checks,
\file{finish.rs} computes the strict residuals of
Section~\ref{sec:assembly}, using the affine increment for
all lengths beyond six.

\subsection{Additional implementations}\label{sec:cross}

The stage \file{cross.sh} includes twelve further calculations.
Each has a directory under \file{supplement/} of the form
\file{cross/}\emph{name}. Each
\file{README.md} there gives the inputs, shared routines,
and intended coverage of that calculation. Here are some
ways the checks differ.

\begin{description}
\item[prices] Read the initial tables using a directed frame
fixed at one crossing pair. Recompute the initial scores and
the contact and triangle comparisons, including the three
cases according to the number of active positions.
\item[marked] Rebuild the word windows directly, perform
the marked-walk and high-corner comparisons, and check the
long bounds. In particular one may keep even the low pairs
failing the test on the opposite triangle for the last of
these calculations.
\item[one-register] Reverse the transition graph and enumerate
without the forward search's reachability restriction.
Re-evaluate the scores and compare the lists themselves.
\item[closed] Recompute every eligibility bit and eligible
side amount by a separate traversal. Sum costs explicitly
over walks with every possible root. There are
\(200\,492\,629\) rooted triangular and \(1\,134\,916\,871\)
rooted quadrangular tests. Both maxima are zero.
\item[radial] Reconstruct the \(2\,662\) compensations,
test coverage of the observation requests, check the bounds
for omitted cases and recover the close comparison of
Section~\ref{sec:openings} from the inputs.
\item[donors] Traverse the high cycles in reverse and compare
the whole file \file{high.tsv}, including the balance at
each of the \(542\,030\) rows. Test the recurrence directly
by literal enumeration on small domains.
\item[exterior] Reconstruct the donor contact indices from
the records and check their correspondence with the low list.
Solve the ordinary side inequalities of
Lemma~\ref{lem:exterior-side} in reverse order and test the
resulting amounts in doubled units.
\item[all-gains] Recompute the price and support bounds of
Appendices~\ref{sec:gains} and~\ref{sec:walls} with directed
records. The comparison includes all \(31\,800\,119\)
low pair sides on triangles, \(617\,418\) unmarked low
turns, \(29\,290\,023\) marked singleton observation pairs,
all four masks at \(6\,908\,629\) marked pair sides and
\(1\,444\,721\,040\) products at three-low runs.
\item[wings] Enumerate the compatible pairs of wing
observations at every positive credit. With the other terms
fixed, set the wing prices and exterior fees to zero and compare
the change in each opening margin with the sum of the signed
entries.
\item[incidences] Enumerate the low--low and low--high contacts
anew and compare each incidence, both side amounts and the grant
with the file used in the high-owner audit.
\item[all-radial] Recompute the signed radial bounds from the
individual presentations, including the joint maxima at a
common corner and the cases with disabled levels.
\item[final-sum] Reconstruct the \(36\) classes of comparisons
in Section~\ref{sec:openings}. Sum their components and recover
the counts and minima in the six rows of the table, checking
the resulting \(81\,940\,982\) comparisons on integers.
\end{description}

%% file: negami-proof.bbl
\addcontentsline{toc}{section}{References}
\begin{thebibliography}{ANP2}
\bibitem[ANP1]{ANP1} D.~Y.~B. Annor, Y. Nikolayevsky and M.~S. Payne,
\(\base\) has no \(n\)-fold planar cover for \(n<14\),
\emph{Graphs and Combinatorics} \textbf{41} (2025), article 126.
\href{https://doi.org/10.1007/s00373-025-02983-w}{Journal article}.
\bibitem[ANP2]{ANP2} D.~Y.~B. Annor, Y. Nikolayevsky and M.~S. Payne,
Three theorems on Negami's planar cover conjecture,
\emph{Discrete Mathematics \& Theoretical Computer Science}
\textbf{28}, no.~3 (2026), article 14.
\href{https://dmtcs.episciences.org/en/articles/15167}{Journal article}.
\bibitem[AR]{AR} D. Archdeacon and R.~B. Richter,
On the parity of planar covers,
\emph{Journal of Graph Theory} \textbf{14} (1990), 199--204.
\href{https://doi.org/10.1002/jgt.3190140208}{Journal article}.
\bibitem[C]{Correia} T. Correia,
Every finite planar cover of \(\base\) has fold at least 30,
preprint, 5 December 2026.
\href{https://doi.org/10.5281/zenodo.24877091}{Zenodo record}.
\bibitem[D]{Davis} C. Davis,
Negami's planar cover conjecture, status and all-cover route,
research note, 20 November 2026.
\href{https://itsdavis.com/solved-conjectures/docs/negami-planar-cover-research/}{Online note}.
\bibitem[HT]{HT} P. Hlin\v en\'y and R. Thomas,
On possible counterexamples to Negami's planar cover conjecture,
\emph{Journal of Graph Theory} \textbf{46} (2004), 183--206.
\href{https://doi.org/10.1002/jgt.10177}{Journal article}.
\href{https://thomas.math.gatech.edu/PAP/cover.pdf\#page=4}{Authors' version, reduction on p.~4}.
\bibitem[KK]{KK} P. Klav\'ik and K. Klav\'ikov\'a,
Existence of admissible planar semicovers of \(\base\),
preprint, December 2026.
\href{https://arxiv.org/abs/2612.20189}{arXiv:2612.20189}.
\bibitem[N]{Negami} S. Negami, The spherical genus and virtually
planar graphs, \emph{Discrete Mathematics} \textbf{70} (1988), 159--168.
\href{https://doi.org/10.1016/0012-365X(88)90090-8}{Journal article}.
\end{thebibliography}
